\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Schatten-Norm Hlawka Inequalities and Extremal Defect Characterization},pdfauthor={Yiheng Fang}}
\newtheorem{thm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\rank}{rank}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\sct}[1]{Section~\ref{sec:#1}}
\newcommand{\Thm}[1]{Theorem~\ref{th:#1}}
\allowdisplaybreaks[2]
\title{Sharp Schatten-Norm Hlawka Inequalities and Extremal Defect Characterization}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $L$ be the triangle deficit of three complex matrices and $D$ the sum of their pair deficits in Schatten $p$ norm. For all sufficiently large real $p$, we determine the best constant $C_p^{[2]}$ in $L\le C_p^{[2]}D$ for two columns or two rows. A strictly convex minimization in two real variables gives the constant and all equality cases. We obtain an expansion to all orders starting with $p/(3C_p^{[2]})=\log(2p/3)+2+o(1)$. The sharp limiting coefficient for squared Hilbert--Schmidt distance divided by relative quotient shortfall is $2/3$ near equality and exceeds $4/3$ globally. At prescribed norm proportions $w_i\ge p^{-\eta}$, for some absolute $\eta>0$, there are exactly two ordered minimizing orbits. A minimization over triangles gives the minimum of $pD/(3L)$ with absolute $C^2$ error at most $p^{-1/3}$ in the weights. For $s=\sum_i1/w_i$ we compute the limiting maximal contact errors at the critical scales $\sqrt s\asymp\log p/\log\log p$ for first-order equality and $\sqrt s\asymp\log p$ for exact prescribed minima. In arbitrary dimensions four duality deficits yield an exponentially accurate scalar comparison, simultaneous rigidity of inputs and contacts under the Mazur maps, and a sharp dimension threshold for approximation by common diagonal forms in operator norm.
\end{abstract}


\tableofcontents

\section{The deficit problem and the main results}\label{sec:intro}

For a triple of complex $N\times M$ matrices put
\[
 \|X\|_p=\Big(\sum_j s_j(X)^p\Big)^{1/p},\qquad
 w_i=\|X_i\|_p,\qquad
 L=\sum_iw_i-\Big\|\sum_iX_i\Big\|_p ,
\]
\[
 D_{ij}=w_i+w_j-\|X_i+X_j\|_p,\qquad D=\sum_{i<j}D_{ij}.
\]
The singular values are listed in decreasing order with multiplicities. How much can the norm of the full sum fall short of the sum of the three norms when all three pair sums nearly attain equality in the triangle inequality? Audenaert and Kittaneh posed the problem of finding the optimal constants in
\[
                            L\le C D
\]
for Schatten norms \cite[Section 8.2, Problem 6, equation (48)]{AK}. The classical Hlawka inequality corresponds to $C=1$. The triangle inequality gives $0\le D_{ij}\le L$. For $1<p<\infty$ the case $D=0$ holds precisely when all nonzero inputs are on a common positive ray, as recalled in \sct{duality}. We study the quotient only for $L>0$.

Write $C_p$ for the least nonnegative constant uniform over finite sizes, $K_p$ for its restriction to complex diagonal matrices of arbitrary order, and $C_p^{[2]}$ for its restriction to $\min(N,M)\le2$. Normalize by $\sum_i w_i=1$ unless otherwise specified. We use
\[
 \ell=\log p,\qquad r=1/p,\qquad \theta=1/(p-1),\qquad q=1+\theta,\qquad
 J=J_p=\frac{pD}{3L},\qquad j_p^*=\frac{p}{3C_p^{[2]}}.
\]
All logarithms are natural. Limits are through real $p\to\infty$. Unless otherwise indicated, $c,C$ denote positive absolute constants that may change at each occurrence. The relations $\lesssim,\gtrsim$ denote one-sided bounds up to such a factor, and $\asymp$ denotes both bounds. All estimates are uniform in the matrix sizes unless a dependence is specified. We take inner products linear in the second argument and use the real Hilbert--Schmidt pairing on matrices. When $i$ is fixed, $j,k$ are its complementary indices in $\{1,2,3\}$, in cyclic order for oriented formulas. A \emph{contact} of index $i$ is a unit Schatten $q$ matrix norming $X_j+X_k$.

The order of the sharp constant changes when both dimensions reach three. With three available directions, one may assign a separate coordinate to each pair, placing $1$ in the two observed inputs and a negative entry close to $-1$ in the remaining input. This gives a quotient of order $p$. Near the maximum in two columns, the three leading right contact lines approach one another. Their separations, divided by $\sqrt L$, retain the geometry of a plane triangle. At equality to first order the left and right triangles have opposite orientations. The sum of the three phase differences then has a leading term proportional to signed area, so its contribution to the deficit is quadratic in area. Balancing that cost against the loss from the smaller singular values selects both the triangle and its size.

\subsection{The sharp constant}
For two columns we use $N\ge2$ rows, applying adjoints for two rows. In estimates we may pad a one-dimensional side with zeros. An orbit always means the orbit of an \emph{ordered} triple under common left and right unitaries.

Write $\omega_i=\exp(2\pi\mathrm{i}(i-1)/3)$ for $1\le i\le3$. For $\sigma,m>0$ put
\[
 \begin{gathered}
 s=\frac{\sigma}{2p},\qquad d=(m/p)^{1/p},\qquad a_s=(1+d)s,\\
 A=1-a_s,\qquad B=(1+d)\sqrt{s(1-s)},\qquad C=d-a_s,
 \end{gathered}
\]
\[
 T_i=\begin{pmatrix}A&-B\bar\omega_i\\ B\bar\omega_i&C\omega_i\end{pmatrix}.
\]
In the optimization we use these parameters only where $0<s<1$, $0<d<1$ and $A>0$. Put $n=(1+d^p)^{1/p}$, let $\lambda_+>\lambda_-$ be the eigenvalues of $\left(\begin{smallmatrix}2A&B\\ B&C\end{smallmatrix}\right)$ and set
\[
 \mathfrak j_p(\sigma,m)
 =\frac{p\big(2n-(|\lambda_+|^p+|\lambda_-|^p)^{1/p}\big)}{3(n-A)} .
\]

\begin{thm}[Sharp two-column inequality]\label{th:sharp}
Put $\mathcal K=[9/10,11/10]\times[7/5,8/5]$. There are absolute $C_0>0$ and $p_0<\infty$ such that for every real $p\ge p_0$ this rectangle lies in the indicated parameter range. On $\mathcal K$ the function $\mathfrak j_p$ is strictly convex and has a unique critical point $(\sigma_p,m_p)$, interior and minimizing, with
\begin{equation}\label{eq:A}
 \frac p{3C_p^{[2]}}=\min_{\mathcal K}\mathfrak j_p=\mathfrak j_p(\sigma_p,m_p),
 \qquad |\sigma_p-1|+|m_p-3/2|\le C_0 \ell/p .
\end{equation}
For matrices of size $N\times2$ with $N\ge2$ the normalized maximizers are precisely
\[
 X_i=\frac1{3n}V T_{\pi(i)} W,\qquad V^*V=I_2,\quad W\in U(2),\quad \pi\in S_3 ,
\]
where $V\in\mathbb C^{N\times2}$ and $T_i,n$ use $(\sigma_p,m_p)$. The general maximizers are their common positive multiples. No triple with smaller dimension one maximizes the quotient for the class $\min(N,M)\le2$. For two rows use adjoints. In particular every maximizing triple has common range of dimension two in the two-column convention, and the sharp constant is the same in every size with smaller dimension exactly two.

Writing $g=\ell-\log(3/2)$, one has
\begin{equation}\label{eq:B}
 \boxed{\displaystyle
 \frac p{3 C_p^{[2]}}
 =g+2-\frac{6g^2+22g+27}{4p}
       +O\!\left(\frac{\ell^3}{p^2}\right).}
\end{equation}
The associated parameters satisfy
\begin{equation}\label{eq:Bprime}
 \sigma_p=1+\frac{3g/2+11/4}{p}+O(\ell^2/p^2),\qquad
 m_p=\frac32+\frac{39/8-3g/4}{p}+O(\ell^2/p^2).
\end{equation}

For each integer $k\ge0$ the expansion of the reciprocal constant in \eqref{eq:B} through $p^{-k}$ has polynomial coefficients in $\ell$, of degree at most $j+1$ at $p^{-j}$, and remainder $O_k(\ell^{k+2}/p^{k+1})$. The analytic prescription is given in \sct{model}.
\end{thm}

In particular the maximizing inputs all have rank two. The smaller singular mass $s_2(X_i/w_i)^p$ of each unit input is asymptotic to $3/(2p)$. Its contribution to the norm is small, yet setting it equal to zero changes the order of the problem.

\subsection{Rigidity}
Let $\mathcal M_p$ denote the normalized maximizing set in a fixed size with smaller dimension two. We measure distance using the sum of squared Hilbert--Schmidt norms on triples and write
\[
 d_p=\dist_2(X,\mathcal M_p),\quad
 Q_p=\frac{L}{C_p^{[2]}D}=\frac{j_p^*}{J},\quad
 b_p=1-Q_p,\qquad E_p=J-j_p^*.
\]
The gradient $\nabla_{\mathrm{nor}}$ and the normalized Hessian use the induced metric on the hypersurface $\sum_i\|X_i\|_p=1$ near the maximizing set.

\begin{thm}[Quantitative rigidity]\label{th:rigid}
In every size with smaller dimension two, for all sufficiently large $p$ and all normalized triples with $L>0$,
\begin{equation}\label{eq:C}
                 d_p^2\le C b_p\le C'\frac{E_p}{\ell}.
\end{equation}
For an absolute $\delta>0$, throughout the sublevel
\begin{equation}\label{eq:D}
                    J\le (1+\delta)j_p^*
\end{equation}
one has $\|\nabla_{\mathrm{nor}}J\|^2\ge c\ell E_p$. Along every sequence with $0<b_p\to0$,
\begin{equation}\label{eq:1.3}
 \limsup\frac{d_p^2}{b_p}\le\frac23,\qquad
 \liminf\frac{\|\nabla_{\mathrm{nor}}J\|^2}{\ell E_p}\ge6 .
\end{equation}
Both constants are optimal even with $E_p\to0$. For $0\le e\le\delta j_p^*$ the sublevel $E_p\le e$ has two path components, exchanged by any odd permutation. Each retracts by negative gradient flow onto one maximizing orbit.

At a maximizer in $N$ rows and two columns the ambient real Hessian has rank $8N$, with kernel generated by common changes of bases and scaling. The positive eigenvalues of the normalized Hessian divided by $\ell$ have limits, with multiplicities,
\begin{equation}\label{eq:1.4}
 3\ (2),\qquad 6\ (2N-4),\qquad 12\ (2),\qquad +\infty\ (6N).
\end{equation}
Convergence within each group is uniform in $N$.
\end{thm}

The optimal global coefficient of $b_p$ in \eqref{eq:C} has a limit strictly greater than $4/3$. In \sct{global}, \Thm{global} gives a four-variable formula for this limit, its first correction and the distance profile for every positive fraction of the sharp quotient.

\subsection{Prescribing the three norms}

Let $j_{p,N}(w)$ be the infimum of $J$ at the prescribed norms $w_i>0$, $\sum w_i=1$, in $N$ rows and two columns, $N\ge2$. Write $j_p(w)$ when the size is understood or immaterial. Put $\bar w=(1/3,1/3,1/3)$ and
\[
 s=s_w=\sum_i1/w_i,\qquad
 \Gamma=\Gamma(w)=\frac{s-3+2\sqrt s}{12},\qquad
 \lambda=\sqrt{s}\,w_1w_2w_3,
\]
\begin{equation}\label{eq:13.1}
 b_i=b_i(w)=\frac12\left(1-\frac{w_i+\lambda/w_i}{1+\lambda s}\right).
\end{equation}
Here $s$ denotes the reciprocal weight sum outside the two-parameter model. To describe the meaning of $b$, take paired leading right and left unit singular vectors $v_i,u_i$ of the sum omitting $i$. Use the nonnegative sines
\[
 A_i^2=1-|\langle v_j,v_k\rangle|^2,\qquad
 B_i^2=1-|\langle u_j,u_k\rangle|^2,\qquad
 m^{\mathrm{r}}_i=\frac{A_i^2}{\sum_d A_d^2},\qquad
 m^{\mathrm{l}}_i=\frac{B_i^2}{\sum_d B_d^2}.
\]
For a nonzero nonnegative vector $a$ let $\widehat a=a/\sum_i a_i$. Thus $m^{\mathrm{r}}$ and $m^{\mathrm{l}}$ are normalized squared sines. We also write $\widehat A^{\mathrm{obs}}$ for either, with $A_i^{\mathrm{obs}}=A_i^2$ on the right or $B_i^2$ on the left.

For $a\in\mathbb R^3$ define
\[
 W(a)=w\cdot a,\quad B(a)=V(a)=\sum_i a_i/w_i,\quad
 H(a)=\Big(\sum_i a_i\Big)^2-2\sum_i a_i^2,\quad \Pi(a)=a_1a_2a_3 .
\]
When $a_i$ are squared side lengths, $H$ is sixteen times the squared area. Indeed $H=4a_2a_3-(a_2+a_3-a_1)^2$. The set $\mathcal T=\{m>0:\sum m_i=1,\ H(m)>0\}$ parametrizes nondegenerate triangles up to similarity and reflection. On the section $a>0$, $W(a)=1$, $H(a)>0$, put $E(a)=\sum_i w_i a_i\log a_i$ and
\begin{equation}\label{eq:17.1}
 \begin{aligned}
 f(a)&=\frac{B(a)}{3H(a)},&
 T(a)&=\ell+2-\log\frac{s}{2H(a)}-E(a),\\
 {\mathcal C}_w&=\{a>0: W(a)=1,\ H(a)\ge 1/(100s)\},&
 a^0&=b/W(b).
 \end{aligned}
\end{equation}
Thus $a$ has two real degrees of freedom. The minimum of $f$ occurs at $a^0$ and equals $\Gamma$. The correction in $T$ matters for the shape as the weights approach a face.

\begin{thm}[Prescribed norms]\label{th:weights}
There exist absolute $\eta>0$ and $p_0<\infty$ such that, for $p\ge p_0$ and $\min w_i\ge p^{-\eta}$, the prescribed infimum is attained and independent of $N$. The ordered minimizing triples form exactly two common left and right unitary orbits, exchanged by conjugation. In every such triple the three inputs have rank two and the same two-dimensional range. Each orbit admits a two-row representative with all three inputs complex symmetric. The function $fT$ has a unique minimizer $a^p$ on ${\mathcal C}_w$, interior relative to $w\cdot a=1$. If $X$ is any minimizer then
\begin{equation}\label{eq:17.2}
 \max_{|\alpha|\le2}\left|\partial_w^\alpha\big[j_p(w)- f(a^p)T(a^p)\big]\right|\le p^{-1/3},\qquad
 \|\widehat A^{\mathrm{obs}}-\widehat a^p\|\le p^{-1/3}.
\end{equation}
The derivatives are taken in a fixed orthonormal basis of the affine weight plane, including the dependence of $a^p$ on $w$. Neither the cutoff in \eqref{eq:17.1} nor $\eta$ is asserted to be optimal. In \eqref{eq:17.2}, $a^p$ is defined by a minimization in two real variables with no matrix parameters.
On compact subsets of the open simplex, with $c(w)=\Gamma(w)(T(a^0)-\ell)$, one has
\begin{equation}\label{eq:1.5}
 \begin{aligned}
 j_p(w)&=\ell\Gamma(w)+c(w)+O_{C^2(w)}(1/\ell),\\
 j_p(w)-j_p(\bar w)&=(\ell+O(1))(\Gamma(w)-1).
 \end{aligned}
\end{equation}
There is also a stability estimate with no additive error for the contact observations. For a fixed compact subset $K$ of the open simplex, let $\mathcal M_p(w)$ be the set of normalized minimizers at $w\in K$, and write $\widehat A_*$ for their common normalized observations. For every fixed $M<\infty$ and all sufficiently large $p$ depending only on $K,M$, if $0<L$ and $J\le M\ell$, then
\begin{equation}\label{eq:17.3}
 \dist _2(X,\mathcal M_p(w))^2+
 \|\widehat A^{\mathrm{obs}}-\widehat A_*\|_2^2
 \le C_{K,M}(1-j_p(w)/J),\qquad
 \|\widehat A_*-\widehat a^0\|_2\le C_K/\ell .
\end{equation}
The distance uses the Hilbert--Schmidt norm on triples. The estimates for the observations, including \eqref{eq:17.2}, hold on either side. The leading lines are simple and the observations well defined in the indicated ranges. The distance estimate alone holds without the upper restriction on $J$.
\end{thm}

\subsection{Two critical scales}

Set $d_{\mathrm{c}}=\max(\|m^{\mathrm{r}}-b\|_1,\|m^{\mathrm{l}}-b\|_1)$ in the vector $\ell_1$ norm. Assign the value $2$ if a leading value is zero or multiple, or a denominator vanishes. For $S_p\ge9$ and $0\le\epsilon_p\to0$, consider two suprema over normalized triples of all sizes $N\times2$, $N\ge2$, with positive weights and $L>0$. An empty supremum is zero.

\begin{thm}[Contact profiles]\label{th:profiles}
Let $M_p$ be the supremum of $d_{\mathrm{c}}$ subject to
\begin{equation}\label{eq:13.2}
                  s\le S_p,\qquad |J_p/\ell-\Gamma|\le\epsilon_p ,
\end{equation}
taking an empty supremum as zero. If
\[
             \frac{\sqrt{S_p}\log\ell}{\ell}\longrightarrow \beta
                        \quad (0\le\beta<\infty),
\]
then
\begin{equation}\label{eq:13.3}
 \boxed{\displaystyle
 \lim M_p=\left(\frac{\sqrt{4+2\beta}-2}{\sqrt{4+2\beta}+2}\right)^{1/2}.}
\end{equation}
The formula holds separately for either side. The upper bound uses only $J_p/\ell\le\Gamma+\epsilon_p$. For the lower bound one may impose $J_p=\ell\Gamma$ exactly and use only $2\times2$ triples. In particular, for arbitrary ceilings $S_p$, uniform convergence of the contact error to zero in \eqref{eq:13.2} holds \emph{if and only if}
\begin{equation}\label{eq:13.4}
                         S_p=o\big((\ell/\log\ell)^2\big).
\end{equation}
Let $M_p^{\mathrm{opt}}$ be the supremum of $d_{\mathrm{c}}$ subject to
\begin{equation}\label{eq:13.5}
           s\le S_p,\qquad J_p-j_{p,N}(w)\le\epsilon_p\ell\sqrt s .
\end{equation}
If $\sqrt{S_p}/\ell\to\gamma\in[0,\infty)$, then
\begin{equation}\label{eq:13.6}
 \boxed{\displaystyle \lim M_p^{\mathrm{opt}}
       =\frac{\sqrt{u_\gamma}-1}{\sqrt{u_\gamma}+1},
       \qquad u_\gamma=\frac{\gamma+\sqrt{\gamma^2+4}}{2}.}
\end{equation}
The lower bound holds already for exact minimizers in two rows. Consequently $S_p=o(\ell^2)$ is necessary and sufficient for the uniform contact conclusion under \eqref{eq:13.5}. In particular $d_{\mathrm{c}}\to0$ for exact prescribed minimizers throughout the scale of \eqref{eq:13.3}. The conclusion in \eqref{eq:13.6} holds separately for each side as well.
\end{thm}

The difference between the scales comes from the constant term in the reciprocal problem. In the first comparison its size can be of order $s\log s$. Subtracting the actual minimum cancels the common logarithm, leaving a term of order $s$ that depends on the ratio of two legs of a limiting right triangle. The two effects compete with a cost of order $\ell\sqrt s$.

\subsection{Related results and organization}

For finiteness at fixed $1<p<\infty$ see Esa \cite{esa} and the exposition by Lee \cite{lee}. Eriksson's three-phase examples \cite[Theorem 5.1(3)]{eriksson} belong to the two boundary families $d=0,1$ of our model. We give the identifications in \sct{model}. The proof of \Thm{sharp} allows unequal norms and joint ranges of dimension up to six. It shows why the optimal parameter lies strictly between those families.

For unrestricted sizes the leading asymptotic $C_p\sim p/(3\log 2)$ has been obtained in \cite{leading,largep}. The diagonal problem and a stronger reported unrestricted bound are discussed at the start of Part~II. The proof in Part~II uses only the definitions and the elementary duality estimates of Part~I. We obtain $0\le C_p-K_p\le C e^{-cp}$ in Corollary~\ref{cor:diagonal}. The four nonnegative losses in \Thm{tests} control how closely the three inputs and their contacts share singular vectors after applying the Mazur maps. For the original inputs, first-order extremality forces simultaneous diagonal approximation in operator norm exactly when the smaller dimension is three or the size is $4\times4$, among sizes with both dimensions at least three.

In Part~I we first control the contacts relative to $L$ without a lower bound on $L$. A real Gram determinant gives a nondegenerate triangle before any division by its area. We use one system of singular frames for both varying and equal weights. The quadratic expansion in these frames separates the area cost, three independent singular masses and deviations from the intersections of three affine functions. Proposition~\ref{prop:frame} gives the expansion with derivative bounds. Combining it with the two scalar inequalities in \sct{shape} yields \Thm{weights}. In \sct{local} we derive uniform convexity on a growing neighborhood of equal-weight extremizers. We identify the sharp constant in \sct{model} and compute the stability coefficients in Sections~\ref{sec:metric}--\ref{sec:global}. Sections~\ref{sec:profiles}--\ref{sec:collapse} analyze the two critical scales and the subsequent collapse of one side.

\part{Two columns}\label{part:two}
\section{Contact estimates uniform down to zero loss}\label{sec:duality}

\subsection{Duality in rectangular spaces}
We work at large $p$ with $0<\theta\le1/2$. All spectra include kernels. Inverse powers on a support are defined to be zero on its orthogonal complement. By singular value decomposition, the Hermitian dilation
\[
 {\mathcal D}_s(X)=2^{-1/s}\begin{pmatrix}0&X\\X^*&0\end{pmatrix}
\]
preserves the Schatten $s$ norm and the trace pairing for conjugate exponents. The rectangular pairing is $\Re\tr H^*Y$. We first work with Hermitian matrices. Write $H^\#=\sgn (H)|H|^\theta$, zero on the kernel, and
\[
 |V|_H^2=\tr |H|^{1-\theta}V^2
       =\|V|H|^{(1-\theta)/2}\|_2^2
\]
for Hermitian $V$. Here $\|\cdot\|_2$ is the Hilbert--Schmidt norm. We write $H_\pm=\max(\pm H,0)$ by spectral calculus, so $H=H_+-H_-$, and ``positive'' allows zero. For unit $p$ and $q$ norm matrices $Y,H$ put $d(Y,H)=1-\tr YH$.

\noindent\textbf{Young's inequality with a square.} In orthonormal eigenbases of $Y,H$, sum scalar inequalities against the squared absolute inner products. Their row and column sums are one. This proves trace Young and H{\"o}lder by normalization, with equality at $Y=H^\#$ for unit $H$. It gives norm duality and the triangle inequality. Moreover, for unnormalized Hermitian matrices,
\begin{equation}\label{eq:2.1}
 \tfrac12 |Y-H^\#|_H^2\le
 {\mathcal R}(Y,H):=\tr \big(|Y|^p/p+|H|^q/q-YH\big).
\end{equation}
For an eigenvalue $h\ne0$ divide the scalar remainder by $|h|^q$ and set $z=y\,\sgn (h)/|h|^\theta$. It becomes $(|z|^p-1)/p+1-z\ge(1-z)^2/2$ by convexity of $s\mapsto |z|^s$ and comparison of the secants from $0$ to $2,p$, with $z=0$ by continuity. Zero $h$ needs no estimate. For unit arguments the right side is $d(Y,H)$.

A second square involves the power map $\Phi_s(V)=\sgn (V)|V|^{s/2}$ for Hermitian $V$. For $p\ge2$,
\begin{equation}\label{eq:2.2}
 \|\Phi_p(Y)-\Phi_q(H)\|_2^2\le 2p\,\mathcal R(Y,H).
\end{equation}
Indeed for eigenvalues $y,h$ put $u=|y|^p,v=|h|^q$. When $yh>0$ the tangent to $t^{2/p}$ at one, evaluated at $\sqrt{u/v}$, gives
$u^{1/p}v^{1-1/p}\le(1-2/p)v+(2/p)\sqrt{uv}$. This even gives coefficient $p$ for two positive matrices. For $yh<0$ use
$(\sqrt u+\sqrt v)^2\le2(u+v)\le 2(u+(p-1)v+p|yh|)$.
Zero arguments follow directly. Summing over the eigenbases proves the estimates.

For Hermitian $H,K$ of unit $q$ norm write $P_x,Q_y$ for their spectral projections, $\mu_{xy}=\tr P_xQ_y$, $M=\max(|x|,|y|)$ in each summand, and $\Delta=2-\|H+K\|_q$. Then
\begin{equation}\label{eq:2.3}
 \sum_{M>0}M^{q-2}(x-y)^2\mu_{xy}\le C\Delta/\theta .
\end{equation}
Choose a unit $Y$ norming $H+K$, arbitrary if zero. Then $d(Y,H)+d(Y,K)=\Delta$. Use \eqref{eq:2.2} for each pair and the squared triangle inequality. The resulting squared distance between $\Phi_q(H),\Phi_q(K)$ dominates the displayed sum times $1/4$. For equal signs this follows by integrating the derivative $(q/2)t^{q/2-1}\ge M^{q/2-1}/2$ between the magnitudes, and for opposite signs by adding the two bounds from zero. Finally $p\le 2/\theta$ here.

Normalize $\sum_i w_i=1$ when the triple is nonzero. If any input is zero, then $L=D$, so assume all $w_i>0$ and write $X_i=w_iY_i$. Choose a unit $q$ norm $H_j$ norming $\sum_{i\ne j}X_i$, with any unit choice for a zero sum. Use $d_{ij}=d(Y_i,H_j)$, $\Delta_{jk}=2-\|H_j+H_k\|_q$. When $i$ is summed, $j,k$ are its two complementary indices. By duality,
\begin{equation}\label{eq:2.4}
 D=\sum_i w_i(d_{ij}+d_{ik})\ge\sum_i w_i\Delta_{jk},\qquad
 L-D\le w_jd_{jj}.
\end{equation}
Indeed the second inequality uses $H_j$ on the full sum, with the observed part of the deficit at most $D$.

The same equations hold for rectangular matrices under the paired dilations. For any rectangular $F$ set
\[
 N_H(F)^2=\|F|H|^{(1-\theta)/2}\|_2^2+
 \||H^*|^{(1-\theta)/2}F\|_2^2 .
\]
In the two eigenbases of the dilated contacts, Cauchy--Schwarz and \eqref{eq:2.3} give
\[
 |\Re\tr (H-K)^*F|\le
 C\sqrt{\Delta/\theta}\big(N_H(F)+N_K(F)\big).
\]

Here $\Delta=2-\|H+K\|_q$ for rectangular contacts. The entries of the difference of the dilated contacts between the two bases are $(x-y)$ times the entries of the identity. The reciprocal weight $M^{1-\theta}$ is at most $|x|^{1-\theta}+|y|^{1-\theta}$ and the terms $M=0$ vanish. The block factor for each squared seminorm is $2^{-2/p-(1-\theta)/q}=1/2$. This proves the estimate.

For distinct $i,j,k$, put $Z=H_j-H_k$, $F=Y_i-Y_j$. Expansion gives
\begin{equation}\label{eq:2.5}
 d_{jj}=d_{ij}+d_{jk}-d_{ik}+\Re\tr Z^* F .
\end{equation}

For these differences, \eqref{eq:2.1} yields $N_{H_k}(F)^2\le C(d_{ik}+d_{jk})$ and $N_{H_j}(F)^2\le C(d_{ij}+d_{jj})$. Taking $w_j$ minimal and $w_i$ maximal in \eqref{eq:2.5} gives
\[
 d_{jj}\le C D/w_j+C\sqrt{D/\theta}\sqrt{D/w_j+d_{jj}}.
\]
Absorbing half of $d_{jj}$ gives $L-D\le C D+Cw_jD/\theta$ by $L-D\le w_jd_{jj}$. Thus
\begin{equation}\label{eq:2.6}
 L\le C(1+w_j/\theta)D.
\end{equation}
This includes zero pair defects and proves finiteness for large $p$.

For $1<p<\infty$ equality in Young's inequality for two unit Hermitian arguments forces every overlapping eigenvalue pair to satisfy $y=\sgn (h)|h|^{q-1}$. Hence the primal argument is the indicated function of the dual argument. By dilation, a unit rectangular dual functional has a unique norming point on the primal unit sphere. If $D=0$, a norming functional of each sum of two nonzero inputs norms the two inputs separately, so all nonzero inputs lie on one positive ray. The converse is immediate, as are the cases with at most one nonzero input. Thus for $p>1$ this describes all $L=D=0$ triples.

\subsection{The regime of small reciprocal quotient}
For the rest of Part~I work in two columns. The span of the three ranges has dimension at most six. For a fixed number $N\ge2$ of rows we may therefore work in $n=\min(N,6)$ rows and reverse the identification by an isometry. This observation makes all compactness arguments below uniform in the ambient size.

We use sequences with $J\le p^{o(1)}$. Such an upper bound means that for every $\epsilon>0$ the quantity is eventually at most $p^\epsilon$. We say a positive quantity has \emph{subpower size} when both it and its reciprocal satisfy this bound.
In this section $O_*(u)$ denotes an upper bound in absolute value or norm by $C(1+s+J_p+\ell)^C u$ for an absolute $C$. We write $\ll_*$ for this estimate and $\asymp_*$ for estimates both ways. In particular a fixed number of additions and multiplications of $O_*(1)$ quantities still gives $O_*(1)$. We keep $L$ explicit, however small. In fact \eqref{eq:2.6} implies $s\le p^{o(1)}$ whenever $J_p\le p^{o(1)}$, since $1\le 3C J_p(1/p+\min_i w_i)$. A zero weight would give $J_p=p/3$.

\begin{lemma}\label{lem:contact}
Let $J\le p^{o(1)}$ and $Y_i=X_i/w_i$. All pair sums have simple positive leading singular values eventually. For the contacts $H_j$ of these sums and their leading singular pairs $(u_j,v_j)$,
\[
 \max_j s_2(H_j)\ll_* L/p,\quad L\ll_*1/p,\quad |\log L|\ll_*1,
 \qquad A_i^2,B_i^2\asymp_* L .
\]
For $i\ne j$ one has
$\|Y_i v_j-u_j\|^2+\|(I-Y_i^*Y_i)^{1/2}v_j\|^2\ll_* L/p$.
Both normalized shapes belong to $\mathcal T$ and their entries and values of $H$ have reciprocals bounded by a fixed polynomial in $1+s+J+\ell$.
\end{lemma}

\subsection{Controlling the weak part of every contact}

\noindent\emph{Proof of Lemma~\ref{lem:contact}.}

No pair sum vanishes eventually, since this would give $D\ge2/s$, whereas $D=3LJ_p/p$ and $L\le1$. For the pair sum $T_j$ omitting $j$, let $H_j$ have its singular vectors and singular values $(s_d(T_j)/\|T_j\|_p)^{p-1}$. With the real trace pairing define $d_{ij}=1-\Re\tr H_j^*Y_i$. By H{\"o}lder and the contact identities,
\begin{equation}\label{eq:14.5}
 d_{ij}\ll_* L/p\quad(i\ne j),\qquad
 w_jd_{jj}\ge L-D.
\end{equation}
Indeed the six nonnegative $w_i d_{ij}$, $i\ne j$, sum to $D$, while the test $H_j$ on the full sum loses at least $L$.

For rectangular matrices write $\Phi_a$ for the singular-value map $x\mapsto x^{a/2}$, and $H^\#=\Phi_{2\theta}(H)$. For unit $p,q$ matrices $Y,H$ with pairing deficit $d$ we use
\begin{equation}\label{eq:14.6}
 \begin{aligned}
 \|(Y-H^\#)|H|^{(1-\theta)/2}\|_2^2+
 \||H^*|^{(1-\theta)/2}(Y-H^\#)\|_2^2&\le4d,\\
 \|\Phi_p(Y)-\Phi_q(H)\|_2^2&\le 2p\,d .
 \end{aligned}
\end{equation}

These are \eqref{eq:2.1}--\eqref{eq:2.2} applied to the paired dilations. In the first estimate each of the two squared terms acquires a factor $1/2$ under dilation. In the second the two equal block norms each acquire the same factor.

Set $M_j=\Phi_q(H_j)$. Any two have a common observer $\Phi_p(Y_i)$, so $\|M_j-M_k\|_2\ll_*\sqrt L$ by \eqref{eq:14.5}--\eqref{eq:14.6}. The inverse singular map $f(t)=t^{2/q}$ is Lipschitz in Hilbert--Schmidt norm on the ball of operator radius $r_0$ with constant $2r_0^{2/q-1}$. Indeed its odd extension has this scalar Lipschitz bound and the eigenbasis overlap calculation on the dilations gives the matrix bound. Thus
\begin{equation}\label{eq:14.7}
                         \|H_j-H_k\|_2\ll_*\sqrt L .
\end{equation}

Let $t=\max_k s_2(H_k)$, attained at $k$. We claim
\begin{equation}\label{eq:14.8}
                              t\ll_* L/p.
\end{equation}
Suppose $t>0$, take $j\ne k$ and $i$ remaining, and put $F=Y_i-Y_j,\ Z=H_j-H_k$. Then
\[
 \Re\tr Z^*F=d_{jj}-d_{ij}+d_{ik}-d_{jk}\ge L/2,\qquad
 \|F\|_2\ll_*\sqrt{L/(p\,t^{1-\theta})}.
\]
The second bound uses the first line of \eqref{eq:14.6} twice at $H_k$ and the two-dimensional domain. Combining with \eqref{eq:14.7} first gives $t^{1-\theta}\ll_*1/p$. Hence the leading gaps in all $H_j,M_j$ are bounded below by an absolute positive constant. For $t=0$ this gap conclusion holds immediately.

For any two indices $j,k$, the top line projections in the input and output of $M_j,M_k$ differ by $O_*(\sqrt L)$. For either Gram matrix the difference has operator norm $O_*(\sqrt L)$. Project the first top eigenvector equation to the orthogonal complement of the second top line. The first top eigenvalue tends to one and all remaining eigenvalues of the second matrix tend to zero, so the projected vector has norm $O_*(\sqrt L)$. This bounds the difference of the line projections, and the lines coincide with those of the corresponding $H$'s.

Return to $k$ attaining $t>0$ and to the preceding $F,Z$. Subtract the leading singular term from each $M_j$. The resulting weak matrices differ by $O_*(\sqrt L)$ in Hilbert--Schmidt norm by the projection bound. Applying $f$ now on the smaller ball of radius $t^{q/2}$ shows that the weak matrices of $H_j,H_k$ differ by $O_*(t^{(1-\theta)/2}\sqrt L)$. With $P=I-u_ku_k^*$, $Q=I-v_kv_k^*$, the leading term of $H_j$ compressed by $P,Q$ is $O_*(L)$ by the product of the two sines. That of $H_k$ vanishes. Thus
\[
 \|PZQ\|_2\ll_* L+t^{(1-\theta)/2}\sqrt L .
\]
The terms $Z(I-Q)$ and $(I-P)ZQ$ pair with $F$ at cost $O_*(L/\sqrt p)$ by \eqref{eq:14.7} and $\|Fv_k\|+\|F^*u_k\|\ll_*\sqrt{L/p}$ from \eqref{eq:14.6}. The term $t^{(1-\theta)/2}\sqrt L$ in the compressed estimate costs the same by the bound on $\|F\|_2$. Hence $L/2\le O_*(L/\sqrt p)+O_*(L)\|F\|_2$, forcing $\|F\|_2\gg_*1$. This gives $t\le t^{1-\theta}\ll_*L/p$, as claimed.

\subsection{The scale of the three contacts}

Put $G_i=(I-Y_i^*Y_i)^{1/2}$. Each $Y_i$ is a contraction. By \eqref{eq:14.5} and \eqref{eq:14.8}, separating the second singular term of $H_j$ gives
\begin{equation}\label{eq:14.9}
 \|Y_i v_j-u_j\|^2+\|G_i v_j\|^2
       =2(1-\Re\langle u_j,Y_i v_j\rangle)\ll_*L/p\qquad (i\ne j).
\end{equation}
Indeed $s_1(H_j)\ge1/2$, $s_1(H_j)\le1$, and the secondary pairing is bounded by $t$. We take inner products linear in their second entry. The isometry $v\mapsto(Y_i v,G_i v)$ and the two observations for $i$ show for each $j,k$ that
\begin{equation}\label{eq:14.10}
 |\langle v_j,v_k\rangle-\langle u_j,u_k\rangle|+|A_i-B_i|
                       \ll_*\sqrt{L/p}.
\end{equation}
For the sines use the triangle inequality for the operator distance of rank-one projections, which equals the sine by the two-dimensional eigenvalue formula.

Choose a relation $\sum e_j v_j=0$ with $\max|e_j|=e_m=1$. Comparing the two Gram matrices by \eqref{eq:14.10} gives $\|\sum e_j u_j\|^2\ll_*\sqrt{L/p}$. Apply $Y_m,G_m$ to the relation and use \eqref{eq:14.9} for the other two indices. The left side of \eqref{eq:14.9} at $i=j=m$ is $O_*(\sqrt{L/p})$. Testing the total at $v_m,u_m$ now yields $L\ll_*\sqrt{L/p}$, whence
\begin{equation}\label{eq:14.11}
                       L\ll_*1/p,\qquad c L\le A_i^2\ll_*L .
\end{equation}
The upper sine bound is the projection estimate after \eqref{eq:14.8}. For the lower bound choose paired phases with $\|v_j-v_k\|\le\sqrt2 A_i$. From the common observation at $i$ we get $\|u_j-u_k\|\le\sqrt2 A_i+O_*(\sqrt{L/p})$. Transfer the observation of $Y_j,G_j$ at $v_k$ to $v_j$ by contraction. The missing squared error is at most $C A_i^2+O_*(L/p)$ with absolute $C$. Test the total at $v_j,u_j$ and absorb $O_*(L/p)$ to obtain the lower bound. By \eqref{eq:14.10} it holds with a smaller constant on the left as well.

Fix phases and coordinates so $v_1=(1,0)^\top$ and
\[
 h=\sqrt L,\qquad v_i=v_h(z_i)=\frac{(1,hz_i)^\top}{\sqrt{1+h^2|z_i|^2}},
 \quad z_1=0,\qquad a_i=|z_j-z_k|^2 .
\]
This is possible by \eqref{eq:14.11}. We have $|z_i|\ll_*1$ and
\begin{equation}\label{eq:14.12}
 c\le a_i\ll_*1,\qquad
 A_i^2/L=\frac{a_i}{(1+L|z_j|^2)(1+L|z_k|^2)},\qquad
 B_i^2/L=a_i+O_*(p^{-1/2}).
\end{equation}
Undoing the normalizations in \eqref{eq:14.9} at the two observed points and subtracting gives
\begin{equation}\label{eq:14.13}
 \|G_i e_2\|\ll_*p^{-1/2},\qquad \|G_i e_1\|\ll_*\sqrt{L/p},
 \qquad |\log L|\ll_*1 ,
\end{equation}
where $e_1,e_2$ now denote the coordinate axes. For the last estimate, the smaller singular value $\mu_i$ of $Y_i$ satisfies $1-\mu_i^2\ll_*1/p$ by the first two bounds, so $-\log\mu_i^p\ll_*1$. Also $1-(1-\mu_i^p)^{2/p}\le\|G_i e_1\|^2$ and the left side is at least $2\mu_i^p/p$ by concavity. Thus $\mu_i^p\ll_*L$. This establishes logarithmic control without an initial cutoff on the loss.

\subsection{A determinant bound without dividing by the triangle area}

Write $c_i=Y_i e_2$, so $\|c_i\|^2=1+O_*(p^{-1})$. The observed pair agreement gives
\[
 h^{-1}(Y_j-Y_k)e_1=-z_i(c_j-c_k)+O_*(p^{-1/2}).
\]
Summing cyclically, using $|z_2|\ge c'>0$, and setting $c_0=c_1,\ c=(c_2-c_1)/z_2$, gives
\begin{equation}\label{eq:14.14}
             c_i=c_0+z_i c+O_*(p^{-1/2}),\qquad d=\|c\|^2\ll_*1.
\end{equation}
For $U=\sum w_iY_i$, the identity
\[
 1-\|Uv\|^2=\sum_i w_i\|G_i v\|^2+
                 \sum_{j<k}w_jw_k\|(Y_j-Y_k)v\|^2
\]
holds at every unit $v$ by expansion. The left side is at least $2L-L^2$. At $v=v_h(z)$ with $|z|\ll_*1$, division by $L$ and \eqref{eq:14.13}--\eqref{eq:14.14} therefore give
\[
 2\le d\,w_1w_2w_3\sum_i(a_i/w_i)|z-z_i|^2+O_*(p^{-1/2}).
\]
The minimum over $z$ is attained at the weighted mean and the quadratic there, including its prefactor, is $d\Pi(a)/V(a)$. Indeed the numerator before division by $V(a)$ is
$d w_1w_2w_3\sum_{j<k}(a_j/w_j)(a_k/w_k)a_i=d\Pi(a)$.
Consequently $d\gg_*1$.

The Gram matrix of $c_1,c_2,c_3$ for the real inner product $\Re\langle\cdot,\cdot\rangle$ has diagonal $1+O_*(p^{-1})$ and entries $1-d a_i/2+O_*(p^{-1/2})$ at $jk$. The determinant with the errors deleted is exactly
\[
 1+2\prod_i(1-d a_i/2)-\sum_i(1-d a_i/2)^2
                  =\tfrac14 d^2\big(H(a)-d\Pi(a)\big).
\]
The true determinant is nonnegative. Hence
\begin{equation}\label{eq:14.15}
 2V(a)-O_*(p^{-1/2})\le d\Pi(a)\le H(a)+O_*(p^{-1/2}).
\end{equation}
In particular $H(a)\ge c'>0$ eventually by \eqref{eq:14.12}. This establishes nondegeneracy before using a circumcenter. For $m=a/\sum a_i$, we have $H(m),m_i\asymp_*1$, and by \eqref{eq:14.12} both measured shapes differ from $m$ by $O_*(p^{-1/2})$. They also lie in $\mathcal T$ with the same bounds.\hfill$\square$

One consequence is that the real two-column and complex diagonal order-two constants are both $o(p/\ell)$. Otherwise there would be a sequence with $J=O(\ell)$. In the real case the parameters $z_i$ could all be chosen real, in contradiction with \eqref{eq:14.15}. In the diagonal case all leading lines would be coordinate lines, whereas their squared sines are positive and tend to zero. The same proof excludes a sequence of one-column or one-row triples in this range by padding, since \eqref{eq:14.13} requires two positive singular values in each unit input.

\section{Singular frames and the area term}\label{sec:frames}

We now pass from the measured triangle to coordinates on triples. The leading right vector of the first input fixes one axis. Intersecting scalar projections of three affine functions fixes the shape variables, leaving independent transverse residuals. This choice avoids inverting a singular-value gap in the Taylor estimates.

\subsection{Extracting the coordinates}
Continue with $J\le p^{o(1)}$. In the frame calculations below $b$ denotes a transverse vector, distinct from $b(w)$, and $m_i$ denote rescaled singular masses, distinct from the normalized shapes $m^{\mathrm{r}},m^{\mathrm{l}}$.

Write $\lambda_i^+\ge\lambda_i^-$ for the singular values of $Y_i$, and $n_i=(\lambda_i^-)^p$. For any pair of unit directions $v,w$, the map with columns $v,w$ in dimension two has inverse norm at most $\sqrt2/(1-|\langle v,w\rangle|^2)^{1/2}$ when independent, by the eigenvalues $1\pm|\langle v,w\rangle|$ of its Gram matrix. Applying this to the two observed lines for each $Y_i$ gives $\|G_i\|_{\mathrm{op}}\le p^{-1/2+o(1)}$. Also
\[
 2n_i/p\le 1-(1-n_i)^{2/p}=1-(\lambda_i^+)^2
       \le\|G_i v_j\|^2\le p^{-1+o(1)}L .
\]
The first inequality is concavity. Thus
\begin{equation}\label{eq:17.4}
 0<n_i\le p^{o(1)}L,\qquad
 \ell-o(\ell)\le\log(1/n_i)\le p^{o(1)},\qquad \log(1/L)\le p^{o(1)}.
\end{equation}
Indeed $1-(\lambda_i^-)^2\le p^{-1+o(1)}$ gives the upper logarithmic bound by $-\log(1-x)\le2x$ on $[0,1/2]$, and $L\ll_*1/p$ from \eqref{eq:14.11} gives the lower one. The gap of the two squared singular values is at least $c\ell/p$ eventually by $1-e^{-x}\ge x/2$ for $0\le x\le1$ and \eqref{eq:17.4}. The sine between the top right line of $Y_i$ and either observed line is at most $p^{o(1)}\sqrt L$, by decomposing $\|G_i v_j\|^2$ along the singular axes.

Choose the top right and matched left vectors of $Y_1$ as first axes, and initially $h=\sqrt L$. All top input lines are within sine $p^{o(1)}h$ of the first axis, by \eqref{eq:14.11} and the preceding estimate (sine is the operator norm distance of line projections). Choose phases so $v_i=v_h(Z_i)=(1,hZ_i)^\top/(1+h^2|Z_i|^2)^{1/2}$, with $|Z_i|\le p^{o(1)}$, $|Z_j-Z_k|\ge p^{-o(1)}$ by the two-dimensional determinant formula. For $i\ne1$ the common observation of $Y_i,Y_1$ implies $\|(Y_i-Y_1)e_1\|\le p^{o(1)}h$ by \eqref{eq:14.9} and contraction. Thus each matched leading left vector for the input phase with positive first coordinate lies within $p^{o(1)}h$ of the first output axis.

Use output space $\mathbb C\oplus E_0$, $E_0=\mathbb C^{n-1}$, fixing a unit $f_0\in E_0$. For transverse vectors, including scalars, set
\[
 R(a)=\begin{pmatrix}b&-ba^*\\ba&I-b^2aa^*/(1+b)\end{pmatrix},
 \qquad b=(1+\|a\|^2)^{-1/2}.
\]
This is unitary by the planar rotation on the span of the first axis and $a$, identity on its transverse complement, and identity at zero. In the following representation $\rho_i$ are complex, $C_i,c_i\in E_0$, $\|c_i\|=1$, and $\lambda_i$ are real.
\begin{equation}\label{eq:17.5}
 \begin{aligned}
 Y_i&=R(h(C_i+\rho_i c_i))
    \begin{pmatrix}(1-n_i)^{1/p}e^{\mathrm{i} h\lambda_i}&0\\
                    0&n_i^{1/p}c_i\end{pmatrix} R(h\rho_i)^*,\\
 \rho_1&=0,\quad C_1=0,\quad\lambda_1=0 .
 \end{aligned}
\end{equation}
Indeed the ratios of transverse to first coordinates of the leading right and matched left vectors determine $h\rho_i,h(C_i+\rho_i c_i)$, respectively. The leading left first-coordinate argument near zero is $h\lambda_i$. Removing these rotations determines the unit weak column $c_i$. Since the leading left and right vectors are within $hp^{o(1)}$ of their first axes, the displayed parameters have upper bounds $p^{o(1)}$. For $|z|\le p^{o(1)}$ direct multiplication gives
\[
 Y_i v_h(z)=
 \binom{1+\mathrm{i} h\lambda_i}{h(C_i+zc_i)}
                   +O(h p^{-1/2+o(1)}).
\]
Here the Taylor terms quadratic in $h$ are $O(h^2 p^{o(1)})$, the first singular factor differs from one by at most $p^{-1+o(1)}h^2$, and the second by at most $p^{-1+o(1)}$. Comparing both images at the point $Z_i$ of each pair by \eqref{eq:14.9} and using $\lambda_1=0$ gives
\begin{equation}\label{eq:17.6}
 |\lambda_i|\le p^{-1/2+o(1)},\qquad
 C_j-C_k+Z_i(c_j-c_k)=O(p^{-1/2+o(1)}).
\end{equation}

The differences of the $c_i$ are bounded below by $p^{-o(1)}$. In fact
\[
 2L-L^2\le1-\|\textstyle\sum_i w_iY_i e_1\|^2
 =\sum_i w_i\|G_i e_1\|^2+\sum_{j<k}w_jw_k\|(Y_j-Y_k)e_1\|^2 .
\]
The identity is expansion of the squares. The first term is at most $p^{-1+o(1)}L$ by \eqref{eq:14.9}, $\|G_i\|_{\mathrm{op}}$ and the distance of each $v_j$ from $e_1$. Thus some $\|C_j-C_k\|$ is bounded below by a positive constant by \eqref{eq:17.6} and the expansion at $z=0$. Some slope difference is therefore at least $p^{-o(1)}$. Summing \eqref{eq:17.6} gives
\[
 c_3=c_1+\frac{Z_3-Z_1}{Z_2-Z_1}(c_2-c_1)+O(p^{-1/2+o(1)}).
\]
Each pair of $Z_i$ is separated, so every slope difference has the asserted bound.

Apply a common transverse output unitary so $c_2-c_1$ is a positive multiple of $f_0$. Put $c_i^f=\langle f_0,c_i\rangle$, $C_i^f=\langle f_0,C_i\rangle$, and define
\[
 z_i=-\frac{C_j^f-C_k^f}{c_j^f-c_k^f},\qquad
 r_i=C_j-C_k+z_i(c_j-c_k)\in f_0^\perp\subset E_0 .
\]
All projected differences have subpower size by the interpolation above. Thus $z_i-Z_i,r_i=O(p^{-1/2+o(1)})$. The identity $\sum_i z_i(c_j^f-c_k^f)=0$ gives exactly $c_i^f=\alpha_0+\gamma z_i$, with $|\gamma|$ of subpower size. Write $b$ for the common transverse projection of $c_1,c_2$ onto $f_0^\perp$. The projection of $c_3$ differs from $b$ by $O(p^{-1/2+o(1)})$. Hence $t=1-\|b\|^2=|c_1^f|^2=|c_2^f|^2\ge p^{-o(1)}$ by separation. The three scalar projections lie within $O(p^{-1/2+o(1)})$ of separated points on the circle of radius $\sqrt t$. On a circle of radius $R$ the absolute signed double area of a triangle equals the product of its three side lengths divided by $2R$, by the inscribed angle formula. Thus the $z_i$ have absolute double area at least $p^{-o(1)}$, since a perturbation of the indicated size changes it by $p^{-1/2+o(1)}$ at most.

By a common right phase on the second axis and a compensating left transverse phase we may take $z_2-z_1>0$ real. Indeed right multiplication by $\diag (1,e^{\mathrm{i}\phi})$ sends $\rho_i,z_i$ to $e^{-\mathrm{i}\phi}\rho_i,e^{-\mathrm{i}\phi}z_i$ and $c_i$ to $e^{\mathrm{i}\phi}c_i$, leaving $C_i$ fixed, by \eqref{eq:17.5}. The compensation restores the $c_i$. Then $\gamma>0$. Allow conjugation to have $\Im(z_3-z_1)>0$, taking $f_0$ a coordinate vector. Put $a_i=|z_j-z_k|^2$. Multiply $h$ by $\sqrt{w\cdot a}$ and divide $C_i,\rho_i,\lambda_i,z_i,r_i,Z_i$ by that same factor, recalculating $a$. This preserves \eqref{eq:17.5} and gives $w\cdot a=1$. The factor has subpower size. In any triple produced in this way, the new $h^2/L$ and its reciprocal are at most $p^{o(1)}$. In particular the following bounds on $x,m_i$ follow from \eqref{eq:14.11} and \eqref{eq:17.4}. We have
\begin{equation}\label{eq:17.7}
 \begin{gathered}
 H(a)=4[\Im(\overline{z_2-z_1}(z_3-z_1))]^2,\qquad d_i=\rho_i-(z_j+z_k)/2,\\
 \nu=((r_i)_i,\lambda_2,\lambda_3),\quad x=p h^2,\quad m_i=n_i/h^2,\\
 \|\nu\|\le p^{-1/2+o(1)},\qquad
 \max_i\big(|d_i|+x+m_i+|\log x|+|\log m_i|\big)\le p^{o(1)} .
 \end{gathered}
\end{equation}
The area formula follows from $H=4a_2a_3-(a_2+a_3-a_1)^2$ and the cosine rule. All $a_i,H(a),t$ are of subpower size. The $m_i$ in \eqref{eq:17.7} denote the rescaled smaller singular masses. By the determinant formula for the right lines and $Z_i-z_i=O(p^{-1/2+o(1)})$,
\begin{equation}\label{eq:17.8}
              \widehat A^{\mathrm{obs}}=\widehat a+O(p^{-1/2+o(1)}).
\end{equation}

\subsection{Reconstructing a triple}
The free parameters are $w,a,b,(d_i),\nu,x,(m_i)$, with $b\in f_0^\perp,\ d_i\in\mathbb C,\ x,m_i>0$, and $r_i\in f_0^\perp,\lambda_2,\lambda_3\in\mathbb R$ in $\nu$. They may be specified directly, without starting from a triple, with $w_i,a_i,H,t$ of subpower size, $w\cdot a=1,\ \sum_i a_i>0,\ 0<t=1-\|b\|^2\le1$, and the bounds of \eqref{eq:17.7}. In particular we can construct triples as well as analyze them.

The side section uses positive $a_i$. Indeed $H>0,\ \sum a_i>0$ implies $\sum(a_i-\bar a)^2<(\sum a_i)^2/6$ for $\bar a=\sum a_i/3$, and projection of each coordinate onto the zero-sum plane has norm $\sqrt{2/3}$. Thus $|a_i-\bar a|<\bar a$. Start the triangle at $0,\sqrt{a_3},(a_2+a_3-a_1+\mathrm{i}\sqrt H)/(2\sqrt{a_3})$. Translate it uniquely so $(z_2+z_3)/2=-d_1$ and put $\rho_i=(z_j+z_k)/2+d_i$. Let $o,R_z$ be circumcenter and radius. The center solves the two real linear equations of equal squared distances to vertex one and each other vertex, with determinant of absolute value $2\sqrt H$. Thus the center and $R_z^2=a_1a_2a_3/H$ have upper bounds $p^{o(1)}$, with radius of subpower size.

For the projected columns put $b_1=b_2=b,\ b_3=b+\sum_i r_i/(z_2-z_1)$. This solves $\sum_i z_i(b_j-b_k)=\sum_i r_i$. Put $t_i=1-\|b_i\|^2$. Determine $\xi\in\mathbb C$ from
\[
 2\Re(\bar\xi(z_i-z_1))=t_i-t_1\quad(i=2,3).
\]
Its modulus is bounded by $p^{-1/2+o(1)}$. Let $g$ be the larger root of
\[
 R_z^2 g^2-\big[t_1-2\Re(\bar\xi(z_1-o))\big]g+|\xi|^2=0 .
\]
It is positive and of subpower size by the discriminant and $t_1=t$. Set
\[
 c_i=b_i+\left(\sqrt g(z_i-o)+\xi/\sqrt g\right)f_0,\qquad
 C_j-C_k=r_i-z_i(c_j-c_k),\quad C_1=0 .
\]
Indeed the squared modulus of the coefficient of $f_0$ is
\[
 gR_z^2+2\Re(\bar\xi(z_i-o))+|\xi|^2/g.
\]
It equals $t_1$ at $i=1$ by the quadratic, and $t_i$ at the other two vertices by subtraction. This gives $\|c_i\|=1$. The difference equations for the $C_i$ sum to zero by the projected relation and the affine scalar formula. These formulas invert the extraction of the frame coordinates. Indeed the actual affine coefficient satisfies $g=\gamma^2$ by the same norm equations, since the smaller root is $O(p^{-1+o(1)})$ by the product of the roots. These formulas are smooth in real coordinates wherever the stated positive lower bounds hold. At $r_i=0$ they give
\[
 c_i=b+\sqrt t\,(z_i-o)f_0/R_z.
\]
For $x,m_i>0$ in \eqref{eq:17.7} set $h=\sqrt{x/p},\ n_i=h^2m_i$. These satisfy $0<n_i<1/2$ eventually and give normalized triples by \eqref{eq:17.5}. All vector spaces of coordinates use their real Euclidean norms.

\subsection{Taylor expansion with independent singular factors}

Replace the two singular factors in \eqref{eq:17.5} temporarily by $e^{-h^2 v_i'},e^{-u_i'}$, with independent real $u',v'$. The true parameters are
\[
 u_i'=(\ell-\log x-\log m_i)/p,\qquad
 v_i'=-\log(1-h^2m_i)/(ph^2).
\]
Both are $O(p^{-1+o(1)})$, and $pv_i'=m_i+O(p^{-1+o(1)})$ by the Taylor series of $-\log(1-y)/y$. For $I$ a pair or the whole triple put $W_I=\sum_{i\in I}w_i,\ S_I=\sum_{i\in I}w_iY_i$ and
\[
 D_I=(W_I-\|S_I\|_{\mathrm{op}})/h^2,\quad
 {\mathcal L}=D_{\{1,2,3\}},\qquad K=\frac{\sum_{|I|=2}D_I}{3{\mathcal L}} .
\]
At $h=u'=v'=\nu=0$, the two columns are orthogonal with squared-length difference
$\sum_{j<k\in I}w_jw_k\|c_j-c_k\|^2\ge p^{-o(1)}$.
Here and below a sum over $j<k\in I$ requires both indices in $I$. The lower gap bound follows from positive subpower weights and $\|c_j-c_k\|^2=t a_i/R_z^2$ at zero residuals. The top length is $W_I$. The squared singular values are $(\tr G\pm\sqrt{(G_{11}-G_{22})^2+4|G_{12}|^2})/2$ for $G=S_I^*S_I$. For all small independent variables the leading ratio of second to first right coordinate is
\[
 \frac{G_{21}}{\|S_I\|_{\mathrm{op}}^2-G_{22}}=h z_*(I).
\]
The quotient $z_*$ extends smoothly at zero since the numerator vanishes identically there. The same holds for $D_I$ since the top length at $h=0$ is $W_I$ and its first derivative vanishes (the first-column derivative has purely imaginary first entry). For such divisions use
$F(h)/h=\int_0^1 F'(th)\,dt$ when $F(0)=0$, and $F(h)/h^2=\int_0^1(1-t)F''(th)\,dt$ when also $F'(0)=0$.

All derivatives of each fixed finite order in these formulas are bounded by $p^{o(1)}$ on balls of radius $p^{-1/5}$ about the above base in the independent variables, including $a,b,d,w$ in local coordinates. For the affine constraint one may solve for an $a_i$ with largest $w_i$. To justify this bound, the inverse formulas are finite compositions of sums, products, reciprocals, and square roots with denominators and positive radicands initially at least $p^{-o(1)}$. The smaller root is never used. The base point here keeps the current $a,b,d,w$, with $h,u',v',\nu$ set to zero. Induction over the operations and the mean value theorem show that those lower bounds persist, since each argument changes by at most $p^{-1/5+o(1)}$. The rotations and exponentials have bounded arguments or arguments tending to zero. The same induction applies to the Gram formulas, with the integral formulas above costing at most two additional derivatives. Differentiation under these integrals is valid by continuity on compact segments for each $p$. This explains the derivative bounds also for $K$ once we verify the positive base value of ${\mathcal L}$.

At $h=u'=v'=0$ the extended $D_I$ equals
\begin{equation}\label{eq:18.1}
 \frac{1}{2W_I}\min_{z\in\mathbb C}
 \sum_{j<k\in I} w_jw_k
 \left[(\lambda_j-\lambda_k)^2+\|C_j-C_k+z(c_j-c_k)\|^2\right].
\end{equation}
Indeed at $u'=v'=0$ the inputs $Y_i$ are isometries. Evaluate the variance identity for the weights $w_i/W_I$ on $v_h(z)$, and divide the squared-norm deficit by one plus the norm of the average. For fixed parameters the images have first entry $1+\mathrm{i}h\lambda_i+O(h^2)$ and transverse component $h(C_i+zc_i)+O(h^2)$. The maximum-length line has the smooth parameter $z_*(I)$, hence its limiting coefficient is attained at $z_*(I)|_{h=0}$ and is at most that at every fixed $z$. This proves the minimum formula without exchanging an unbounded minimum with a limit. The coefficient of $|z|^2$ is positive.

At $\nu=0$ the pair minimum omitting $i$ is zero at $z_i$. For the full set the coefficients in the squared differences are $\|c_j-c_k\|^2=t a_i/R_z^2$. Completing the square gives
\begin{equation}\label{eq:18.2}
 {\mathcal L}_0={\mathcal L}|_{h=u'=v'=\nu=0}=\frac{tH(a)}{2B(a)} .
\end{equation}
In detail the minimum of $\sum b_i'|z-z_i|^2$ for $b_i'=a_i/w_i$ equals $\sum_{j<k}b_j'b_k' a_i/\sum b_i'=a_1a_2a_3/(w_1w_2w_3 B)$. Multiply by $tw_1w_2w_3/(2R_z^2)$. In particular ${\mathcal L}_0$ has subpower size.

The pair residual at its minimizing $z$ in \eqref{eq:18.1} is the projection of $r_i$ off $c_j-c_k$. Its norm is between $\|r_i\||c_j^f-c_k^f|/\|c_j-c_k\|$ and $\|r_i\|$ by Cauchy--Schwarz in $f_0^\perp$. As $\lambda_1=0$, the squared phase differences dominate $\lambda_2^2+\lambda_3^2$. Thus at the base $K=0,\ K_\nu=0,\ A=K_{\nu\nu}$ satisfies
\[
                 p^{-o(1)}I\le A\le p^{o(1)}I .
\]
This follows by taking second derivatives on lines, using \eqref{eq:18.1} and the uniform bounds for small $\nu$. The Hessian splits between $r_i$ and phases, since the pair numerators and their first derivatives vanish at the base. Reversing $h$ and all $\lambda_i$ is common transverse reflection on the two spaces. Therefore $K_h=0$ at the base, and the $r_i$ components of $K_{\nu h}$ vanish. Put $g_1=-A^{-1}K_{\nu h}$ and $Q=(K_{hh}-K_{h\nu} A^{-1}K_{\nu h})/2$ there.

The first derivatives in the independent singular factors are
\begin{equation}\label{eq:18.3}
 K_{u_i'}=\frac{w_i(a_i+4|d_i|^2)}{6{\mathcal L}_0},\qquad
 K_{v_i'}=\frac{2w_i}{3{\mathcal L}_0}.
\end{equation}
In the variance identity with nonisometric inputs, the individual squared deficit on $v_h(z)$ divided by $h^2$ extends at zero to $2v_i'+(1-e^{-2u_i'})|z-\rho_i|^2$, by the weak right component $h(z-\rho_i)/\sqrt{(1+h^2|z|^2)(1+h^2|\rho_i|^2)}$. Each squared pair difference in the variance vanishes to first derivative at its zero. The derivative of the optimizing parameter also costs zero by stationarity in \eqref{eq:18.1}. Consequently the two pairs containing $i$ give the first derivative proportional to $|z_j-\rho_i|^2+|z_k-\rho_i|^2=a_i/2+2|d_i|^2$, and the second counts $i$ twice. This gives \eqref{eq:18.3}.

\subsection{Phase minimization by the signed area}

We compute $Q$ by setting $\nu=h(0,\chi_2,\chi_3)$ in the phase directions, with $\chi_1=0$, $u'=v'=0$. Minimizing the quadratic Taylor coefficient in these directions gives $Q$, since the residual block is uncoupled and has no $h$-linear term. Write $H_\triangle=\Im(\overline{z_2-z_1}(z_3-z_1))$. The optimizing pair line has ratio $h(z_i+O(h^2))$ for the pair omitting $i$ at fixed data, since the ratio is odd under transverse reflection and \eqref{eq:18.1} gives its derivative. Replacing it by $v_h(z_i)$ changes the two images by $O(h^3)$. Their common first transverse coefficient is $U_i=C_j+z_i c_j=C_k+z_i c_k$. At zero phases write $d_{ji}'$ for the imaginary second-order coefficient in the first entry of $Y_j v_h(z_i)$. Its real coefficient is $-\|U_i\|^2/2$ by isometry, and the transverse entries are odd. Restoring the phases, the difference of images equals
\[
 \mathrm{i} h^2(\delta_i+\chi_j-\chi_k)e_1+O(h^3),\qquad \delta_i=d_{ji}'-d_{ki}'.
\]
At zero phases compare $\langle v_h(z_j),v_h(z_k)\rangle$ with the Gram entry after applying $Y_i$. The imaginary quadratic coefficients give
$\Im(\bar z_j z_k)=d_{ik}'-d_{ij}'+\Im\langle U_j,U_k\rangle$.
The cyclic sums of the first two differences on the right give $\sum\delta_i$. Since $U_j-U_k=(z_j-z_k)c_i$, the cyclic sum of the last terms is
\[
 \Im\!\left[\overline{(z_2-z_1)}(z_3-z_1)
       (1-t+t\bar\zeta_3\zeta_2)\right]=(1-2t)H_\triangle ,
 \qquad \zeta_i=(z_i-o)/R_z .
\]
Indeed multiplication of $\overline{(\zeta_2-\zeta_1)}(\zeta_3-\zeta_1)$ by $\bar\zeta_3\zeta_2$ conjugates it, as follows by rotating $\zeta_1$ to one. Hence $\sum\delta_i=2tH_\triangle$.

The two-input variance divided by one plus the average norm now gives the $h^2$ coefficient of $K$ as
\[
 \frac1{6{\mathcal L}_0}\sum_i\frac{w_jw_k}{w_j+w_k}(\delta_i+\chi_j-\chi_k)^2.
\]
The three cyclic differences $(\chi_j-\chi_k)_i$ range bijectively over the zero-sum plane because the map from the two free phases is injective there. The reciprocal weights sum to $2s$. By Cauchy--Schwarz the minimum occurs at
$\delta_i+\chi_j-\chi_k=(tH_\triangle/s)(1/w_j+1/w_k)$, giving
\begin{equation}\label{eq:18.4}
 Q=\frac{t^2H_\triangle^2}{3{\mathcal L}_0s}=\frac{t B}{6s}.
\end{equation}
In particular this coefficient is independent of the midpoint offsets $d_i$.

\subsection{The quotient in the new coordinates}
Define
\[
 \begin{aligned}
 \alpha&=\sqrt p(\nu-hg_1),&
 P_i&=\frac{w_i a_i}{6{\mathcal L}_0},&
 P&=\sum_iP_i=\frac{f(a)}{t},\\
 R_i&=\frac{2w_i}{3{\mathcal L}_0},&
 x_0&=\frac{P}{Q}=\frac{2s}{t^2H},&
 k_i&=P_i/R_i=a_i/4 .
 \end{aligned}
\]
Put $\Psi(u)=u-1-\log u$ for $u>0$.
\begin{prop}[Expansion with independent masses]\label{prop:frame}
Use independent coordinates $a,b,d,\alpha,x,m$, recovering $\nu$ from $\alpha$. For all data in the domain just specified, including \eqref{eq:17.7}, we have $L>0$ and
\begin{equation}\label{eq:18.5}
 \begin{aligned}
 J&=\Phi+O(p^{-1/2+o(1)}),\\
 \Phi&=\frac{f(a)}{t}(T(a)+2\log t)
 +\tfrac12\langle\alpha,A\alpha\rangle\\
 &\quad +\sum_i R_i |d_i|^2\log\frac{p}{xm_i}
 +P\Psi(x/x_0)+\sum_i P_i\Psi(m_i/k_i).
 \end{aligned}
\end{equation}
In particular all four terms after the first in $\Phi$ are nonnegative. At $t=1$ the first term is $G_p(w,\widehat a)$ of \eqref{eq:14.1}. With the midpoint offsets zero, the minimizing scale for $\Phi$ then satisfies $x_0{\mathcal L}_0=s/B(a)=sW(\widehat a)/V(\widehat a)$, in agreement with \eqref{eq:14.4}. For $x,m_i$ of subpower size, the same error bound holds with every fixed finite number of derivatives in these coordinates and $w$. The value estimate only needs the logarithmic bounds in \eqref{eq:17.7}, allowing much smaller $x,m_i$.
\end{prop}

\begin{proof}
To prove this, Taylor expand $K$ to first order in $u',v'$, to order zero in $(\nu,h)$ in those linear coefficients, and to second order in $(\nu,h)$ in the constant term. Completing the square gives, after multiplication by $p$,
\[
 \tfrac12\langle\alpha,A\alpha\rangle+xQ
 +\sum_i\left[(P_i+R_i|d_i|^2)(\ell-\log x-\log m_i)+m_iR_i\right]
 +O(p^{-1/2+o(1)}).
\]
The integral remainders are sums of products of types
$p(\nu,h)^3,\ p(\nu,h)(u',v'),\ p(u',v')^2$
times coefficients bounded together with each fixed number of derivatives by $p^{o(1)}$, by the derivative bounds above. For subpower $x,m_i$, all fixed derivatives of $(\nu,h)$ and $(u',v')$ are respectively $O(p^{-1/2+o(1)})$ and $O(p^{-1+o(1)})$. Here $A^{-1}$ and its derivatives have upper bounds $p^{o(1)}$ by the Hessian bound and differentiation of $AA^{-1}=I$. Thus the chain and product rules prove the stated derivative estimates. The replacement of $p v_i'$ by $m_i$ costs $p^{-1+o(1)}$ likewise. The deviations of $xQ-P\log x$ and $m_iR_i-P_i\log m_i$ above their individual minima are the displayed $\Psi$ terms. The sum of these scalar minima equals $P(2-\sum_i w_i a_i\log(k_i x_0))$. Since $k_ix_0=s a_i/(2t^2H)$, adding $\ell P$ gives the first term of \eqref{eq:18.5}.

For the Schatten correction, $a_I'=s_2(S_I)^2/s_1(S_I)^2$ lies in $[0,1-p^{-o(1)}]$ by the Gram gap. The correction to the top singular value is its product with $(1+(a_I')^{p/2})^{1/p}-1$. On this interval the derivatives of $u^{p/2}$ through fixed order $k$, for $p>2k$, are bounded by $C_k p^k(1-p^{-o(1)})^{p/2-k}\le\exp(-p^{1-o(1)})$, using the zero extension at the left endpoint. The outer function vanishes at zero and its positive-order derivatives are bounded on $[0,1]$. Even $h^{-2}\le\exp(p^{o(1)})$ from \eqref{eq:17.7} preserves exponential smallness. When derivatives are claimed, derivatives of $h^{-2}=p/x$ cost only $p^{1+o(1)}$. Thus $L/h^2={\mathcal L}_0+O(p^{-1/2+o(1)})>0$, and replacing $pK$ by $J$ costs exponentially little with the stated derivatives. This finishes \eqref{eq:18.5}.
\end{proof}

For data in compact nondegenerate sets, $x,m_i$ in compact positive intervals and $\alpha$ bounded, the same estimates apply on ordinary fixed neighborhoods by the identical argument. Also, for direct constructions from the inverse formulas, and locally with the same derivatives when $x,m_i$ are of subpower size,
\begin{equation}\label{eq:18.6}
 \widehat A^{\mathrm{obs}}=\widehat a+O(p^{-1/2+o(1)}),\qquad
 X_i=w_i[\,e_1,\ c_i|_{r=0}\,]+O(p^{-1/2+o(1)}) .
\end{equation}
Indeed the pair parameters $z_*(I_i)$ are $z_i$ at the base by \eqref{eq:18.1}, so Taylor expansion of the smooth ratio and the sine formula give the first assertion. Explicitly, before normalization the squared sine divided by $h^2$ is
$|z_*(I_j)-z_*(I_k)|^2/[(1+h^2|z_*(I_j)|^2)(1+h^2|z_*(I_k)|^2)]$
for $I_j$ omitting $j$. The sum of its leading values is $\sum a_i\ge w\cdot a=1$. The second assertion follows from \eqref{eq:17.5} and the inverse formulas. In both assertions the limiting columns and slopes are evaluated at the current $a,b,d,w$, allowing moving data. The proof of the value bounds requires no derivative control of $1/x$.

For the left lines use transverse ratios $h\widetilde U_i$, computed by applying the pair sum to its leading right vector and dividing the transverse part by the first entry. This entry is $W_{I_i}$ at the base. The transverse part vanishes identically at $h=0$ and the division by $h$ is smooth as above. At the base $\widetilde U_i=U_i$ from the phase calculation, with $\|U_j-U_k\|^2=|z_j-z_k|^2$ since $\|c_i\|=1$. The left squared sine divided by $h^2$ equals
\[
 \frac{\|\widetilde U_j-\widetilde U_k\|^2+
 h^2(\|\widetilde U_j\|^2\|\widetilde U_k\|^2-|\langle \widetilde U_j,\widetilde U_k\rangle|^2)}
 {(1+h^2\|\widetilde U_j\|^2)(1+h^2\|\widetilde U_k\|^2)} .
\]
This follows by subtracting the squared normalized inner product from one. The same Taylor bounds therefore give \eqref{eq:18.6} also for the left observations.

\section{Two normalizations of the triangle}\label{sec:shape}

When comparing observed sides we normalize their sum to one. For the optimization with prescribed weights it is useful to normalize their weighted sum to one. The second normalization makes the numerator of $f$ linear on its domain.

\subsection{The observed sides}
For $m\in\mathcal T$ one has $H(m)\le1/3$, $H(m)\le4m_i$ and $m_i\le2/3$, by the area formula and by minimizing the sum of the other two squares at fixed $m_i$. Define
\begin{equation}\label{eq:14.1}
 \begin{aligned}
 R_w(m)&=\frac{W(m)V(m)}{3H(m)},&
 \pi_i(m)&=\frac{w_i m_i}{W(m)},\\
 c_w(m)&=2-\sum_i\pi_i(m)\log\frac{s\,m_i W(m)}{2H(m)},&
 G_p(w,m)&=R_w(m)(\ell+c_w(m)).
 \end{aligned}
\end{equation}
For $a=m/W(m)$ these give $f(a)=R_w(m)$ and $T(a)=\ell+c_w(m)$, since $E(a)=\sum_i\pi_i(m)\log m_i-\log W(m)$.

\begin{lemma}[Diagonal form of the gap]\label{lem:diagonal}
For $m\in\mathcal T$,
\begin{equation}\label{eq:14.2}
 \boxed{\quad 3H(m)\big(R_w(m)-\Gamma\big)
       =\sum_i g_i(m_i-b_i)^2,\qquad
 g_i=1+\sqrt s+\frac{w_j}{w_k}+\frac{w_k}{w_j}.\quad}
\end{equation}
In particular $b$ is the unique minimizer, with a positive definite Hessian in the affine plane.
\end{lemma}
\begin{proof}
Each $b_i$ belongs to $(0,1/2)$ and the entries sum to one, so $\sum b_i^2<1/2$. Direct summation gives
\[
 V(b)=6\Gamma/(1+\lambda s),\qquad W(b)=\lambda V(b).
\]
For $Q(a)=W(a)V(a)-3\Gamma H(a)$ these identities give
$\partial_i Q(b)=w_i V(b)+W(b)/w_i-6\Gamma(1-2b_i)=0$.
Homogeneity gives $Q(b)=0$, so $Q(m)=Q(h)$ with $h=m-b$. Now $\sum h_i=0$ implies
\[
 Q(h)=(1+6\Gamma)\|h\|_2^2+\sum_{j\ne k}(w_j/w_k)h_j h_k,
 \qquad h_jh_k+\tfrac12\|h\|_2^2=h_i^2.
\]
Since $\sum_{j\ne k} w_j/w_k=s-3$, this is exactly \eqref{eq:14.2}. All coefficients are strictly positive.
\end{proof}

\begin{prop}[Comparison in the measured sides]\label{prop:measured}
Suppose $s,J_p\le p^{o(1)}$. Then for large $p$ both shapes exist in $\mathcal T$, their entries and $H$ have reciprocals bounded by $p^{o(1)}$, and
\begin{equation}\label{eq:14.3}
 \|m^{\mathrm{r}}-m^{\mathrm{l}}\|_1\le p^{-1/2+o(1)},\qquad
             J_p\ge G_p(w,m)-p^{-1/2+o(1)}
             \quad (m=m^{\mathrm{r}},m^{\mathrm{l}}).
\end{equation}
Conversely, prescribe a positive weight vector $w$ of sum one and $m\in\mathcal T$. Assume $s,1/H(m)\le p^{o(1)}$. Given $y>0$ with $y+1/y\le p^{o(1)}$, there are $2\times2$ matrices of the specified norms such that
\begin{equation}\label{eq:14.4}
 \begin{aligned}
 J_p&=G_p(w,m)+R_w(m)\Psi(y)+O(p^{-1/2+o(1)}),\\
 pL&=y\,sW(m)/V(m)+O(p^{-1/2+o(1)}),\\
 \|m^{\mathrm{r}}-m\|_1+\|m^{\mathrm{l}}-m\|_1&\le p^{-1/2+o(1)}.
 \end{aligned}
\end{equation}
The construction is continuous in $y$ on any interval with the indicated uniform bounds.
\end{prop}
\begin{proof}
In \eqref{eq:18.5} we have $T=\ell+o(\ell)$, $|\log t|=o(\ell)$ by subpower size. The function $u\mapsto(T+2\log u)/u$ is decreasing on $[t,1]$ for large $p$. Also $\log(p/(xm_i))\ge\ell-o(\ell)$. Dropping the nonnegative terms gives the lower bound with shape $\widehat a$ in \eqref{eq:14.3}. By \eqref{eq:18.6} we can replace $\widehat a$ by either measured shape. The derivatives of \eqref{eq:14.1} on the connecting segments cost at most $p^{o(1)}$, by positivity of the entries and concavity of $H$ on the sum-one plane. This proves \eqref{eq:14.3}.

For the converse use the inverse formulas in \sct{frames} with $n=2$, $a=m/W(m)$, $b=0$, $d_i=0$, $\alpha=0$, $x=yx_0$, and rescaled masses $k_i$. The entries of $m$ are at least $H(m)/4$, so all positive parameters required to have subpower size do so. In \eqref{eq:18.5} the only additional cost is $P\Psi(y)$ and $P=R_w(m)$. By \eqref{eq:18.2} and the estimate for $L/h^2$,
\[
 pL=yx_0{\mathcal L}_0+O(p^{-1/2+o(1)})
    =y\,sW(m)/V(m)+O(p^{-1/2+o(1)}).
\]
The two shape estimates follow from \eqref{eq:18.6}. All inverse formulas are continuous in $y$, and the estimates hold uniformly on the stated intervals by applying them to arbitrary sequences in those intervals.
\end{proof}

\subsection{Curvature on the weighted section}
Put $H_0=\mathbf1\mathbf1^\top-2I$, where $\mathbf1=(1,1,1)^\top$.
The symmetric form $[a,b]=a^\top H_0 b$ has eigenvalue $1$ along $\mathbf1$ and $-2$ on its orthogonal complement. Its positive cone with $\sum a_i>0$ is convex, by writing its defining inequality as the axial coordinate exceeding $\sqrt2$ times the transverse norm. Set
\[
 U=H_0^{-1}w,\quad V=H_0^{-1}w^{-1},\quad
 A_w=H(U)=\sum_{i<j} w_i w_j,\quad H(V)=1/(w_1w_2w_3).
\]
Here $w^{-1}$ denotes the vector of reciprocals. The formula $H_0^{-1}=(\mathbf1\mathbf1^\top-I)/2$ gives these identities and $[U,V]=(s-3)/2,\ A_w H(V)=s$. Both vectors are in the cone. On $w\cdot h=0$ the quadratic form $K_w(h)=-H(h)$ is positive definite, since this plane is $[\, ,\,]$-orthogonal to $U$ of positive square. This follows also by diagonalizing the form and using Euclidean Cauchy--Schwarz on the transverse coordinates. On $w\cdot a=1$,
\begin{equation}\label{eq:19.1}
 H(a)=1/A_w-K_w(a-U/A_w),\qquad
 |h_i|\le\frac{1-w_i}{2\sqrt{A_w}}\sqrt{K_w(h)} .
\end{equation}
Indeed $H_0^{-1}e_i$ is null for $H$, with pairing $U_i=(1-w_i)/2$ against $U$. Project it off $U$ in the form and apply Cauchy--Schwarz on the negative plane. In particular ${\mathcal C}_w$ is compact and convex. Positivity on the affine section $H>0$ forces the chosen cone, since the opposite cone has all coordinates negative.

Normalize $U,V$ to $u=U/\sqrt{A_w},v=V/\sqrt{H(V)}$ and put $c=[u,v]$. Decomposition along $u$ gives $c\ge1$ since the pairing is positive and the complement negative definite. Since $\lambda=\sqrt{A_w/H(V)}$, the vector $u+v$ is proportional to $H_0^{-1}(w+\lambda w^{-1})$. Normalizing the latter to have sum one gives $b$ in \eqref{eq:13.1}, in agreement with Lemma~\ref{lem:diagonal}. Thus $a^0=(u+v)/(\sqrt{A_w}(1+c))$ has $w\cdot a^0=1$. Directly $H(a^0)=2/(A_w(1+c))$, $B(a^0)=\sqrt{H(V)/A_w}$, and $f(a^0)=\sqrt{s}(1+c)/6=\Gamma$. For any tangent $h$ we have $B(h)=6\Gamma[a^0,h]$ by $[u,h]=0$. Expanding the quadratic gives the \emph{exact identity}
\begin{equation}\label{eq:19.2}
       f(a)-\Gamma=\Gamma\,K_w(a-a^0)/H(a).
\end{equation}
In particular the minimizing ray is unique. Also $s\ge9$ by Cauchy--Schwarz, so $1\le\Gamma\le s/4$. Since $B\ge w\cdot a=1$, we have $H(a^0)\ge4/(3s)$.

\subsection{The corrected shape functional}

Assume for now that all weights are of subpower size. On ${\mathcal C}_w$ every $a_i\le1/\min w_j$ and $H\le4a_i a_j$ for any two distinct indices by the area identity. Thus $a_i,H,A_w$ are uniformly of subpower size there. In particular $T=\ell+o(\ell)$ uniformly since $\sum w_i a_i=1$. We show that
\begin{equation}\label{eq:19.3}
 G=H/T,\qquad
 -\partial_h^2G\ge K_w(h)/T\quad(w\cdot h=0)
\end{equation}
on the entire section with cutoff, for large $p$. This estimate is needed even where $H$ is small. Write a prime for the indicated directional derivative, $K_0=K_w(h)$ and $D_0=\max_i|\log a_i|=o(\ell)$. By \eqref{eq:19.1},
\[
 |H'|\le2\sqrt{K_0/A_w},\quad H''=-2K_0,\quad
 |E'|\le D_0\sqrt{A_w K_0},\quad H E''\le2K_0 .
\]
For $E'$ use $\sum w_i h_i=0,\ \sum w_i(1-w_i)=2A_w$. For the last inequality, $H/a_i\le4\min(a_j,a_k)\le4/(1-w_i)$ by normalization, so $H\sum w_i h_i^2/a_i\le K_0\sum w_i(1-w_i)/A_w$. Differentiating $G$ twice gives
\[
 T G''=(1-1/T)H''-\frac{1-2/T}{HT}\bigl(H'\bigr)^2+
 \frac{2(1-2/T)}{T}H'E'+\frac{2H}{T^2}\bigl(E'\bigr)^2+\frac H T E'' .
\]
Since $H\le1/A_w$, the last three terms together are bounded above by $(4D_0/T+2D_0^2/T^2+2/T)K_0=o(K_0)$, with zero terms for $h=0$. This proves \eqref{eq:19.3}. The cancellation in this differentiation allows $D_0$ to grow faster than $\sqrt\ell$.

Let $F=fT=B/(3G)$. On the cutoff boundary $f\ge100s/3$, whereas $f(a^0)=\Gamma\le s/4$. Hence continuity and compactness give an interior minimum $a^p$, of value $F_*\sim\ell\Gamma$ since $T/\ell\to1$ uniformly. At this minimum $B-3F_*G=0$ with zero tangential derivative. Its Hessian is $-3F_*G''$. Integrate \eqref{eq:19.3} along the segment from $a^p$ to any $a\in{\mathcal C}_w$, using $T\le2\ell,\ G(a)\le2H(a)/\ell$. This yields
\begin{equation}\label{eq:19.4}
 F(a)-F_*\ge\frac{F_*}{8H(a)}K_w(a-a^p).
\end{equation}
In particular the minimum is unique and its Hessian has smallest eigenvalue at least $p^{-o(1)}$ by \eqref{eq:19.1}. On a fixed compact weight set the lower bound is $c_K\ell$.

\section{The exact minimum at prescribed weights}\label{sec:prescribed}

We prove \Thm{weights}. The comparison of values alone would place an exact minimizer only within the square root of the approximation error. To prove uniqueness we first cover all competitors of sufficiently low value by one ball, allowing conjugation. On this ball the differentiated expansion controls the Hessian of the full quotient.

\subsection{Passing from the reduced minimum to exact matrix orbits}

Still take arbitrary sequences with all weights of subpower size. Equations \eqref{eq:17.5} and \eqref{eq:18.5} give a comparison triple at
\begin{equation}\label{eq:19.5}
 {\mathcal P}_0:\quad a=a^p,\quad b=0,\quad d_i=0,\quad \alpha=0,\quad
 x=x_0,\quad m_i=k_i .
\end{equation}
Its value is $F_*+O(p^{-1/2+o(1)})$. Here and below $x_0,k_i$ are functions of the current shape and $b$. Consider any competitor no worse than this comparison. It has $J\le p^{o(1)}$ and therefore the representation of \sct{frames}. In that representation $H,t,a_i$ still have subpower size, so $T+2\log t=\ell+o(\ell)$. The last four terms of \eqref{eq:18.5} are nonnegative. It follows from $F_*\sim\ell\Gamma$ and $1\le\Gamma$ that $f(a)/t\le(1+o(1))\Gamma$, so $H(a)\ge1/(6\Gamma)>1/(100s)$ eventually. Thus \eqref{eq:19.4} applies.

For any $t$ of subpower size in $(0,1]$, differentiation in $u$ gives
\[
 -\frac{d}{du}\frac{T+2\log u}{u}=\frac{T+2\log u-2}{u^2}
       \ge\ell/2\qquad(t\le u\le1)
\]
eventually. Integration bounds the first term of \eqref{eq:18.5} below by $F(a)+f(a)\ell\|b\|^2/2$. Each logarithm multiplying $|d_i|^2$ is at least $\ell/2$ by \eqref{eq:17.7}. All positive coefficients and the least eigenvalue of $A$ are at least $p^{-o(1)}$. Since $\Psi$ decreases to zero on $(0,1]$, increases from zero on $[1,\infty)$, and $\Psi''(u)=1/u^2$, we have $\Psi(u)\ge(u-1)^2/8$ on $[1/2,2]$ and a positive lower bound outside. Thus \eqref{eq:18.5} and \eqref{eq:19.4} show that the full vector of local coordinates
\[
              {\mathcal P}=(a,b,d,\alpha,x,m)
\]
is within $p^{-1/4+o(1)}$ of \eqref{eq:19.5}. For $x,m_i$ first apply the square bound to $x/x_0,m_i/k_i$, then use the $p^{o(1)}$ bounds on the derivatives of $x_0,k_i$ in a neighborhood of \eqref{eq:19.5}. Such neighborhoods exist by the elementary formulas and the lower bounds on $H,a_i$ there. Thus every competitor of at most the comparison value lies in this neighborhood in suitable coordinates, even along sequences approaching zero loss.

On the closed ball of radius $p^{-1/8}$ about \eqref{eq:19.5} the inverse formulas are defined, $L>0$, $x,m_i$ are of subpower size and \eqref{eq:18.5} holds in every fixed $C^k$ norm. Indeed the only small variables in the inverse formulas at issue are $h,\nu$, recovered with size at most $p^{-1/2+o(1)}$. The other arguments of the formulas stay in their required positive domains by their initial subpower lower bounds and the mean value theorem. The derivative estimates proved using balls of radius $p^{-1/5}$ apply also with $p^{-1/8}$ by the same finite induction. We use stationarity of $fT$ in the affine section, $dt=0$ at $b=0$ and $\Psi(1)=\Psi'(1)=0$. These give stationarity of $\Phi$ at \eqref{eq:19.5}. Its Hessian there has least eigenvalue at least $p^{-o(1)}$. To check this, use $x/x_0,m_i/k_i$ in place of $x,m_i$, a transformation whose differential and inverse have norm bounded by $p^{o(1)}$. The shape block is bounded below by \eqref{eq:19.4}. The $b$ block has the bound just proved, with no shape cross term at $b=0$ since $t=1-\|b\|^2$. The remaining blocks at the minimum are respectively the positive multiples $2R_i\log(p/(xm_i))$ of the real identity, $A$, and the diagonal entries $P,P_i$ by $\Psi'(1)=0,\ \Psi''(1)=1$. There are no other cross terms, as those terms have a double zero in their displayed variables. The third derivatives are bounded by $p^{o(1)}$. Taylor's theorem and \eqref{eq:18.5} therefore give
\begin{equation}\label{eq:19.6}
          p^{-o(1)} I\le \nabla^2_{\mathcal P}J\le p^{o(1)} I
                    \quad\text{throughout the ball}.
\end{equation}
The gradient at the center is bounded by $p^{-1/2+o(1)}$. The outward derivative at the boundary is positive by \eqref{eq:19.6} integrated on the radius. Thus the continuous function on the ball has its unique minimum at an interior stationary point ${\mathcal P}_*$, with $\|{\mathcal P}_*-{\mathcal P}_0\|\le p^{-1/2+o(1)}$ by the same integration. Every competitor of at most the center value has a representative in this ball, allowing conjugation. This proves global attainment, uniqueness up to the stated actions and
\begin{equation}\label{eq:19.7}
 j_p(w)=F_*+O(p^{-1/2+o(1)}),\qquad
 \widehat A_*=\widehat a^p+O(p^{-1/2+o(1)})
\end{equation}
by \eqref{eq:18.5}--\eqref{eq:18.6}. No compactification of the quotient at $L=0$ is involved.

\subsection{Common range, orientation and transpose}

Every transverse unitary fixing $f_0$ acts on $b,r_i$ by that same unitary, leaving the other unscaled coordinates fixed. This is immediate from the inverse formulas. Invariance of $K$ implies equivariance of $A,g_1$ by differentiation, hence the corresponding orthogonal action on $\alpha$ preserves the ball and the objective. The center is fixed. Uniqueness forces $b=0$ and all residuals $r_i=0$ at the stationary point, using also that $g_1$ has only phase components. If $n=2$ there are no transverse variables and the conclusion holds directly. Thus all $C_i,c_i$ are along $f_0$, and every input has rank two on the same two-plane. Every minimum compresses to two rows and embeds in every size, proving independence of $N$.

The two conjugate orbits are distinct. With $P_i=v_iv_i^*$, the imaginary part of $\tr (P_1P_2P_3)$ is invariant under common unitaries and reverses under conjugation. In the chosen chart it equals
\[
 h^2\big(\Im(\overline{z_2-z_1}(z_3-z_1))+O(p^{-1/2+o(1)})\big).
\]
Indeed multiply the three cyclic Gram entries of $v_h(z_*(I_i))$ and use \eqref{eq:18.6} and its proof. The quadratic imaginary term is the cyclic sum of the imaginary inner products of the ratios divided by $h^2$, and the terms of degree at least four cost $O(h^4p^{o(1)})$. The leading signed double area has magnitude $\sqrt H/2\ge p^{-o(1)}$. Thus there are exactly two ordered orbits, with identical observations.

For symmetry work in the common two-plane. By \eqref{eq:18.6}, $Y_i=\diag (1,\zeta_i)+O(p^{-1/2+o(1)})$, where the unit $\zeta_i$ have mutual distances at least $p^{-o(1)}$. The total has a squared leading gap at least $p^{-o(1)}$, since $1-|\sum w_i\zeta_i|^2=\sum_{i<j} w_i w_j|\zeta_i-\zeta_j|^2$. Choose its matched leading axes first, with positive top entry and the complementary phases near their old values. The basis changes are $I+O(p^{-1/2+o(1)})$ by the two Gram eigenvector formulas and positivity of the original leading entry up to that error. The diagonal approximations persist in these bases.

Transposition preserves all seven norms. It cannot give the conjugate orbit. Otherwise a common unitary equivalence from $\overline{X_i}$ to $X_i^\top$ in these bases would preserve the first axes by simplicity for the total, so it would be diagonal on both sides. Comparing the second diagonal entries after dividing by $w_i$ gives $\zeta_i=\tau\bar\zeta_i+O(p^{-1/2+o(1)})$ for one unit scalar $\tau$. Each $\zeta_i$ then lies within $O(p^{-1/4+o(1)})$ of one of the two square roots of $\tau$, by factorization, contradicting separation of three points. Therefore the transpose is in the original orbit. Again using the total, after cancelling first-axis phases,
\[
 X_i^\top=\diag (1,a')X_i\diag (1,b'),
 \qquad |a'|=|b'|=1.
\]
Comparing the upper right entries shows that common right multiplication by $\diag (1,b')$ makes all inputs symmetric. On a complex symmetric pair sum the simple left leading line is the conjugate of the right one, since transposition interchanges the two lines and conjugates them. Thus the two sets of observed sides at the minimum coincide exactly.

\subsection{Dependence on weights and a common power range}

The smoothness estimates imply that \eqref{eq:19.7} for the value holds in $C^2(w)$. Here are details addressing the dependence of a \emph{global} minimum on the parameters. Work in a local affine parametrization eliminating one $a_i$ with $w_i\ge1/3$ at the base weight. Every fixed-order derivative of $F$ near $a^p$ is bounded by $p^{o(1)}$. Its tangential Hessian has inverse bounded by $p^{o(1)}$, by \eqref{eq:19.4} and the bounded comparison of these two coordinates to the tangent plane. The implicit function theorem applied to $F_a=0$ yields smooth $a^p(w)$, with derivatives of each fixed order bounded by $p^{o(1)}$ by successive differentiation. The same argument applies to ${\mathcal P}_0(w)$ by the formulas and ${\mathcal P}_*(w)$ by \eqref{eq:19.6}, using sufficiently large $p$ for each given number of derivatives. The singular correction is $C^k$ even at a vanishing secondary singular value for $p>2k$ as proved above.

For clarity, these local branches realize the global minima on a neighborhood at each sufficiently large member of the sequence. Indeed every assertion just proved along arbitrary subpower weight sequences holds uniformly also over the closed weight balls of radius $\min_i w_i/4$ about those weights in the affine plane. A failure at arbitrarily late members would select a new sequence with subpower weights contradicting that assertion. This argument applies to the existence, uniqueness, interior and coverage statements and to each stated asymptotic estimate separately. By continuity the local branch for the shape stays interior and hence is the unique critical minimum, since \eqref{eq:19.3} gives strict convexity of $B-3FG$ with the positive critical value held fixed. The matrix branch stays in the corresponding moving ball, where the minimum is unique. This proves the claimed identification without assuming continuity of an infimum on a noncompact domain.

The averaged Hessian of $J$ on the segment from ${\mathcal P}_0$ to ${\mathcal P}_*$ has inverse bounded by $p^{o(1)}$ by \eqref{eq:19.6}. The inverse and its first two weight derivatives have that bound by the fourth-derivative estimates, the bounds on both endpoints, and differentiation of the inverse. Multiplying the inverse by $-\nabla J({\mathcal P}_0)$, which is $O_{C^2(w)}(p^{-1/2+o(1)})$ by \eqref{eq:18.5} and stationarity of $\Phi$ identically in $w$, gives this last bound for the shift. Taylor expansion of the value then proves the same $C^2$ error in \eqref{eq:19.7}.

To deduce the power range of \Thm{weights} with an absolute $\eta$, suppose no such $\eta,p_0$ existed. For each integer $k\ge2$ choose a failure at $p_k\ge k$, increasing to infinity, with $\min w_i\ge p_k^{-1/k}$. The weights have subpower size. Passing to fixed reduced size and applying \eqref{eq:19.7} and the conclusions just proved gives all the assertions with error at most $p_k^{-1/3}$ eventually, a contradiction. This quantifier argument uses the estimates \emph{only} on subpower sequences. In applications to a fixed power range below we use the conclusions \eqref{eq:17.2}, without assuming that all intermediate subpower estimates hold there. Decrease $\eta$ so $0<\eta<1/20$.

\subsection{Stability of the observed lines on compact weight sets}

For $w$ in a fixed compact interior set, $T=\ell+T_0$ with $T_0$ and all fixed-order derivatives bounded on ${\mathcal C}_w$, by \eqref{eq:17.1} and \eqref{eq:19.1}. On a neighborhood of the compact family $a^0$, the equation
\[
                  \partial_a\{f+\tau fT_0\}=0
\]
in the affine section has an analytic solution at $\tau=0$ by \eqref{eq:19.2} and the implicit function theorem. It is the minimizer $a^p$ at $\tau=1/\ell$ for large $p$ by interior uniqueness as above. Finitely many charts cover the compact set, and the branches agree by uniqueness. Thus $a^p-a^0=O_{C^2(w)}(1/\ell)$, and Taylor expansion of the analytic critical value, whose first derivative at zero is $f(a^0)T_0(a^0)$ by stationarity, gives \eqref{eq:1.5}, first line, by \eqref{eq:17.2}. More generally the Taylor series gives every algebraic order in $1/\ell$ with $C^2$ error of the next order since $p^{-1/3}=o(\ell^{-m})$ for each fixed $m$. Formula \eqref{eq:18.2} shows the scale convention in this computation. Using $P=\sum_i P_i$ and $x_0=P/Q$ under an arbitrary common scaling of the squared sides, ${\mathcal L}_0$ scales like a squared side, $Q$ likewise by \eqref{eq:18.4}, while $P$ is invariant and $k_i x_0$ is invariant. This also identifies the constant as $c(w)=\Gamma c_w(b(w))$. At $\bar w=(1/3,1/3,1/3)$ we have $a_i^0=1,\ H=3,\ s=9,\ c(\bar w)=2-\log(3/2)$.

The second estimate in \eqref{eq:1.5} follows from symmetry. Indeed
\[
 \Gamma(\bar w+u)=1+3\|u\|^2+O(\|u\|^3)
 \quad\text{for }\sum_i u_i=0,
\]
by expanding the reciprocals, and $\Gamma>1$ away from $\bar w$ by Cauchy--Schwarz. The derivative of the symmetric function $j_p-\ell\Gamma$ vanishes on the affine plane at $\bar w$, and its second derivatives are bounded there on a fixed neighborhood. Taylor's inequality proves the claim on this neighborhood. On the remainder of any compact interior set it follows from the positive gap of $\Gamma$ and \eqref{eq:1.5}, first line.

We next extract compact bounds from \eqref{eq:18.5} before estimating the distance to the true minimum. On any sequence with $J\le M\ell$ for fixed $M$, \eqref{eq:2.6} and \sct{frames} apply, so \eqref{eq:18.5} gives $J\ge(\ell-o(\ell)) f(a)/t\ge(\ell-o(\ell))\Gamma(w)$. Therefore every weight is bounded below by $c_M>0$ eventually, since $s\le12\Gamma+3$. The bound is uniform by contradiction. In addition $t,H,a_i$ stay bounded away from zero and infinity, by $f\ge1,\ B\ge1,\ H\le4a_i a_j$ and normalization. The $d_i$ are bounded since their coefficients in \eqref{eq:18.5} are at least $c_M\ell$. From $P,P_i\ge c_M$, \eqref{eq:18.5} gives $\Psi(x/x_0),\Psi(m_i/k_i)\le C_M\ell$. In particular $x,m_i\le C_M'\ell$, since $\Psi(u)/u\to1$ as $u\to\infty$.

Fix $K,M$ as in \eqref{eq:17.3}. Along every sequence in that band we have the compact bounds just proved. In particular all $a_i,H,t$ are in compact positive intervals and $\|d\|$ is bounded. We may have $H<1/(100s)$ when $M$ is large. To apply \eqref{eq:19.4} on this band simply take the smaller cutoff $\min(1/(100s),c_M/2)$, where $c_M>0$ is a uniform lower bound for $H$ here. The proof of \eqref{eq:19.3} applies verbatim on this convex section since all parameters are compact, and integration from $a^p$ gives \eqref{eq:19.4} on the larger section. With $e=J-j_p(w)\ge0$, \eqref{eq:18.5}, \eqref{eq:19.4} and \eqref{eq:19.7} imply
\begin{equation}\label{eq:19.8}
 \begin{aligned}
 e+O(p^{-1/2+o(1)})\ge c_{K,M}\Big(&\ell(\|a-a^p\|^2+\|b\|^2+\|d\|^2)+\|\alpha\|^2\\
              &+\Psi(x/x_0)+\sum_i\Psi(m_i/k_i)\Big).
 \end{aligned}
\end{equation}
Indeed the phase and residual Hessian from \eqref{eq:18.1} is bounded below on this compact family, the logarithms are at least $\ell/2$, and the bound for $b$ follows by integrating the derivative of $(T+2\log u)/u$ from $t$ to $1$.

If $e\ge p^{-1/3}$, the error in \eqref{eq:19.8} can be absorbed into the left. The limiting columns in \eqref{eq:18.6} depend in a Lipschitz manner on $a,b,d$ on this family. To see the uniform Lipschitz bound, use the displayed triangle reconstruction, $c_i=b+\sqrt t(z_i-o)f_0/R_z$ at zero residual, and integrate its bounded differential on segments. The lower bounds for $H$ and $t$ persist on those segments by concavity on the section and on the $b$-ball. The same holds for $\widehat a$. Compare to \eqref{eq:19.5}, then to the true minimum by the shift bound in this section. The errors in \eqref{eq:18.6} and in that shift have squares $O(p^{-1+o(1)})=o(e/\ell)$. Undo the same common isometries and, if used, conjugation on the chosen minimizing triple. Thus the left side of \eqref{eq:17.3} is bounded by $C_{K,M} e/\ell$.

If $0\le e<p^{-1/3}$, \eqref{eq:19.8} and the quadratic bound for $\Psi$ place ${\mathcal P}$ within $O_{K,M}(p^{-1/6})$ of \eqref{eq:19.5}. In particular it lies in the ball of \eqref{eq:19.6}. Use the norm on variations with square
\[
 \|\delta{\mathcal P}\|_{\ell}^2
   =\ell(\|\delta a\|^2+\|\delta b\|^2+\|\delta d\|^2)
      +\|\delta\alpha\|^2+|\delta x|^2+\|\delta m\|^2 .
\]
At \eqref{eq:19.5} the Hessian of $\Phi$ is bounded below by $c_K$ in this metric by the block computation before \eqref{eq:19.6}. Indeed replacing $x,m_i$ by their ratios and reversing that change have differentials bounded uniformly in this metric on the compact family. The third derivatives in the ordinary metric are $O_K(\ell)$ on these shrinking balls by \eqref{eq:18.5} and the smooth formulas. Hence the lower bound persists for $J$ on the segment from ${\mathcal P}_*$ to ${\mathcal P}$ by \eqref{eq:18.5}, since $\ell p^{-1/8}=o(1)$. Integration from the stationary point gives $e\ge c_K'\|{\mathcal P}-{\mathcal P}_*\|_\ell^2$. The matrix and observation maps in \eqref{eq:18.6} have differential norm $O_K(1/\sqrt\ell)$ in this metric. Their leading terms depend only on $a,b,d$ at fixed weights, and the derivative errors are $O(p^{-1/2+o(1)})$. Integration proves the same distance and observation bound, including $e=0$. Since $e/\ell\le M(1-j_p(w)/J)$, this proves \eqref{eq:17.3}. The estimate for the minimizing observations follows from \eqref{eq:19.7} and $a^p-a^0=O_K(1/\ell)$.
For distance alone one can remove the condition $J\le M\ell$ in \eqref{eq:17.3}. Choose $M$ larger than twice the maximum of $\Gamma$ on the compact weight set. In the complementary range $1-j_p(w)/J$ is bounded below and any two normalized triples have squared distance at most eight, since $\|X_i\|_2\le\sqrt2\,w_i$.

\begin{cor}\label{cor:simplex}
Uniformly on the closed simplex and in $N\ge2$,
\begin{equation}\label{eq:1.6}
 \frac{3\ell}{p}\sup_{\|X_i\|_p=w_i,\ L>0}\frac{L}{D}
       =\frac{1}{\Gamma(w)}+o(1),
\end{equation}
with boundary value zero for $1/\Gamma$ and empty supremum zero.
\end{cor}
\begin{proof}
For sequences with interior limiting weights use \eqref{eq:1.5}. If the weights approach the boundary, any positive lower bound on the left along a subsequence would supply triples with $J\le M\ell$ for some fixed $M$, contradicting the uniform positive lower bound on the weights for $J\le M\ell$. Compactness of the simplex gives uniformity.
\end{proof}

\section{Uniform convexity near the equilateral triangle}\label{sec:local}

The logarithm in the leading coefficient can be seen directly in \eqref{eq:18.5}. At a fixed positive fraction of the sharp quotient the variables $x,m_i$ may still approach zero or infinity. We remove this difficulty before identifying the exact extremizers.

\subsection{First-order localization}
By \eqref{eq:1.5} and Corollary~\ref{cor:simplex}, $j_p^*/\ell\to1$. In fact $j_p^*=j_p(\bar w)$ for all sufficiently large $p$. Every competitor with $J\le j_p(\bar w)$ has weights in a fixed compact subset of the open simplex by the proof of \eqref{eq:1.6}, and \eqref{eq:1.5} selects $\bar w$ uniquely there. The one-dimensional cases were excluded after Lemma~\ref{lem:contact}. Thus the general orbit theorem already gives two ordered maximizing orbits. We next identify their matrices and obtain a quantitative neighborhood of them.

On any sequence with $J/\ell\to1$, the compact bounds in \sct{prescribed} and \eqref{eq:18.5} give
\begin{equation}\label{eq:loc}
 \begin{gathered}
 w\to\bar w,\qquad a\to\mathbf1,\qquad b,d\to0,\qquad \|\alpha\|=o(\sqrt\ell),\\
 x+\sum_i m_i+|\log x|+\sum_i|\log m_i|=o(\ell).
 \end{gathered}
\end{equation}
Indeed $f(a)/t\ge\Gamma(w)\ge1$, with a unique minimizing shape by \eqref{eq:19.2}, and the other costs in \eqref{eq:18.5} are nonnegative. Their coefficients are bounded below, with the coefficient of each $|d_i|^2$ at least $c\ell$. The last assertion uses the two tails of $\Psi$ and compact positive bounds for $x_0,k_i$. At the limiting shape
\[
 H=3,\quad B=9,\quad {\mathcal L}_0=1/6,\quad P=1,\quad
 P_i=1/3,\quad R_i=4/3,\quad x_0=6,\quad k_i=1/4 .
\]
Consequently $L/h^2\to1/6$ and $A_i^2/L,B_i^2/L\to6$ by the formulas for the lines following \eqref{eq:18.6}. In particular all possible losses satisfy
\begin{equation}\label{eq:1.2b}
                   \log(1/L)\sim\ell,\qquad L=o(\ell/p).
\end{equation}
We realize every such loss in \sct{model}.

Here is a test of first-order equality in the original data. For unit inputs $Y_i=X_i/w_i$, write $\lambda_i^+\ge\lambda_i^-$ for their singular values, $n_i=(\lambda_i^-)^p$, and $\sigma_i$ for the sine between the leading right line of $Y_i$ and the leading eigenline of $(v_jv_j^*+v_kv_k^*)/2$. Then $J/\ell\to1$ is equivalent to $w\to\bar w$, $L\to0$, $A_i^2/L\to6$ and
\begin{equation}\label{eq:1.2a}
 \begin{aligned}
 \log(1/n_i)&\sim\ell,\quad n_i=o(\ell L),\quad \sigma_i^2=o(L),\\
 \|Y_i v_j-u_j\|^2&=o(\ell L/p)\quad(i\ne j).
 \end{aligned}
\end{equation}
We require the indicated lines to be simple and the weights and masses positive eventually. To prove this put $h_i=(1-|\langle v_j,v_k\rangle|)/2$. Testing the pair sums on their leading lines gives
\[
 \begin{aligned}
 D+E_{\mathrm{pair}}&=\tfrac12\sum_iw_i\sum_{j\ne i}\|Y_i v_j-u_j\|^2
                         +\sum_iw_i Q_i,\\
 Q_i&=(1-h_i)(1-(\lambda_i^+)^2)+h_i(1-(\lambda_i^-)^2)\\
 &\quad +(1-2h_i)((\lambda_i^+)^2-(\lambda_i^-)^2)\sigma_i^2 ,
 \end{aligned}
\]
where $E_{\mathrm{pair}}\ge0$ is the sum of the differences between pair Schatten and operator norms. The identity follows by tracing $I-Y_i^*Y_i$ against the mean of the two projections, whose eigenvalues are $1-h_i,h_i$. At first-order equality $E_{\mathrm{pair}}=O(e^{-cp})$ by the limiting gap of the pairs in \eqref{eq:18.6}, and the first two mass conditions follow from \eqref{eq:loc}. Hence $h_i\sim3L/2$ and $1-(\lambda_i^-)^2\sim2\ell/p$. The middle terms alone account for $(3+o(1))\ell L/p$. All remaining nonnegative terms have smaller order, proving necessity since the squared singular gap is asymptotic to $2\ell/p$. Conversely the conditions give $1-(\lambda_i^+)^2=O(n_i/p)=o(\ell L/p)$, so dropping $E_{\mathrm{pair}}$ gives $\limsup J/\ell\le1$. The lower limit follows from $j_p^*/\ell\to1$.

\subsection{Coordinates for the shape}
Near the positive orientation of the equilateral triangle, parametrize the circumcircle by
\[
   \zeta_i=\omega_i e^{\ii\tau_i},\qquad \sum_i\tau_i=0,\qquad
   e_i=|\zeta_j-\zeta_k|^2,\qquad a_i=e_i/(w\cdot e).
\]
The common phase that makes $z_2-z_1$ positive in the inverse formulas is a smooth function $e^{\ii\chi(\tau)}$, so $(z_i-o)/R_z=e^{\ii\chi}\zeta_i$. These are local coordinates because $\dot e_i=\sqrt3(\dot\tau_k-\dot\tau_j)$ at zero, with zero sum and $\sum \dot e_i^2=9\sum\dot\tau_i^2$. The differential of $e\mapsto\widehat e$ on that plane is division by nine. Let
\[
 y=(w-\bar w,\tau,b,d),\qquad P_{\mathrm{tot}}(y)=f(a)/t+\sum_iR_i|d_i|^2 .
\]
We claim the expansion
\begin{equation}\label{eq:9.5}
 \begin{aligned}
 P_{\mathrm{tot}}(y)&=1+\mathcal P(y)+O(\|y\|^3),\\
 \mathcal P(y)&=3\|w-\bar w\|^2+\tfrac23\|\tau\|^2+
                    \|b\|^2+\tfrac43\sum_i|d_i|^2 .
 \end{aligned}
\end{equation}
Indeed the derivative of $b(w)$ on the affine weight plane vanishes at $\bar w$ by \eqref{eq:13.1}, since there $\lambda=1/9$ and $d\lambda=ds=0$. In \eqref{eq:14.2} the coefficients $g_i$ are all six and $3H(\widehat e)=1$ at the base. Thus the shape term is $6\|\dot e/9\|^2=2\|\dot\tau\|^2/3$. The expansion of $\Gamma$, $t=1-\|b\|^2$ and $R_i(0)=4/3$ give the rest.

\subsection{Four scalar coordinates}

Let
\[
 \Psi(t)=t-1-\log t,\qquad
 \varphi(t)=\sgn (t-1)\sqrt{2\Psi(t)}\quad (0<t<\infty).
\]
At one put $\varphi(1)=0$. This is an increasing smooth bijection to $\mathbb R$. Indeed $\Psi'(t)=1-1/t$, $\Psi''(1)=1$, so $\varphi(t)=(t-1)$ times a smooth positive function equal to one at one, and the limits at zero and infinity are $-\infty,+\infty$. Its derivative is positive everywhere. Write $T_{\mathrm{inv}}$ for the smooth inverse, used only for the four scalar coordinates. For $F=T_{\mathrm{inv}},\log T_{\mathrm{inv}}$ we have
\begin{equation}\label{eq:7.1}
 |F(z)|\le C(1+z^2),\quad |F'(z)|\le C(1+|z|),\quad |F''(z)|\le C.
\end{equation}
Also $\sqrt{T_{\mathrm{inv}}(z)}\le C(1+|z|)$ and both its first and second derivatives are bounded. To prove this put $t=T_{\mathrm{inv}}(z)$, so $\log t=t-1-z^2/2$. For $t\ge2$ the continuous ratio $\Psi(t)/t$ has positive infimum by its limit one, giving $t\asymp z^2$. For $t\le1/2$ one has $t\le e^{-z^2/2}$. Away from $t=1$ use
\[
 T_{\mathrm{inv}}'=\frac{zt}{t-1},\qquad T_{\mathrm{inv}}''=\frac{t}{t-1}-\frac{z^2 t}{(t-1)^3}.
\]
These formulas give \eqref{eq:7.1} on both tails and give the square root bounds by differentiation, since on the small tail both derivatives of $T_{\mathrm{inv}}$ are $O((1+z^2)t)$. The intermediate interval is compact with smooth inverse.

Let $Y$ without index denote a real vector and use the coordinates
\begin{equation}\label{eq:7.2}
 Y=\sqrt\ell\,y,\qquad z'_0=\varphi(x/x_0),\qquad
 z'_i=\varphi(m_i/k_i),\qquad Z=(\alpha,Y,z').
\end{equation}
Here $x_0,k_i$ are evaluated at the current $y$. For $n$ rows the real dimensions of the three groups are $6(n-2)+2$, $2(n-2)+10$ and four, totaling $8n$.

\begin{prop}[Uniform convexity and coverage]\label{prop:ball}
There are absolute $\varepsilon,\delta_0,c,C>0$ such that, for all sufficiently large real $p$, the inverse map in \eqref{eq:7.2} defines normalized triples with $L>0$ on $\|Z\|\le\varepsilon\sqrt\ell$. Their quotient $\mathcal J_p=J_p(X(Z))$ satisfies
\begin{equation}\label{eq:hess}
                 cI\le\nabla^2\mathcal J_p\le CI .
\end{equation}
Every normalized triple in two columns with
\begin{equation}\label{eq:7.5}
              L>0,\qquad J\le(1+\delta_0)\ell
\end{equation}
has a representative with $\|Z\|\le\varepsilon\sqrt\ell/2$, allowing common unitaries, range reduction and complex conjugation.
\end{prop}

\begin{proof}
The inverse relations are $x=x_0T_{\mathrm{inv}}(z'_0)$, $m_i=k_iT_{\mathrm{inv}}(z'_i)$ and $\nu=\alpha/\sqrt p+hg_1$. For small fixed $\varepsilon$ the data $w,a,t$ stay in compact positive ranges with $H$ bounded below. By \eqref{eq:7.1}, $x,m_i\le C\ell$ and $|\log x|+\sum|\log m_i|\le C\ell$. Thus $h^2\ge p^{-C}$, $\|\nu\|+h\le C\sqrt{\ell/p}$ and $0<h^2m_i<1/2$. In particular the matrix formulas are defined. Write $T_0(a)=T(a)-\ell$. We claim that on this entire ball
\begin{equation}\label{eq:7.3}
 \begin{aligned}
 \mathcal J_p(Z)&=\tfrac12\langle\alpha,A(y)\alpha\rangle+
                   \ell P_{\mathrm{tot}}(y)+V(y,z')+o_{C^2(Z)}(1),\\
 V&=P(T_0(a)+2\log t)+\tfrac12P(z'_0)^2+
                 \tfrac12\sum_iP_i(z'_i)^2\\
   &\quad-\sum_i R_i|d_i|^2\log(xm_i).
 \end{aligned}
\end{equation}
Here $A(y)$ denotes the Hessian $K_{\nu\nu}$ used in \eqref{eq:18.5}. The $C^2$ assertion needs care because the reciprocals of $x,m_i$ may grow as powers of $p$. In the Taylor proof of \eqref{eq:18.5} the quantities $h,\nu$ have $C^2(Z)$ norms $O(\sqrt{\ell/p})$ by \eqref{eq:7.1} and the bounds on the square root of the inverse. The $C^2$ norms of the independent singular parameters $u',v'$ are $O(\ell/p)$, since their formulas involve $\log x,\log m_i$ and the analytic function $-\log(1-u)/u$ at $u=xm_i/p$. In particular $pv'_i-m_i=O_{C^2}(\ell^3/p)$. The Taylor products after multiplication by $p$ cost $O_{C^2}(\ell^{3/2}/\sqrt p+\ell^2/p)$. All squared singular ratios of the sums are bounded by a fixed constant less than one. The norm corrections remain exponentially small with two derivatives after division by $h^2$, which costs at most a polynomial in $p$. Also $L/h^2$ stays positive by \eqref{eq:18.2}. This proves \eqref{eq:7.3} by substitution.

Put $k_0=2-\log(3/2)$. At $y=0$,
\[
                 V(0,z')=k_0+\tfrac12(z'_0)^2+\tfrac16\sum_i(z'_i)^2.
\]
The bounds \eqref{eq:7.1} give
\[
 \|V_{z'z'}(y,z')-V_{z'z'}(0,z')\|\le C\|y\|,\quad
 \|V_{yz'}\|\le C(1+\|z'\|),\quad
 \|V_{yy}\|\le C(1+\|z'\|^2).
\]
Each $Y$ derivative costs $\ell^{-1/2}$. The mixed and $Y,Y$ derivatives contributed by the first term of \eqref{eq:7.3} are bounded by $C(\|\alpha\|/\sqrt\ell+\|\alpha\|^2/\ell)$. Hence the Hessian differs from
\[
    \diag(A(y),\nabla^2 P_{\mathrm{tot}}(y),1,1/3,1/3,1/3)
\]
by at most $C(\varepsilon+\varepsilon^2+\ell^{-1/2})+o(1)$ in operator norm. The diagonal blocks at zero are positive definite by \eqref{eq:18.1} and \eqref{eq:9.5}. Continuity, followed by a choice of small $\varepsilon$ and then large $p$, proves \eqref{eq:hess}. In particular on any ball of radius $o(\sqrt\ell)$ the Hessian converges uniformly to
\[
           H_{\mathrm{loc}}=\diag(A(0),\nabla^2 P_{\mathrm{tot}}(0),1,1/3,1/3,1/3).
\]

Finally \eqref{eq:loc} gives $\|Z\|=o(\sqrt\ell)$ on every sequence with $J/\ell\to1$. If coverage failed, take exceptions with $p\ge k$ and $J\le(1+1/k)\ell$. The lower bound $J\ge j_p^*$ forces $J/\ell\to1$, a contradiction after passage to a fixed reduced size.
\end{proof}

\section{The exact model and the all-orders expansion}\label{sec:model}

\subsection{Three phases}
In this section $s$ again denotes the model parameter, $n$ the common unnormalized norm, and $\beta=\ell/p$. Use $k_0=2-\log(3/2)$.
Write $T_i(s,d)$ for the matrix of \Thm{sharp} with $s,d$ taken as independent parameters. Here $d$ again denotes a singular value. The matrix formula extends continuously to $0\le d\le1$ for $0\le s\le1$, irrespective of the sign of $A$.

\noindent\textbf{Comparison with Eriksson.} In \cite[Theorem 5.1(3), pp.~10--11]{eriksson}, both the rank-one construction and its scaled-unitary dual use these three phases. Put $E=\diag (1,-1)$, $\omega=e^{2\pi\mathrm{i}/3}$ and reverse the root indexing by $k\equiv-(i-1)\pmod 3$. Thus $\omega^k=\bar\omega_i$, $\omega^{2k}=\omega_i$. Write $\beta_E>0$ for Eriksson's $\beta$, distinct from $\ell/p$. His rank-one construction uses the ordinary transpose of $(1,\beta_E\omega^k)^\top$ in the outer product. The family is
\[
 A_k(\beta_E)=
 \begin{pmatrix}1&\beta_E\omega^k\\ \beta_E\omega^k&\beta_E^2\omega^{2k}\end{pmatrix}
 =(1+\beta_E^2)\,T_i\!\left(\frac{\beta_E^2}{1+\beta_E^2},0\right)E .
\]
Indeed the three entries $(A,B,C)$ at these parameters are $(1,\beta_E,-\beta_E^2)/(1+\beta_E^2)$. The identity also holds at $\beta_E=0$ by continuity. Equation (17) takes $\beta_E=\sqrt2$. For the dual construction let $\widetilde A_k=A_k(1/\sqrt2)$. Since $\sum_k\widetilde A_k=\diag (3,0)$,
\[
 \sum_{j\ne k}\widetilde A_j-\widetilde A_k
 =\begin{pmatrix}1&-\sqrt2\,\omega^k\\-\sqrt2\,\omega^k&-\omega^{2k}\end{pmatrix}
 =\sqrt3\,E\,T_i\!\left(\frac{1-1/\sqrt3}{2},1\right).
\]
Here $A=C=1/\sqrt3$, $B=\sqrt{2/3}$, and the two columns are orthogonal of length $\sqrt3$ after scaling. The reflection $E$ acts on the right in the rank-one identity and on the left in the unitary identity. Both operations and the common scalings preserve $L/D$ when defined. These are boundary members of the family. The interior optimization and the reduction from \emph{all} complex rectangular two-column triples to its unique minimizing parameters are the content of \Thm{sharp}. In fact \eqref{eq:7.5} excludes any triple containing a nonzero input of rank one or one with equal singular values on the two-dimensional domain from this entire near-optimal range, since every input there has distinct positive singular values. The smaller singular mass $d^p/(1+d^p)$ after unit normalization equals $0$ and $1/2$ on the respective boundaries. At the optimum it is asymptotic to $3/(2p)$.

For $\zeta=\omega_i$, $x=\sqrt s$ and $c=\sqrt{1-s}$ the factorization is
\[
 T_i(s,d)=\begin{pmatrix}A&-B\bar\zeta\\B\bar\zeta&C\zeta\end{pmatrix}
 =
 \begin{pmatrix}c&-\zeta x\\\bar\zeta x&c\end{pmatrix}
 \begin{pmatrix}1&0\\0&d\zeta\end{pmatrix}
 \begin{pmatrix}c&-\bar\zeta x\\\zeta x&c\end{pmatrix}.
\]
The outer factors are unitary. Thus all three norms equal $n=(1+d^p)^{1/p}$. The full sum is $\diag (3A,0)$. The pair omitting $\zeta$ is
$\left(\begin{smallmatrix}2A&B\bar\zeta\\-B\bar\zeta&-C\zeta\end{smallmatrix}\right)$.
Multiply on the left by $\diag (1,-\zeta)$ and on the right by $\diag (1,\zeta)$ to obtain the real symmetric matrix
$\left(\begin{smallmatrix}2A&B\\B&C\end{smallmatrix}\right)$.

The parameters of a model with $0<d<1$ and $A\ne0$ can be read from the triple. In the two-column convention $d=s_2(X_i)/s_1(X_i)$. Let $P$ be the right support projection of the total and $P_i$ the leading right line projection of $X_i$. Then $s=1-\tr PP_i$. Indeed in the displayed form the total has right line $e_1$ and the leading right vector of $T_i$ is $(\sqrt{1-s},-\sqrt s\,\omega_i)^\top$ by the factorization above. Consequently, once the classification is proved, extending the family to $0\le s,d\le1$ produces no other parameter pair for the optimum. The zero total at $A=0$ is invariant and does not occur at \eqref{eq:A}.

Write $\gamma=1-d$ and $a_s=(1+d)s$ as in \Thm{sharp}. Evaluation of the characteristic polynomial at two gives the exact identity
\begin{equation}\label{eq:8.1}
 (2-\lambda_+)(2-\lambda_-)
 =2a_s(2-d+a_s)-(1+d)^2s(1-s)
 =3(1+d)s[1-d+(1+d)s].
\end{equation}
Indeed $B^2=(1+d)a_s-a_s^2$. As $s,\gamma\downarrow0$, the smaller eigenvalue is $d+O(s)$ because $\lambda_-=C-2B^2/(\sqrt{(2A-C)^2+4B^2}+2A-C)$ and $2A-C=2-d-a_s\ge1/2$ eventually. Thus $2-\lambda_-=1+O(\gamma+s)$ is bounded below by $1/2$ and
\[
 2-\lambda_+=6\gamma s+12s^2+O(\gamma^2s+\gamma s^2+s^3).
\]
Here the coefficient of $\gamma s$ in the numerator is $3(2-\gamma)$ and that of $s^2$ is $3(2-\gamma)^2$. Division changes the estimate by at most $C(\gamma+s)(\gamma s+s^2)$. The eigenvalues converge to $2,1$ in descending order, so the pair norm differs from $\lambda_+$ by $O((3/4)^p)$ by concavity. These estimates are uniform as $\gamma,s\downarrow0$.

Prescribe any positive $\lambda=\lambda(p)$ satisfying \eqref{eq:1.2b} in place of $L$. Choose
\[
 \gamma=\frac{\log(1/\lambda)}p,\qquad d=1-\gamma,\qquad
 n=(1+d^p)^{1/p},\qquad s=\frac{n\lambda-(n-1)}{1+d}.
\]
Here $\gamma\sim\beta$, $0\le n-1\le d^p/p\le\lambda/p$ and $s\sim\lambda/2$, so $0<s<1$ eventually. After dividing each matrix by $3n$, the total loss is exactly $(n-1+(1+d)s)/n=\lambda$. By the uniform expansion of the larger pair eigenvalue above,
\[
 D=\frac{2(n-1)+6\gamma s+O(\gamma^2s+s^2)}{n}+O((3/4)^p)
   \sim3\beta\lambda .
\]
Indeed $s=o(\beta)$ and $\lambda=p^{-1+o(1)}$. This realizes the prescribed losses of \eqref{eq:1.2b}. For example $L=1/(p\log p)$ and $L=\sqrt{\log p}/p$ are both possible.

\subsection{The two-parameter problem}

Return to $r=1/p$ and the scalar parameters $\sigma,m$ of \Thm{sharp}. The factorization above shows that $J_p$ on $T_i$ is $\mathfrak j_p(\sigma,m)$, since the total and the sum of pair deficits before normalization are respectively $3(n-A)$ and $3(2n-(|\lambda_+|^p+|\lambda_-|^p)^{1/p})$. For parameters in $\mathcal K$ and large $p$ all inequalities $0<s,d<1$, $A>0$, $\lambda_+>\lambda_->0$ hold by the definitions and the limits of the eigenvalues. In particular $n-A>0$. We first show
\begin{equation}\label{eq:8.3}
 \mathfrak j_p-\ell\ \longrightarrow
 q_0(\sigma,m)=\sigma-\log m+2m/(3\sigma)
 =k_0+\Psi(\sigma)+\Psi(2m/(3\sigma))
\end{equation}
in $C^2$ on $\mathcal K$.

To see the smooth structure and obtain all orders, use independent real $r,u$ near zero and put
\[
 d=e^{-u+r\log m},\quad a_s=(1+d)\sigma r/2,\quad
 n=\exp(r\log(1+mr)),\quad Y=2-\lambda_+ .
\]
By \eqref{eq:8.1} and the trace of the pair matrix, $Y$ is the analytic root near zero of
\[
 Y(2-d+3a_s-Y)=3a_s(1-d+a_s).
\]
The derivative in $Y$ of the left side at $r=u=Y=0$ is one for every parameter pair in $\mathcal K$. The small root is given by the quadratic formula with the negative sign before the square root, so compactness gives one real analytic branch on a neighborhood of $\{(0,0)\}\times\mathcal K$. When $u=r\ell$ it is the larger-eigenvalue gap by continuity. In particular $Y=0$ for $r=0$ and all small $u$. Consequently
\[
 F(r,u,\sigma,m)=\frac{2(n-1)+Y}{3(n-1+a_s)}
\]
has a real analytic extension by canceling $r$ in numerator and denominator. The divided denominator is $3(1+e^{-u})\sigma/2>0$ at $r=0$. Since $n-1=O(r^2)$ and $Y/a_s=3(1-d+a_s)/(2-d+3a_s-Y)$ for $r\ne0$, one has
\begin{equation}\label{eq:8.4}
 F(0,u,\sigma,m)=f(u)=\frac{1-e^{-u}}{2-e^{-u}},\qquad
 F(r,u,\sigma,m)=f(u)+r H(r,u,\sigma,m),
\end{equation}
where $H$ is real analytic. The key fact is that $f$ is independent of the two optimization parameters. At $u=0$,
\[
 n-1=mr^2+O(r^3),\quad a_s=\sigma r+O(r^2),\quad
 Y=3\sigma(\sigma-\log m)r^2+O(r^3),
\]
so $H(0,0,\sigma,m)=q_0(\sigma,m)$. For $u=r\ell$ the full pair norm changes $F/r$ by $O_{C^2(\sigma,m)}(e^{-c/r})$. Indeed $\lambda_-/\lambda_+$ stays in a compact subinterval of $(0,3/4)$ uniformly on $\mathcal K$ for small $r>0$, and differentiating its $1/r$ power twice costs at most a fixed power of $1/r$ times $(3/4)^{1/r}$. The denominator $3r(n-1+a_s)$ is bounded below by $c r^2$ and has bounded derivatives. The exponential absorbs all these polynomial factors. This proves \eqref{eq:8.3} since $f(r\ell)/r=\ell+O(r\ell^2)$ and $H(r,r\ell,\cdot)=q_0+O_{C^2}(r\ell)$.

On $\mathcal K$ we have
\[
 (q_0)_{\sigma\sigma}=\frac{4m}{3\sigma^3}>0,\qquad
 \det\nabla^2q_0=\frac{4(3\sigma-m)}{9\sigma^4 m}>0 .
\]
Thus $\nabla^2q_0\ge cI$ throughout the rectangle by compactness, and \eqref{eq:8.3} gives the same bound with $c/2$ for $\mathfrak j_p$ for all large $p$. At the center $(1,3/2)$ the gradient is $O(r\ell)$ by \eqref{eq:8.4} and $\nabla q_0=0$ there. On a closed ball of radius $1/20$ about the center the outward radial derivative is at least $c/40-O(r\ell)>0$ on the boundary, by integration of the Hessian along radial segments. The minimum over the ball therefore gives an interior critical point $(\sigma_p,m_p)$ with distance $O(r\ell)$ from the center, by the Hessian lower bound on the segment from the center. Strict convexity makes this the unique minimum on all of $\mathcal K$.

\subsection{Stationarity in every matrix entry}

We use the finite-dimensional argument behind Palais's principle of symmetric criticality~\cite{palais}. It proves stationarity in every matrix entry. To deduce the global classification we will also use \eqref{eq:7.5}, which covers competitors with no symmetry assumption. Work first in the real vector space of triples of complex $2\times2$ matrices, with the real Hilbert--Schmidt inner product summed over the three entries. At the constructed point the objective is differentiable on the ambient space, as all inputs and sums are nonzero and $L>0$. In particular the possibly vanishing smaller singular value of the total causes no problem, since its squared value is smooth at the simple top eigenvalue and $x^{p/2}$ is differentiable from the right with zero derivative at zero for $p>2$.

Let $\omega=\omega_2$, $D_0=\diag (1,\bar\omega)$ and $D_1=\diag (1,-1)$. The triple is fixed by the following real-linear orthogonal symmetries of $J_p$.
\begin{itemize}
\item Replace the entry at $i+1$ by $D_0 X_i D_0$ for all $i$ cyclically.
\item Conjugate entries and interchange indices 2 and 3.
\item Apply $X_i\mapsto D_1 X_i^\top D_1$ to every entry.
\end{itemize}

Each preserves the norms in the objective up to permutation. The first fixed-point equation determines entries two and three from the first matrix. The second requires the first matrix to be real, and the third requires its off-diagonal entries to be negatives of each other. These conditions suffice since $D_0^3=I$, $\overline{D_0}=D_0^{-1}$ and $D_0,D_1$ commute. The joint fixed subspace therefore has real dimension three, with first matrix $\left(\begin{smallmatrix}A&-B\\ B&C\end{smallmatrix}\right)$. By differentiating invariance, the gradient at the fixed point belongs to this same subspace.

Positive common scale $\rho$ and the two parameters of \Thm{sharp} give local coordinates on the subspace at this point. Indeed for coordinates $(A',B',C')=\rho(A,B,C)$,
\[
 \begin{gathered}
 D'=A'-C'=\rho(1-d),\qquad R'=\sqrt{(A'+C')^2+4(B')^2}=\rho(1+d),\\
 s=\frac{1-(A'+C')/R'}2 .
 \end{gathered}
\]
Here $B'>0$, so there is no sign ambiguity. Recover $\rho=(R'+D')/2$, $d=(R'-D')/(R'+D')$, $\sigma=2ps$ and $m=pd^p$ smoothly for fixed $p$. The scale derivative vanishes by homogeneity, and the two remaining derivatives vanish at the critical point of $\mathfrak j_p$. The gradient is both in and orthogonal to the joint fixed subspace, hence zero. After embedding into any larger number of rows, reflection of the added rows fixes the triple and preserves $J_p$, so the gradient has zero entries in the added rows. Its first two rows vanish by the preceding argument. This proves full stationarity, preserved under common scaling.

\subsection{Global classification}
The normalized stationary model has value $\ell+k_0+o(1)$ by \eqref{eq:8.3}. It therefore has a representative $Z_p^*$ in the smaller ball of Proposition~\ref{prop:ball} in every reduced size. Its pulled back gradient is zero by ambient stationarity. Every competitor of at most this value has a representative in the same ball. Taylor's integral formula from $Z_p^*$ on the larger ball gives
\begin{equation}\label{eq:E}
 c\|Z-Z_p^*\|^2\le\mathcal J_p(Z)-\mathcal J_p(Z_p^*)
                      \le C\|Z-Z_p^*\|^2 .
\end{equation}
Thus equality requires $Z=Z_p^*$ and the model gives the global minimum. Reversing the changes of bases and range reduction recovers precisely the claimed triples. Complex conjugation of the model interchanges its last two entries, and cyclic permutations are implemented by diagonal unitaries. These two ordered orbits are distinct by the orientation argument of \sct{prescribed}. Conversely all the stated operations preserve the quotient. This proves \eqref{eq:A} and the classification including rectangular sizes. The case $D=0$ is covered separately in \sct{duality}.

\subsection{Higher orders}

The analytic implicit function theorem applied to $\nabla_{\sigma,m}H=0$ at $(0,0,1,3/2)$ gives an analytic pair $z(r,u)$ with $z(0,0)=(1,3/2)$ by \eqref{eq:8.3}--\eqref{eq:8.4}. It stays in $\mathcal K$ for small $|r|+|u|$. When $u=r\ell$ it differs from $(\sigma_p,m_p)$ by $O(e^{-c/r})$ because the gradient of the full objective there is of that order and the full Hessian is bounded below by $cI/2$ on the segment. Consequently, with $H_*(r,u)=H(r,u,z(r,u))$,
\begin{equation}\label{eq:8.6}
 \frac p{3C_p^{[2]}}=\frac{f(r\ell)}r+H_*(r,r\ell)+O(e^{-c'/r}).
\end{equation}
The change in value is bounded by the shift times a bounded parameter gradient. For any fixed integer $k\ge0$, in \eqref{eq:8.6} expand $f$ to degree $k+1$ and $H_*$ to total degree $k$. Their Taylor remainders after substitution and division where indicated are $O_k(r^{k+1}\ell^{k+2})$ and $O_k(r^{k+1}\ell^{k+1})$ for $\ell\ge1$. The exponential is smaller than either for sufficiently small $r$. This proves the claimed all-orders prescription including the degree bound.

For the first correction it suffices to evaluate $\mathfrak j_p$ at the center, since the parameter shift is $O(r\ell)$, the Hessian is bounded and the gradient at the optimum vanishes. This costs $O(r^2 \ell^2)$. At $\sigma=1,m=3/2$ write $g=\ell-\log(3/2)$. Then
\[
 \begin{aligned}
 n-1&=\tfrac32r^2-\tfrac98r^3+O(r^4),\\
 d&=1-rg+r^2 g^2/2+O(r^3\ell^3),\qquad
 a_s=r-\tfrac12g r^2+\tfrac14 g^2r^3+O(r^4\ell^3),\\
 a_s(1-d+a_s)&=(g+1)r^2-g(g+1)r^3+O(r^4\ell^3),\\
 2-d+3a_s-Y&=1+(g+3)r+O(r^2\ell^2),\\
 Y&=3(g+1)r^2-3(g+1)(2g+3)r^3+O(r^4\ell^3).
 \end{aligned}
\]
The first two lines use Taylor expansion of $\log(1+mr)$ and the exponential with $rg\to0$. The root identity first gives $Y=O(r^2 \ell)$ because its second factor tends to one, and then gives the last line by taking the reciprocal of the preceding line. In $[2(n-1)+Y]/[3r(n-1+a_s)]$ the leading term is $g+2$ and the coefficient of $r$ is
\[
 -\tfrac34-(g+1)(2g+3)-(g+2)(3/2-g/2)
 =-(6g^2+22g+27)/4.
\]
The divided denominator after extracting $3r^2$ is $1+(3/2-g/2)r+O(r^2\ell^2)$, so the error is $O(r^2\ell^3)$. This proves \eqref{eq:B}.

For \eqref{eq:Bprime} keep the two parameters free, writing $G=\ell-\log m$. Taylor expansion of the same identity gives
\[
 \begin{aligned}
 n-1 &=mr^2-m^2r^3/2+O(r^4),\quad a_s=\sigma r-\sigma G r^2/2+O(r^3\ell^2),\\
 a_s(1-d+a_s)&=\sigma(G+\sigma)r^2(1-Gr)+O(r^4\ell^3),\\
 Y&=3\sigma(G+\sigma)r^2[1-(2G+3\sigma)r]+O(r^4\ell^3).
 \end{aligned}
\]
Indeed $1-d=Gr-G^2r^2/2+O(r^3\ell^3)$ and $2-d+3a_s-Y=1+(G+3\sigma)r+O(r^2\ell^2)$. Dividing yields
\[
 \begin{aligned}
 \mathfrak j_p&=\ell+q_0+r q_1+O(r^2\ell^3),\\
 q_1&=-\frac{m^2}{3\sigma}-(G+\sigma)(2G+3\sigma)
       -\left(G+\sigma+\frac{2m}{3\sigma}\right)
          \left(\frac{m}{\sigma}-\frac G2\right).
 \end{aligned}
\]
All Taylor expansions here hold with two parameter derivatives on $\mathcal K$, since $m,\sigma$ stay bounded away from zero and all analytic derivatives in \eqref{eq:8.4} are bounded on a smaller compact neighborhood. More precisely, the gradient remainder is $O(r^2\ell^2)$ by \eqref{eq:8.4}. Only $f(r\ell)/r$ has a term of degree three in $\ell$ at order $r^2$, and it has zero parameter derivatives. The constant and first-order terms of the expansion from \eqref{eq:8.4} agree identically with the displayed ones since the difference of two polynomials in $\ell$ at order one or $r$ cannot be absorbed by $O(r^2\ell^3)$ unless their corresponding coefficients agree. In particular $\nabla^2 q_1=O(\ell)$ because its quadratic coefficient in $\ell$ is the constant $-3/2$.

At the center,
\[
 \nabla^2 q_0=\begin{pmatrix}2&-2/3\\-2/3&4/9\end{pmatrix},\qquad
 \nabla q_1=\binom{-7g/2-9/4}{4g/3-1/3}.
\]
These follow by $\partial_m G=-1/m$ and $\partial_\sigma G=0$. Taylor expansion of the zero gradient at the optimized parameters about this center, using the shift $O(r\ell)$ from \eqref{eq:A}, gives the shift vector $-r(\nabla^2 q_0)^{-1}\nabla q_1+O(r^2\ell^2)$. The quadratic Taylor error in $\nabla q_0$ and the variation in $r\nabla q_1$ are both $O(r^2 \ell^2)$. The inverse Hessian has rows $(1,3/2)$ and $(3/2,9/2)$, proving \eqref{eq:Bprime} and completing \Thm{sharp}.

\section{Rigidity in the original metric}\label{sec:metric}
We prove \Thm{rigid}. In this section $n$ again denotes the reduced row dimension except in the model entries $T_i/(3n)$.

Since $j_p^*/\ell\to1$, choose $0<\delta<\delta_0/3$ and increase $p_0$ so $(1+\delta)j_p^*\le(1+\delta_0)\ell$ for every $p\ge p_0$. Then \eqref{eq:7.5} gives the promised coverage of \eqref{eq:D}. At an ambient critical point every derivative on the representing ball vanishes, by the chain rule, since the isometric embedding of the reduced range into the original output space can be held fixed while varying $Z$. The same holds for any choice of scales and unitary actions used to get the representative, by invariance. The integral of the positive Hessian on the segment from $Z_p^*$ shows
\[
 \langle \nabla\mathcal J_p(Z),Z-Z_p^*\rangle\ge c\|Z-Z_p^*\|^2.
\]
Thus $Z=Z_p^*$. This excludes all other critical points in \eqref{eq:D}, including on its boundary.

The gradient of the main terms of \eqref{eq:7.3} at $Z=0$ vanishes. For the scalar terms this uses $z'=0$. For the $y$ derivative of $P(T_0+2\log t)$ it follows from permutation symmetry in $(w,a)$ at $(\bar w,\mathbf1)$, since both variations have zero sum to first order and $dt=0$ there. Thus $Z_p^*=o(1)$ by \eqref{eq:hess}. In particular $E_p\to0$ is equivalent to $Z\to0$ in representatives as above, and in that case $pL\to1$ and $p\,s_2(Y_i)^p\to3/2$. More precisely, for $E_p$ bounded, \eqref{eq:E} bounds $Z$ and Taylor expansion of \eqref{eq:7.3} gives
\[
 E_p=\tfrac12\langle\alpha,A(0)\alpha\rangle+\mathcal P(Y)
       +\Psi(x/6)+\tfrac13\sum_i\Psi(4m_i)+o(1).
\]
Here $x,m_i$ stay in compact positive intervals.

\subsection{An estimate without an additive remainder}
On the entire ball the differential of $Z\mapsto X(Z)$ in the triple Hilbert--Schmidt norm has norm at most $C/\sqrt\ell$. In fact $D_Z y$ has norm $\ell^{-1/2}$, $D_Z h,D_Z\nu=O(p^{-1/2})$ by \eqref{eq:7.1} and the formulas in Proposition~\ref{prop:ball}, and $D_Z(u',v')=O(\ell/p)$. All derivatives of the inverse frame formulas are bounded on the compact set of regular parameters. Integrating along the segment from $Z_p^*$ and applying \eqref{eq:E} yields
\[
 d_p^2:=\min_{\widetilde X\in\mathcal M_p}\sum_i\|X_i-\widetilde X_i\|_2^2
       \le C(J_p-j_p^*)/\ell
\]
on \eqref{eq:D}. All frame choices can be undone isometrically in the original size. Put $b_p=1-L/(C_p^{[2]}D)=(J_p-j_p^*)/J_p$. On \eqref{eq:D} we have $J_p\asymp \ell$, so $d_p^2\le C b_p$. Outside \eqref{eq:D}, $b_p\ge\delta/(1+\delta)$ while $d_p^2\le8$ by $\|X_i\|_2\le\sqrt2\,w_i$ and the squared triangle inequality. Finally $b_p\le C(J_p-j_p^*)/\ell$ everywhere since $J_p\ge j_p^*\sim \ell$. This proves \eqref{eq:C}.

There is also a relative version of the estimate in coordinates. Put
\[
 \Lambda_p=(n-A)/n,\qquad \mu_p=m_p/(p+m_p)
\]
using the optimizing model of \Thm{sharp}. These are the normalized loss and singular mass at equality. In \eqref{eq:D} one has
\begin{equation}\label{eq:9.2}
 \begin{aligned}
 E_p&\asymp\mathcal Q_p,\\
 \mathcal Q_p&=\tfrac12\langle\alpha-\alpha_*,A(0)(\alpha-\alpha_*)\rangle
       +\mathcal P(Y-Y_*)\\
 &\quad+\Psi(L/\Lambda_p)
      +\tfrac13\sum_i\Psi\left(\frac{n_i\Lambda_p}{\mu_p L}\right).
 \end{aligned}
\end{equation}
Stars mark coordinates of $Z_p^*$. Along every sequence with $J/\ell\to1$ the difference is $o(1)\mathcal Q_p$ in absolute value, including exact equality.

To see this put $s_0=L/h^2$. The positive functions $s_0,x_0,k_i$ are bounded above and below, with $Z$ derivatives $O(\ell^{-1/2})$ by the proof of \eqref{eq:7.3}. The four scalar arguments in \eqref{eq:9.2} have the form $u/R$ with $u=x/x_0$ or $m_i/k_i$. Indeed $pL=x_0s_0u$ in the first case, and $n_i/L=k_i u/s_0$ in the second. Thus $R$ is the corresponding $u_*$ times the ratio of the starred to the current multiplier. It stays in a compact positive interval with $|R-u_*|\le C\|Z-Z_p^*\|/\sqrt\ell$. For fixed $R$, the derivative of $\varphi(u/R)$ with respect to $\varphi(u)$ is $H_1(u/R)/H_1(u)$ where $H_1(u)=(u-1)/\varphi(u)$, extended by one. Since $H_1(u)\sim(2|\log u|)^{-1/2}$ at zero and $H_1(u)\sim\sqrt{u/2}$ at infinity, this ratio stays in a compact positive interval and converges uniformly to one as $R\to1$. Integrate from $R$ to $u$. Replacing $\varphi(R)$ by $\varphi(u_*)$ costs $O(\|Z-Z_p^*\|/\sqrt\ell)$. Now use $\varphi^2=2\Psi$ and \eqref{eq:E}. For the relative assertion the segment has radius $o(\sqrt\ell)$, so its Hessian tends uniformly to $H_{\mathrm{loc}}$ and $R\to1$. Taylor's integral formula gives the assertion.

\subsection{Rank in the full ambient space}

Fix the unscaled model in the first two rows, padded by zeros. The function $J_p$ is twice continuously differentiable in a neighborhood for each sufficiently large $p$. All leading eigenvalues of the two-column Gram matrices in the norm expressions are simple and positive there, and $a^{p/2}$ at a zero smaller eigenvalue has a $C^2$ extension by zero for $a<0$ when $p>4$. The Hessian of $J_p$ at the minimum is positive semidefinite. The same rank holds at any other representative by homogeneity and the isometric actions.

On the real space of $N\times2$ triples consider the action $X_i\mapsto \rho U X_i W^*$ by $\rho>0$, $U\in U(N)$, $W\in U(2)$. The tangent space to this orbit is in the Hessian kernel by constancy along each orbit curve and stationarity. To compute its dimension, first omit the scale. Any stabilizer preserves the sum, a nonzero multiple of the first coordinate outer product, hence the two first axes with the same phase. It also preserves the common range, so the two second axes are preserved individually. The two nonzero off-diagonal entries force both second phases to equal the first. Conversely the common phase and any unitary on the remaining output coordinates stabilize the triple. Equivalently, a pair of skew-Hermitian generators $(K_1,K_2)$ has $K_1 X_i-X_i K_2=0$ for all $i$ exactly when their exponentials stabilize the triple for every real time, by the power series. The kernel of the infinitesimal unitary action thus has dimension $1+(N-2)^2$. The scale derivative is independent since the unitary directions are orthogonal to the triple. The orbit tangent space has real dimension
\[
 1+N^2+4-[1+(N-2)^2]=4N .
\]

For $N=6$ the map from the $48$ real coordinates $Z$ gives a positive definite Hessian at the model by Proposition~\ref{prop:ball}. The ambient gradient vanishes, so this is the pullback of the ambient Hessian under the differential of that map. The ambient rank is therefore at least $48$, and the $24$ orbit directions already account for the remaining dimension of the real $72$-dimensional space.

For any $N\ge2$ reflections of the individual unused rows leave the triple fixed. Hessian invariance makes it block diagonal with one block for the first two rows together and one for each additional row, since a reflection reverses just the increments in its own row. Padding and row permutations identify these blocks across dimensions. Denote their respective nullities by $a_0,a_1$. The first block contains the eight orbit directions in two rows. Each further block contains four independent directions, obtained by infinitesimally mixing that row with the first two using two arbitrary complex coefficients. Independence follows from the rank of the first model matrix. Thus $a_0\ge8$, $a_1\ge4$, and the calculation in six rows gives $a_0+4a_1=24$. Equality forces $a_0=8$, $a_1=4$. The nullity in $N$ rows is exactly $4N$ and the rank is $12N-4N=8N$, proving the ambient rank assertion.

\subsection{Two components and their retractions}

Fix $p$ above the threshold and a size $N\times2$. Let $\mathcal S_e$ be the normalized sublevel $L>0$, $E_p\le e$, with $0\le e\le\delta j_p^*$. It is compact for fixed $p,N$. Indeed the entire half ball gives normalized triples with $L>0$, and $L$ has a positive minimum on that compact ball by continuity. Coverage transfers the same lower bound to $\mathcal S_e$, so the latter is closed inside the compact normalized set. Near $\mathcal S_e$ all three inputs have distinct positive singular values, and all sums have simple positive leading singular values, by the spectral gaps on the ball. Thus $J_p$ is $C^2$ there, including where a smaller singular value vanishes. The normalized set locally is a smooth hypersurface since its defining sum of norms has derivative one in the radial direction on the level one. Its constrained critical points of $J_p$ are exactly the ambient ones there, since the radial derivative of $J_p$ is zero and a radial vector complements the tangent space.

There are exactly two ordered maximizing orbits by \Thm{sharp} and \Thm{weights}. The imaginary trace of the product of the three right line projections, in index order, changes sign under odd permutations by conjugation and cyclicity. It is nonzero throughout the chosen neighborhood by the area calculation in \sct{prescribed} and the uniform expansion of the contact lines on the ball. Each orbit is path connected since every unitary is joined to the identity by exponentiating its diagonalized phases.

\subsection{Gradient bound and convergence of the flow}

Use the induced real Hilbert--Schmidt metric on the normalized hypersurface and its intrinsic gradient $\nabla_{\mathrm{nor}}$. Write $E_p=J_p-j_p^*\ge0$. There is an \emph{absolute} $c_1>0$ such that throughout $\mathcal S_e$
\begin{equation}\label{eq:9.4}
                  \|\nabla_{\mathrm{nor}} E_p\|\ge c_1\sqrt{\ell E_p}.
\end{equation}
Indeed fix one representative $Z$ as in \eqref{eq:7.5} and let $\mathcal X$ denote the map from the ball to the original normalized triples, with the embedding, changes of basis and possible conjugation chosen so $\mathcal X(Z)$ is the given point. These operations are held fixed when differentiating. Its differential has operator norm at most $C/\sqrt \ell$ by the differential estimate in the proof of \eqref{eq:C} and maps into the tangent hyperplane. Therefore
\[
 c\sqrt{E_p}\le c'\|Z-Z_p^*\|\le\|\nabla\mathcal J_p(Z)\|
       \le (C/\sqrt \ell)\|\nabla_{\mathrm{nor}} E_p(\mathcal X(Z))\|.
\]
The first two estimates follow from \eqref{eq:E} and the radial derivative at the start of this section. This argument needs no continuous selection of frames. The ambient gradient dominates the normalized gradient as well.

The negative normalized gradient flow exists for all positive times starting on $\mathcal S_e$. Its vector field is $C^1$ locally and the energy decreases, keeping the solution in this compact subset of its domain. Put $\kappa=c_1\sqrt \ell$. Along the flow $E_p'=-\|\nabla_{\mathrm{nor}} E_p\|^2\le-\kappa^2 E_p$. Where $E_p>0$ we also have $-(\sqrt{E_p})'\ge \kappa\|\nabla_{\mathrm{nor}} E_p\|/2$. Once $E_p=0$ the point is fixed. Integration gives
\[
 E_p(t)\le E_p(0)\exp(-\kappa^2 t),\qquad
 \operatorname{length}(X|_{[t,\infty)})\le 2\sqrt{E_p(t)}/\kappa ,
\]
also if zero is reached at a finite time, by taking the limit from below. Hence the flow converges uniformly on $\mathcal S_e$ to a continuous map into $\mathcal M_p$. Reparametrize time by $t=s/(1-s)$ for $0\le s<1$, using the limit at $s=1$. This gives a strong deformation retraction fixing every maximizer, including when $e=0$. Each point is joined to its limit in its own path component, and a path joining the two orbits would retract to such a path inside their disjoint union. There are exactly two components and the retraction restricts as asserted. Odd permutations exchange them by their action on the orbits. The sign of the imaginary trace labels the components. All conclusions for two rows follow by the isometry of taking adjoints, using the contact projections of the adjoint triples.

\subsection{The limiting differential and sharp constants}
Modify the representative by the left unitary acting as $e^{-\ii\chi(\tau)}$ on $f_0$ and as the identity on its orthogonal complement. Denote the resulting map by $\mathcal X$. This removes the common phase in the scalar components of the limiting second columns. It preserves the quotient and distance to the maximizing set.
Let $V=Z-Z_p^*$ and suppose $Q_p\to1$. Then $\|V\|=o(\sqrt\ell)$ by \eqref{eq:E}. Uniformly along the segment to $Z_p^*$ we have, before any fixed isometries,
\begin{equation}\label{eq:9.6}
                 \sqrt\ell\,D\mathcal X\longrightarrow M
\end{equation}
in operator norm. The map $M$ kills the $\alpha,z'$ groups. For variations $W_i',\tau_i',b'$ in the weight, phase and transverse components of $Y$, it acts by
\[
 (MV)_i=\left[W_i'e_1,\ W_i'\omega_i f_0+
                     \tfrac13(b'+\ii\omega_i\tau_i'f_0)\right].
\]
Indeed all derivatives through $h,\nu,u',v'$ still tend uniformly to zero after multiplication by $\sqrt\ell$. For differentiation through $y$ the factor cancels exactly, leaving the derivative at zero of the weighted columns $[e_1,b+\sqrt t\,\zeta_i f_0]$.

Write $\mathcal A(V)=\tfrac12 V^\top H_{\mathrm{loc}}V$. By \eqref{eq:9.5} and the orthogonal components in the real metric,
\begin{equation}\label{eq:9.7}
 \begin{aligned}
 \|MV\|^2 &=2\sum (W_i')^2+\tfrac13\|b'\|^2+\tfrac19\sum(\tau_i')^2,\\
 \mathcal A(V)&=\tfrac12 V_\alpha^\top A(0)V_\alpha+\mathcal P(V_Y)
                  +\tfrac12 V_{z'_0}^2+\tfrac16\sum_i V_{z'_i}^2,\\
 \|MV\|^2&\le(2/3)\mathcal A(V).
 \end{aligned}
\end{equation}
Equality for $V\ne0$ holds only for pure weight variations. Integrating the Hessian and \eqref{eq:9.6}, with errors uniform on the segment, gives
\[
 E_p=\mathcal A(V)+o(\|V\|^2),\qquad
 \ell d_p^2\le \|MV\|^2+o(\|V\|^2).
\]
Since $\mathcal A(V)\gtrsim\|V\|^2$ and $J_p/\ell\to1$, this proves the first inequality in \eqref{eq:1.3}, including arbitrarily small nonzero excesses.

To attain the limit take $V$ supported on the two weight coordinates with $W'=(1,-1,0)/\sqrt\ell$. Then $E_p\sim 6/\ell\to0$. For any maximizer the three individual Hilbert--Schmidt norms are the same, with this common value independent of the chosen maximizer. Integrating \eqref{eq:9.6}, the change of each norm from that value is $\sqrt2 W_i'/\sqrt\ell+o(\|V\|/\sqrt\ell)$. The reverse triangle inequality on the three matrices gives the matching lower bound. This proves sharpness of the linear power of $b_p$ and the factor $1/\ell$ in \eqref{eq:C}.

More generally, convergence $d_p^2/b_p\to2/3$ along such a sequence is equivalent to the part of $V$ outside the two weight directions being $o(\|V\|)$ in the chosen representatives. Necessity follows from the strict gap in \eqref{eq:9.7} off those directions, using the finite list of reduced dimensions. For sufficiency integrate \eqref{eq:9.6}. The individual Hilbert--Schmidt norms change from their common model value by $\sqrt2\, W_i'/\sqrt \ell+o(\|V\|/\sqrt \ell)$ for the weight components $W_i'$ of $V_Y$, since the limiting unit directions have Hilbert--Schmidt norm $\sqrt2$. The reverse triangle inequality gives the matching lower bound.

To obtain the second bound of \eqref{eq:1.3}, integrate the Hessian along the same segment and apply the chain rule at its endpoint. With the fixed isometries understood, \eqref{eq:9.6}--\eqref{eq:9.7} give
\[
  (2+o(1))E_p=\langle\nabla\mathcal J_p(Z),V\rangle
  \le \|\nabla_{\mathrm{nor}}J_p\|\,\|D\mathcal X(Z)V\|
  \le\|\nabla_{\mathrm{nor}}J_p\|\sqrt{(2/3+o(1))E_p/\ell}.
\]
This also holds for arbitrarily small positive $E_p$ because the error in the integrated form is relative.

\subsection{The positive spectrum on the normalized hypersurface}

For each $2\le N\le6$, the coordinate Hessian is positive definite in $8N$ dimensions. Since the ambient gradient is zero, it equals the pullback of the ambient Hessian by $D\mathcal X(Z_p^*)$. This gives rank at least $8N$, hence exactly $8N$ in ambient dimension $12N$. On the normalized hypersurface the Hessian is the restriction, with kernel exactly the unitary tangent, since the radial direction is transverse. Let $\Pi_p$ be the orthogonal projection away from the unitary tangent in the ambient space. The map $B_p=\Pi_p D\mathcal X(Z_p^*)$ thus identifies the coordinate space bijectively with the normalized tangent orthogonal to the kernel.

To identify the limit after projection, write $X_i^0=\diag(1,\omega_i)/3$ with zero padding. We claim $\sqrt\ell B_p\to M$. At $X^0$ the two matching diagonal phases in the stabilizer are independent, so its orbit dimension is one less than at the model. Choose fixed generator pairs whose images form a basis for its orbit tangent. At the explicit models in \Thm{sharp} these images converge to the chosen basis. One more generator pair is given by the same $\diag(0,\ii)$ in both active planes, zero elsewhere. Its image divided by the positive off-diagonal amplitude $B/(3n)$ has both off-diagonals $\ii\bar\omega_i$ and other entries zero. This is orthogonal to the limiting orbit tangent, whose active off-diagonals are linear combinations of $1,\omega_i$ across the three inputs. Thus the projections converge by the Gram inverse formula. The representative $\mathcal X(Z_p^*)$ may differ from the explicit model by unitaries. On each convergent subsequence of these unitaries, chosen from the corresponding ordered orbit, the limiting transformation stabilizes $X^0$ because both representatives tend to $X^0$. The conjugate orbit has a different limit up to unitaries, since preserving the total forces preservation of the first axes and the three relative phases distinguish the two orders. The extra limiting direction therefore remains supported on the active off-diagonals. The range of $M$ is orthogonal both to that direction and to the limiting orbit tangent. Indeed the diagonal orbit entries are imaginary common multiples of $1,\omega_i$ respectively, and the unused second-column entries are multiples of $\omega_i$. The weight variations are real, the phase variations sum to zero and the unused second-column variations of $M$ are constant. This proves the claim on every subsequence.

Write $H_p=\nabla^2\mathcal J_p(Z_p^*)$. By the pullback identity, the positive normalized eigenvalues $\lambda$ satisfy that the numbers $\ell/\lambda$ are precisely the eigenvalues of
\[
               H_p^{-1/2}\,\ell B_p^* B_p\,H_p^{-1/2}.
\]
Indeed the generalized eigenproblem has forms $H_p,B_p^*B_p$. The displayed matrix converges in operator norm to $H_{\mathrm{loc}}^{-1/2}M^*M H_{\mathrm{loc}}^{-1/2}$ by the segment estimate in the proof of \eqref{eq:9.2}, positivity and continuity of the positive square root. In the independent coordinates of \eqref{eq:9.7} the ratio of squared metric to $2\mathcal A$ is $1/3$ on weights, $1/6$ on $b'$, $1/12$ on $\tau'$, zero in the remaining directions. These forms are simultaneously diagonal in those coordinates, by \eqref{eq:9.5}. The respective real dimensions are $2,2(N-2),2,6N$. Eigenvalue convergence follows from the minimum-maximum characterization and proves \eqref{eq:1.4} for the reduced sizes.

In any larger $N$, reflection of any unused row leaves the model fixed. Thus both the normalized tangent and the Hessian split orthogonally into the active rows and an independent identical block for each unused row. More explicitly the defining differential of normalization vanishes on each reflected row, and Hessian terms between that row and its complement change sign. Padding identifies the active block with size two and each unused block with the extra one in size three. The same splitting applies to the ambient Hessian. Subtracting the multiplicities for sizes two and three gives rank eight per additional row and two eigenvalues asymptotic to $6\ell$ per additional row, with the other six positive eigenvalues divided by $\ell$ diverging. This proves uniformity in all sizes. Finally, for each fixed large $p$ a unit-speed curve with initial velocity a smallest positive normalized eigenvector gives $\|\nabla_{\mathrm{nor}}J_p\|^2/E_p\to2\lambda_{\min}^+$ as its parameter tends to zero, by Taylor expansion of gradient and value. Choosing a nonzero parameter for each $p$ small enough for error at most one and $0<E_p<1/p$ proves sharpness of the coefficient 6.
This completes the proof of \Thm{rigid}.

\section{Global stability and its first correction}\label{sec:global}

The distance to the maximizing set is sensitive to directions on which a pair sum is far from its norm. We first keep the whole range of positive limiting quotients and then optimize the stability ratio.

\begin{thm}[Global stability]\label{th:global}
For positive weights summing to one, three distinct complex numbers $\zeta_i$ of modulus one and $0\le t\le1$, put
\[
 \begin{aligned}
 e_i&=|\zeta_j-\zeta_k|^2,\qquad
 F=\frac{3e_1e_2e_3}{(\sum e_i/w_i)(\sum w_i e_i)},\qquad
 h_w=\left|\sum_i w_i\omega_i\right|,\\
 R&=\max_{\pm}\left|\sum_i w_i\omega_i^{\pm1}\zeta_i\right|,\qquad
 \mathcal H(t)=2\sum_iw_i^2-\frac23\sqrt{(1-t)h_w^2+tR^2}.
 \end{aligned}
\]
Then $F\le1$, with equality exactly for equal weights and an equilateral triangle. The possible limits $(Q_p,d_p^2)\to(u,v)$ with $u>0$ in a fixed size are exactly
\begin{equation}\label{eq:1.8}
  0<u\le tF,\qquad v=\mathcal H(t),\qquad 0<t\le1,\qquad
  t=1\ \text{if }N=2 .
\end{equation}
After a subsequence and common changes of bases, the limits of the inputs take the form
\begin{equation}\label{eq:1.9}
 X_i\longrightarrow w_i[\,u_0,\ b+\sqrt t\,\zeta_i f\,],\qquad
 u_0,f\ \text{orthonormal},\quad b\perp u_0,f,\quad \|b\|^2=1-t .
\end{equation}
Each datum in \eqref{eq:1.8}--\eqref{eq:1.9} is realizable along every sequence of exponents tending to infinity. Here $w_i$ on the right are the limiting weights.

The best constant in the first inequality of \eqref{eq:C} has the expansion
\begin{equation}\label{eq:1.10}
 \begin{aligned}
 K_{p,N}&:=\sup_{L>0,\ b_p>0}\frac{d_p^2}{b_p}
       =K_\infty+\frac{\kappa_\infty}{\ell}+o(1/\ell),\\
 K_\infty&=\max_{w,\zeta,\ F<1}\frac{\mathcal H(1)}{1-F}>
             \frac43+\frac9{100000},\qquad \kappa_\infty>0 .
 \end{aligned}
\end{equation}
Here $K_{p,N}$ is a stability constant, distinct from the diagonal Hlawka constant $K_p$. The supremum is attained for all sufficiently large $p$ with $Q_p$ bounded away from zero and one uniformly in $N$. The maximum defining $K_\infty$ uses two independent weights and two circle parameters after fixing $\zeta_1=1$. Below we give the formula for $\kappa_\infty$ and a rigidity statement at accuracy $o(1/\ell)$. No uniqueness of the maximizing data in \eqref{eq:1.10} is assumed or asserted.
\end{thm}

\subsection{The admissible data}
For the circle points in the theorem put $a=e/W(e)$, $m^{\mathrm{sh}}=\widehat e$ and define
\[
 P=\frac1{tF},\qquad B_\triangle=P\big(c_w(m^{\mathrm{sh}})+2\log t\big),
 \qquad t>0 .
\]
The circumradius formula gives $H(e)=\Pi(e)$, so $1/F=R_w(\widehat e)\ge\Gamma(w)\ge1$ by \eqref{eq:14.2}. Equality throughout requires exactly the stated regular triangle and equal weights.

Every sequence with $Q_p$ bounded below by a positive constant satisfies $J\le K\ell$ for some fixed $K$. Use the compact bounds of \sct{prescribed} and \eqref{eq:18.6} with the actual weights. The slopes at zero residuals are $b+\sqrt t\,\zeta_i f_0$, with separated unimodular $\zeta_i=(z_i-o)/R_z$. Conjugate the data back if necessary. Thus the triples are within $p^{-1/2+o(1)}$ of the form on the right of \eqref{eq:1.9} in suitable bases. The data $w,t,e_i$ stay in compact positive intervals. With $x,m_i,x_0,k_i$ in the normalization of \eqref{eq:18.5}, that expansion gives
\begin{equation}\label{eq:11.2}
 \begin{aligned}
 J&\ge\ell P+B_\triangle+P\Psi(x/x_0)
                          +\sum_iP_i\Psi(m_i/k_i)-o(1),\\
 pL&=x({\mathcal L}_0+O(p^{-1/2+o(1)})).
 \end{aligned}
\end{equation}
Indeed $f(a)/t=P$. Thus every limiting quotient $u>0$ satisfies $u\le tF$, and $t=1$ in two rows.

Conversely, fix the data with $0<u\le tF$ and take $a=e/W(e)$. Up to a common phase and conjugation the inverse formulas yield the desired circle points. The phase can be absorbed in $f_0$, and $b$ chosen in the perpendicular space with the prescribed length. Use $d=\alpha=0$, $x=x_0$ and $m_i=k_i p^{1-\gamma}$ with $\gamma=tF/u\ge1$. The logarithmic bounds in \eqref{eq:17.7} hold, and \eqref{eq:18.5} gives $J/\ell\to\gamma P=1/u$. This realizes the desired fraction. With $\gamma=1$ the value equals $\ell P+B_\triangle+o(1)$. The same construction realizes equality to $o(1)$ in \eqref{eq:11.2} with any fixed positive ratios $x/x_0,m_i/k_i$. These constructions work in every allowed size by isometric embedding.

\subsection{Distance to the two limiting orbits}

Let $\mathcal M^0$ consist of all common unitary images and permutations of $X_i^0=\diag (1,\omega_i)/3$ with zero padding to the given size. Its Hausdorff distance in the triple metric to $\mathcal M_p$ is $O(p^{-1/2})$ by \eqref{eq:A} and the model entries. Indeed $1-d=O(\ell/p),\ n-1=O(p^{-2}),\ B=O(p^{-1/2})$. Matching the same unitary actions proves both directions. All triples under consideration have bounded Hilbert--Schmidt norm, so replacing $\mathcal M_p$ by $\mathcal M^0$ costs $O(p^{-1/2})$ in squared distance too.

For any triple $X$ put $G_k=\sum_i\omega_i^k X_i,\ k=0,1,-1$. Three times the largest real correlation with $\mathcal M^0$ is
\begin{equation}\label{eq:10.7}
  \max_{\pm,\ a_1,a_2,\ f_1,f_2}
    \Re\big(\langle f_1,G_0 a_1\rangle+\langle f_2,G_{\pm1}a_2\rangle\big),
\end{equation}
over orthonormal pairs in the input and output respectively. This follows by expanding the trace pairing, since the six permutations of the roots multiply one of the two orderings by a common phase absorbed in $f_2$.

At the limiting triple \eqref{eq:1.9}, $\|G_0\|_{\mathrm{op}}=1$, attained at the first axis. The first-column lengths of $G_{\pm1}$ both equal $h_w$. The maximum of their second-column lengths equals $R_t=\sqrt{(1-t)h_w^2+tR^2}$. The bound $R_t\ge h_w$ follows from Parseval for the three second columns, which gives the sum of squares of the two lengths as $3\sum w_i^2-\|\sum w_i c_i\|^2\ge3\sum w_i^2-1=2h_w^2$. In these formulas $c_i=b+\sqrt t\,\zeta_i f$. Here and below Parseval follows by summing $1+\omega_i\bar\omega_j+\bar\omega_i\omega_j=3\,1_{\{i=j\}}$. The two columns of each $G_k$ are orthogonal. Thus \eqref{eq:10.7} is bounded by $1+R_t$, attained by the two coordinate input vectors, $f_1=u_0$, and the normalized maximizing second image for $f_2$, arbitrary orthogonal unit vector if it vanishes. The squared distance is
\[
                  2\sum w_i^2+2/3-2(1+R_t)/3=\mathcal H(t).
\]
This computation is valid in every larger output space as well. If the limiting columns are obtained after compression to at most six rows, \eqref{eq:10.7} attains the same bound after padding. The distance function is Lipschitz, so comparison with the compressed limiting matrices followed by padding is uniform in the ambient size. Together with \eqref{eq:11.2} and its realization, this proves \eqref{eq:1.8}--\eqref{eq:1.9}.

\subsection{A bound for arbitrary contractions}

For $\|X_i\|_{\mathrm{op}}\le w_i$, $\sum w_i=1$, write $I=\sum\|X_i\|_2^2$, $C=\sum X_i$, $F_\pm=\sum\omega_i^{\pm1}X_i$. By \eqref{eq:10.7} the squared distance to $\mathcal M^0$ is
\begin{equation}\label{eq:10.8}
 I+\tfrac23-\tfrac23 M,\qquad
 M=\max_{\pm,\ (v_1,v_2)}\|[\,Cv_1,\ F_\pm v_2\,]\|_1,
\end{equation}
where $(v_1,v_2)$ is an orthonormal basis of the domain. This is polar decomposition, maximizing the real trace pairing over output isometries, with extension on the kernel. We claim the squared distance is at most $4/3$, equivalently $M\ge3I/2-1$.

The trace norm dominates the Hilbert--Schmidt norm. Average its squared Hilbert--Schmidt lower bound over the two orders of the coordinate axes and the two signs. Parseval for the three roots gives $M^2\ge(3I+\|C\|_2^2)/4$. This suffices for $I\le4/3$, since the desired right side is nonpositive up to $2/3$ and squaring works on $[2/3,4/3]$. Otherwise take $w=w_1$ largest. Then $I\le2\sum w_i^2\le2w$, so $w>2/3$. Choose the axes and their output partners along the singular vectors of $X_1$, relabeling indices so its root is one. In the real pairing in \eqref{eq:10.7}, average the two signs. Each other matrix has first coefficient one and second coefficient $-1/2$, and loses at most $3w_i/2$. Therefore, with $I_1=\|X_1\|_2^2$,
\[
 M-(3I/2-1)
 \ge (1/w-3/2)I_1-3(1-w)^2-\tfrac32(1-w)+1
 \ge (1-w)(6w-7/2)\ge0
\]
using $\|X_1\|_1\ge I_1/w$, $I-I_1\le2(1-w)^2$ and $I_1\le2w^2$. This proves the claim. In particular a sequence with $b_p\to1$ has $\limsup d_p^2/b_p\le4/3$.

\subsection{The global coefficient}

When $0<u<1$, \eqref{eq:1.8} gives the bound $\mathcal H(t)/(1-tF)$ if $tF<1$. If $tF=1$ then $t=F=1$, $\mathcal H(1)=0$, and the actual limiting ratio is zero for this $u$. For $F<1$, $\mathcal H(t)$ is convex in $t$, and $1-tF=(1-t)+t(1-F)$. Thus
\begin{equation}\label{eq:10.9}
 \frac{\mathcal H(t)}{1-tF}\le
 \frac{(1-t)\mathcal H(0)+t(1-F)\,[\mathcal H(1)/(1-F)]}{(1-t)+t(1-F)}.
\end{equation}
Here $\mathcal H(0)\le4/3$ by the bound from \eqref{eq:10.8} applied to \eqref{eq:1.9} at $t=0$ in three rows, or directly using $2h_w^2=3\sum w_i^2-1$. For $F=1,\ t<1$, convexity and $\mathcal H(1)=0$ give the bound $\mathcal H(0)$.

The following rational example makes the distinction between the two endpoints strict. Take
\[
 w=(999/1000,1/2000,1/2000),\qquad
 \zeta=(1,(-99+20\mathrm{i})/101,(-99-20\mathrm{i})/101).
\]
Then $e_1=4(20/101)^2,\ e_2=e_3=2+2\cdot99/101$,
$F=11988/4133873$, and $R=w_1+w_2(99+20\sqrt3)/101$ by the two root sums. Replacing $\sqrt3$ by the larger $26/15$ gives
\begin{equation}\label{eq:10.10}
 \frac{\mathcal H(1)}{1-F}>
 \frac{4996082030808671}{3746793465000000}
 =\frac43+\frac9{100000}+\frac{20199396821}{3746793465000000}.
\end{equation}
A family tending to zero relative quotient also explains the sign of this separation. For $\delta\downarrow0$, take $w=(1-\delta,\delta/2,\delta/2)$ and $\zeta=(1,-e^{\mathrm{i}\phi},-e^{-\mathrm{i}\phi})$ with $\phi=\delta^{1/4}$. Here $e_1=4\sin^2\phi$, $e_2=e_3=4\cos^2(\phi/2)$, so $F=3\delta+o(\delta)$. The two Fourier sums are $1-\delta-\delta\cos(2\pi/3\pm\phi)$, giving $R=1-\delta/2+o(\delta)$ and $\mathcal H(1)/(1-F)=4/3+\delta/3+o(\delta)$.

We justify the maximum in \eqref{eq:1.10}. If any $e_i\to0$, then $F\le3\min_i e_i/4$ by $(\sum e_i/w_i)(\sum w_i e_i)\ge(\sum e_i)^2$ and AM--GM on the other two sides. With sides bounded below, a vanishing weight implies $F\to0$ by the formula for $F$. At $F\to0$ the upper limit of $\mathcal H(1)/(1-F)$ is at most $4/3$ by the bound from \eqref{eq:10.8}. At $F\to1$, the upper limit is at most $2/3$ by \eqref{eq:1.3} and realization in \eqref{eq:1.8}. In detail, for any sequence of data with $F_n<1,\ F_n\to1$, choose from the fixed-data realization at $u=F_n,\ t=1$ an exponent $p_n\ge n$ with $0<b_{p_n}$, $|Q_{p_n}-F_n|\le(1-F_n)/n$ and the stability ratios differing from $\mathcal H_n(1)/(1-F_n)$ by at most $1/n$. This is possible by \eqref{eq:1.8} for each fixed datum. Apply \eqref{eq:1.3}. These bounds and \eqref{eq:10.10} force every maximizing sequence into a compact subset of the nondegenerate domain with $0<F<1$ after phase normalization. The maximum exists by continuity and its set $\mathcal B$ with $\zeta_1=1$ is compact.

Any sequence of exponents and sizes admits subsequences with $Q_p$ convergent. Equations \eqref{eq:1.3}, the bound from \eqref{eq:10.8}, \eqref{eq:10.9} and \eqref{eq:1.8} therefore bound the upper limit of the best coefficient by \eqref{eq:1.10}, by taking triples within $1/p$ of their suprema. The lower limit follows by realizing any maximizer of \eqref{eq:1.10} in two rows and padding, using \eqref{eq:10.7} in the larger spaces. All comparisons are uniform in $N$. Moreover, equality at the limiting global coefficient forces $0<u<1,\ F<1,\ t=1$ by strict separation from both $2/3$ and $4/3$ in \eqref{eq:10.9}--\eqref{eq:10.10}. Then $\mathcal H(1)>0$ forces $u=F$, and the data belong to $\mathcal B$. This proves the claimed rigidity for the stability optimization.

For completeness there is uniform separation of the finite-$p$ maximizers from $L=0$ at each fixed large $p$. First, for some absolute $\delta'>0$, all values of $d_p^2/b_p$ within $1/p$ of $K_{p,N}$ lie in $\delta'\le Q_p\le1-\delta'$ eventually. Otherwise choose exceptions with endpoint distance tending to zero, contradicting \eqref{eq:1.3}, the bound from \eqref{eq:10.8} and \eqref{eq:10.10}. On $Q_p\ge\delta'$ we have $J_p\le K \ell$ for a fixed $K$ by \eqref{eq:B}, so \eqref{eq:14.13} yields $L\ge\exp[-C(1+\ell)^C]$. The separated range is a closed subset of a compact normalized set for fixed $p,N$, and the stability ratio is continuous there. A maximizing sequence in it proves attainment.

\subsection{Optimizing the correction}
With $\mathcal B$ the compact maximizing set just obtained, the correction in \eqref{eq:1.10} is
\begin{equation}\label{eq:11.3}
 \boxed{\quad \kappa_\infty=\max_{(w,\zeta)\in\mathcal B}
 \frac{\mathcal H(1)F}{(1-F)^2}\left(k_0-\frac{B_\triangle}{P}\right)>0 .\quad}
\end{equation}
In this formula $t=1$. To prove it, the data just constructed for the finite-$p$ maximizers satisfy $t\to1$ and approach $\mathcal B$ up to phase by the endpoint exclusions and \eqref{eq:10.9}. In particular $tF$ stays bounded away from zero and one. The distance computation also gives $d_p^2=\mathcal H(t)+o(1/\ell)$ uniformly on these sequences by \eqref{eq:18.6} and the Hausdorff estimate. Dropping the costs in \eqref{eq:11.2} and expanding with \eqref{eq:B} gives
\[
 \frac{d_p^2}{b_p}
 \le \frac{\mathcal H(t)}{1-tF}
 +\frac{\mathcal H(t)tF}{\ell(1-tF)^2}\left(k_0-\frac{B_\triangle}{P}\right)+o(1/\ell).
\]
The first term is at most $K_\infty$ by \eqref{eq:10.9}. Compactness and continuity bound the upper limit of $\ell(K_{p,N}-K_\infty)$ by the right side of \eqref{eq:11.3}. For the reverse bound choose a maximizer of the continuous correction on $\mathcal B$, use $t=1,\ x=x_0,\ m_i=k_i$ in the realization of \eqref{eq:11.2}, and pad. This works uniformly in $N$ by \eqref{eq:10.7}. In particular this optimization does not interchange a pointwise expansion with a supremum.

Finally set $t=1$, $W=\sum w_i e_i$, $U=\sum 1/w_i$. Since $H(e)=e_1e_2e_3$ and $k_0=2-\log(3/2)$, convexity of $z\log z$ with weights $w_i$ gives
\[
 k_0-B_\triangle/P
 =\sum_i\frac{w_i e_i}{W}\log\frac{W U e_i}{3 e_1e_2e_3}
 \ge \log\frac{W^2 U}{3e_1e_2e_3}.
\]
The positive real $2\times2$ matrix $\sum_i w_i v_i v_i^\top$, with $v_i=\zeta_j-\zeta_k$ viewed as planar vectors in cyclic order, has trace $W$ and determinant $(\sum_{i<j} w_i w_j)e_1e_2e_3/4$. Indeed expansion of its determinant gives the sum of weighted squared pair areas, equal because the vectors sum to zero. The squared trace is at least four times the determinant. Also $(\sum_{i<j} w_i w_j)U\ge3$ since $(\sum_{i<j} w_i w_j)^2\ge3 w_1w_2w_3\sum_iw_i$ by summing squared differences of the three pair products. Hence the last logarithm is nonnegative. Equality throughout requires equal sides by strict convexity and equal weights by the pair products. This would give $F=1$, excluded on $\mathcal B$. Thus the correction in \eqref{eq:11.3} is strictly positive.

\subsection{Rigidity for the sharp stability problem}

For any sequence with $0<b_p$ and
\[
             d_p^2/b_p\ge K_{p,N}-o(1/\ell),
\]
take the data in \eqref{eq:11.2}, with $\zeta_1=1$ by a rotation absorbed in $f$. Then
\begin{equation}\label{eq:11.6}
 \begin{gathered}
 1-t=o(1/\ell),\qquad K_\infty-\frac{\mathcal H(1)}{1-F}=o(1/\ell),\\
 x/x_0\to1,\qquad m_i/k_i\to1,\qquad
 J_p-\ell P-B_\triangle\to0.
 \end{gathered}
\end{equation}
Every limit of the shapes maximizes the correction in \eqref{eq:11.3}. In particular all these sequences have $L\asymp1/p$, even though they stay an absolute distance from the maximizers of \Thm{sharp}.

The preceding estimates keep $Q_p$ away from zero and one and force all limiting data to have $t=1,\ (w,\zeta)\in\mathcal B$. In particular $\mathcal H(t)$ is bounded below by a positive constant by compactness, since $\mathcal H(1)=K_\infty(1-F)$ on that set. Write $J_0=\ell P+B_\triangle$. Replacing $J_p$ by $J_0$ in $d_p^2J_p/(J_p-j_p^*)$ changes its value by the signed amount
\[
                 \frac{d_p^2 j_p^* (J_p-J_0)}{(J_0-j_p^*)(J_p-j_p^*)}.
\]
The multiplier of $J_p-J_0$ is between two positive constants times $1/\ell$ since $J_p,J_0\asymp \ell$ and both denominators separately are comparable to $\ell$. By \eqref{eq:11.2}, $J_p-J_0\ge-o(1)$. The expansion above with $J_0$ has leading term at most $K_\infty$ and correction with upper limit at most $\kappa_\infty$. Subtracting \eqref{eq:1.10}, multiplying by $\ell$ and using the assumed lower bound forces $J_p-J_0\to0$, the correction to converge to its maximum and $K_\infty-\mathcal H(t)/(1-tF)=o(1/\ell)$. Indeed the three subtracted losses then have nonnegative lower limits and sum tending to zero. Equation \eqref{eq:11.2} now forces both scalar limits since $P,P_i$ are bounded below and $\Psi$ is positive off one with divergent tails. By \eqref{eq:10.9} the last leading deficit dominates
\[
 \frac{(1-t)(K_\infty-4/3)+t(1-F)(K_\infty-\mathcal H(1)/(1-F))}{1-tF}.
\]
This proves \eqref{eq:11.6}. All the limiting correction-maximizing shapes do occur for sequences with the stated accuracy by the realization of \eqref{eq:11.2}. The lower bound on distance follows from $d_p^2=\mathcal H(t)+o(1)$.

\section{Two thresholds for uniform contact rigidity}\label{sec:profiles}

We now prove \Thm{profiles}. The vectors $m^{\mathrm{r}},m^{\mathrm{l}}$ again denote the measured shapes and $b=b(w)$ is given by \eqref{eq:13.1}. In this section $\beta$ is the limit parameter in \eqref{eq:13.3}. In the limiting right triangle $u$ measures the squared leg ratio relative to that of the triangle $b(w)$.

\subsection{Reduction to a single parameter}

Take $s\le S_p$ with $\sqrt{S_p}\log\ell/\ell$ bounded, and assume only $J_p/\ell\le\Gamma+\epsilon_p$. Write $m$ for either measured shape. Proposition~\ref{prop:measured} applies because $s,J_p$ are bounded by fixed powers of $\ell$. Then $c_w(m)=O(\log\ell)$ by the polynomial bounds in Lemma~\ref{lem:contact}. For large $p$,
\begin{equation}\label{eq:15.1}
 R_w(m)\le 2\Gamma,\qquad
 0\le R_w(m)-\Gamma\le C s\,\frac{\log\ell}{\ell}+2\epsilon_p .
\end{equation}
Indeed divide \eqref{eq:14.3} by $\ell+c_w(m)$, absorbing the negligible additive error in the first term. By \eqref{eq:14.2}, $3H(m)\le1$ and $g_i\ge\sqrt s$, the difference $m-b$ tends to zero if $\sqrt{s}\log\ell/\ell\to0$. This proves sufficiency in \eqref{eq:13.4}.

Consider a subsequence with a nonzero limiting error. Sort $w_1\ge w_2\ge w_3$ and pass to further subsequences so $m,b$ converge and
\[
           \sqrt{s}\log\ell/\ell\longrightarrow B\in(0,\beta].
\]
The lower bound $\sqrt s\|m-b\|_2^2\le3H(m)(R_w(m)-\Gamma)$ and \eqref{eq:15.1} force $H(m)$ bounded below by a positive constant on this subsequence. Since $1/s\le w_3\le3/s$ and $w_1\ge1/3$, $g_2\ge s/9$, so $m_2-b_2\to0$. The other two differences sum to $o(1)$, and both have nonzero limits. Consequently $g_1,g_3=O(\sqrt s)$. The inequalities $w_2/w_3\le g_1,\ w_1/w_2\le g_3$ force
\[
 w_2\sqrt s\to\alpha\in(0,\infty)\ \text{after extraction},\qquad
 w_1\to1,\qquad sw_3\to1.
\]
The last statement follows by dividing the reciprocal sum by $s$. From \eqref{eq:13.1}, $\lambda s\to\alpha$, and thus
\begin{equation}\label{eq:15.2}
 \begin{aligned}
 b&\longrightarrow (r_*/2,1/2,(1-r_*)/2),&\qquad r_*&=\frac{\alpha}{1+\alpha},\\
 m&\longrightarrow (r/2,1/2,(1-r)/2),& 0&<r<1 .
 \end{aligned}
\end{equation}
Indeed $H(m)\to r(1-r)>0$. In particular $\|m-b\|_1\to |r-r_*|$, $W(m)\to r/2>0$, and $c_w(m)=-\log s+O(1)$.

Since $g_1/\sqrt s\to1+\alpha,\ g_3/\sqrt s\to1+1/\alpha$, \eqref{eq:14.2} gives
\begin{equation}\label{eq:15.3}
 \liminf\frac{R_w(m)-\Gamma}{\sqrt s}
 \ge\frac{((1+\alpha)r-\alpha)^2}{12\alpha r(1-r)} .
\end{equation}
We dropped only the nonnegative $i=2$ term. On the other hand $R_w(m)/s\to1/12$ by \eqref{eq:15.1}, and $\log s/\log\ell\to2$ since $B>0$. Using \eqref{eq:14.3} again with the improved expression for $c_w(m)$ yields
\begin{equation}\label{eq:15.4}
 \limsup\frac{R_w(m)-\Gamma}{\sqrt s}
 \le\limsup\left(\frac{R_w(m)}s\,\frac{\sqrt s(\log s+O(1))}{\ell}
                        +\frac{\epsilon_p}{\sqrt s}\right)=\frac B6.
\end{equation}
Comparing \eqref{eq:15.3} and \eqref{eq:15.4}, every nontrivial limiting displacement satisfies
\begin{equation}\label{eq:15.5}
 \boxed{\quad
   \frac{((1+\alpha)r-\alpha)^2}{\alpha r(1-r)}
           =u+u^{-1}-2\le 2B,\qquad u=\frac{r}{(1-r)\alpha} .
       \quad}
\end{equation}

\subsection{Exact equality and attainability}

For any positive weight sequence satisfying
\[
 \frac{\sqrt s\log\ell}{\ell}\to B>0,\quad
 w_1\to1,\quad \sqrt s\,w_2\to\alpha>0,\quad s w_3\to1
\]
with finite $B,\alpha$, take a fixed $0<r<1$ for which \eqref{eq:15.5} is strict. Use the fixed shape $m=(r/2,1/2,(1-r)/2)$ in \eqref{eq:14.4}. Now $1/2-b_2=O(1/\sqrt s)$ by \eqref{eq:13.1}, since $\lambda/w_2=\sqrt s\,w_1w_3=O(1/\sqrt s)$. Thus $g_2(m_2-b_2)^2=O(1)$ and \eqref{eq:15.3} is an equality in the limit. At $y=1$ we get
\[
 \frac{J_p-\ell\Gamma}{\ell\sqrt s}
       \longrightarrow \frac{u+u^{-1}-2}{12}-\frac B6<0.
\]
At $y=\ell^2$ the additional term $R_w(m)\Psi(\ell^2)$ makes $J_p>\ell\Gamma$ eventually. The construction of \eqref{eq:14.4} has $L>0$, simple leading pair values and the shape estimates \eqref{eq:14.4} uniformly for $1\le y\le\ell^2$. Continuity supplies an intermediate $y$ with $J_p=\ell\Gamma$ \emph{exactly} and the same two limiting shapes. For equality in \eqref{eq:15.5} approach $r$ by strict choices, for instance by moving $\log u$ towards zero. For each successive fixed choice choose a threshold beyond which the construction works with shape error below the reciprocal of its index, with thresholds strictly increasing to infinity. Use the latest available choice. This attains each endpoint as a limit.

For any $0<B<\beta$ and any $\alpha>0$, admissible weights are obtained by taking
\[
 T_p=B\ell/\log\ell,\qquad
 w_3=T_p^{-2},\qquad w_2=\alpha/T_p,\qquad w_1=1-w_2-w_3 .
\]
They are positive eventually, $s=T_p^2+O_\alpha(T_p)$, and the strict inequality $B<\beta$ ensures $s\le S_p$. This verifies attainability under the ceiling without rounding $p$.

\subsection{Largest error}

At given $u>0$,
\[
 |r-r_*|=\frac{|u-1|\alpha}{(1+u\alpha)(1+\alpha)}
       \le\frac{|\sqrt u-1|}{\sqrt u+1}.
\]
Divide the denominator by $\alpha$ and use $\alpha^{-1}+u\alpha\ge2\sqrt u$. Equality holds at $\alpha=u^{-1/2}$. The square of the last bound is
\[
 \frac{\sqrt{u+u^{-1}+2}-2}{\sqrt{u+u^{-1}+2}+2},
\]
an increasing function of $u+u^{-1}$. Equations \eqref{eq:15.2}--\eqref{eq:15.5} therefore give the upper bound in \eqref{eq:13.3} along every sequence, including sequences approaching the supremum. For $\beta>0$, take $B<\beta$ approaching $\beta$, $u>1$ with $u+u^{-1}-2<2B$ approaching $2B$, and $\alpha=u^{-1/2}$. The preceding construction gives the lower limit for both measured shapes with exact scalar equality. At $\beta=0$ the upper bound suffices. If \eqref{eq:13.4} fails for an arbitrary ceiling, there is a subsequence on which $\sqrt{S_p}\log\ell/\ell$ is bounded below by some $b_0>0$. The same construction with any fixed $0<B<b_0$ and $u\ne1$ satisfying the strict constraint gives nonvanishing error along that subsequence. This proves the first assertion of \Thm{profiles}.

\subsection{Comparison with the actual minimum}
The relevant accuracy in $J_p$ now depends on the minimum at the actual weights. We first give a quantitative bound for $s\le p^{o(1)}$. Since $H(b)=W(b)V(b)/(3\Gamma)$ and $W(b)\ge1/s,\ V(b)\ge1$, we have $H(b)^{-1}=O(s^2)$. The trial \eqref{eq:14.4} at $b,y=1$, padded by zeros, gives
\begin{equation}\label{eq:16.1}
 j_{p,N}(w)\le G_p(w,b)+p^{-1/2+o(1)}=(1+o(1))\ell\Gamma .
\end{equation}
Here $|c_w(b)|=O(1+\log s)$ by $b_i\ge H(b)/4$. Attainment for these weights follows from \Thm{weights}.

We claim for either measured shape and $J_p\le2\ell\Gamma$ that
\begin{equation}\label{eq:16.2}
 \|m-b\|_2^2
       \le C\left(\frac{\sqrt s}{\ell}
              +\frac{J_p-j_{p,N}(w)}{\ell\sqrt s}\right).
\end{equation}
To prove this sort the weights in decreasing order. Put $k=\lambda s$, $E=J_p-j_{p,N}(w)$, $C(m)=c_w(m)+\log s$ and $H_m=H(m)$. Then
\[
 C(m)\ge 2+\log(2H_m),\qquad C(b)\le2+\log(8/k).
\]
The first bound uses $W(m),m_i\le1$. For the second, convexity of $z\log z$ gives $\sum\pi_i(b)\log b_i\ge\log W(b)$. Hence
$C(b)\le 2+\log(2H(b)/W(b)^2)=2+\log(2/(3\Gamma\lambda))$, since $W(b)=\lambda V(b)$. Use $\Gamma\ge s/12$.

By \eqref{eq:14.3} and \eqref{eq:16.1},
\[
 (R_w(m)-\Gamma)(\ell+c_w(m))
 \le \Gamma\big(C(b)-C(m)\big)+E+p^{-1/2+o(1)} .
\]
Since $\ell+c_w(m)\ge\ell/2$ eventually, \eqref{eq:14.2} yields
\begin{equation}\label{eq:16.3}
 \ell\sum_i g_i(m_i-b_i)^2
 \le C H_m\big[s(1+\log_+(1/k)+|\log H_m|)+E+p^{-1/2+o(1)}\big].
\end{equation}
Here $\log_+ v=\max(0,\log v)$. The coefficients satisfy
\[
 g_2\ge g_3\ge \sqrt s+\frac1{3w_2}
            \ge \sqrt s(1+1/(9k)),\qquad
       \tfrac13\sqrt s\,w_2\le k\le 3\sqrt s\,w_2 .
\]
Indeed $1/s\le w_3\le3/s,\ w_1\ge1/3$, and $z+1/z$ increases on $z\ge1$. Since the displacements sum to zero, the squares of the last two control one third of the total squared norm. Divide \eqref{eq:16.3} by $\ell\sqrt s(1+1/k)$, using boundedness of $H_m|\log H_m|$ and $\log_+(1/k)/(1+1/k)$. This proves \eqref{eq:16.2}, since the negligible $p^{-1/2+o(1)}$ is absorbed in $s$.

Suppose now that \eqref{eq:13.5} holds with $\sqrt{S_p}/\ell\to\gamma<\infty$. By \eqref{eq:16.1}, $J_p\le2\ell\Gamma$ eventually. If the limiting contact error is positive on a subsequence, extract again so that $\sqrt s/\ell\to B\in(0,\gamma]$ by \eqref{eq:16.2}. The same division in \eqref{eq:16.3}, retaining $H_m$, shows that $H_m$ stays bounded below, since $H_m(1+|\log H_m|)\to0$ at zero. It also shows $k$ stays bounded away from zero, since $(1+\log_+(1/k))/(1+1/k)\to0$ there. Thus the right side of \eqref{eq:16.3} is $O(s)$. As $g_2\ge s/9$, $m_2-b_2\to0$, so the other two displacements have nonzero limits after extraction. Then $g_1,g_3=O(\sqrt s)$, forcing precisely the hierarchy and right triangles in \eqref{eq:15.2}, with some $\alpha>0$.

For this hierarchy we can determine the optimal shape and the change in value. More precisely assume
\[
 \sqrt s/\ell\to B\in(0,\infty),\quad w_1\to1,\quad
 w_2\sqrt s\to\alpha\in(0,\infty),\quad sw_3\to1.
\]
Every sequence with $E=o(\ell\sqrt s)$ has, after extraction, limits as in \eqref{eq:15.2}, including the possible case $r=r_*$. For vanishing displacement this follows directly from \eqref{eq:13.1}, and for positive displacement it follows from the preceding paragraph. For any such subsequence, $\pi_1(m)\to1$, so
\[
 C(m)\longrightarrow 2+\log\!\frac{8(1-r)}r,\qquad
 C(m)-C(b)\longrightarrow-\log u,\qquad u=\frac{r}{(1-r)\alpha}.
\]
Using \eqref{eq:15.3}, which follows from \eqref{eq:14.2} and \eqref{eq:15.2} alone, in \eqref{eq:14.3} gives
\begin{equation}\label{eq:16.4}
 \liminf\frac{12}{s}\big(J_p-G_p(w,b)\big)
 \ge \phi_B(u):=\frac{u+u^{-1}-2}{B}-\log u .
\end{equation}
Indeed the difference of the two shape values is
$(R_w(m)-\Gamma)(\ell+c_w(m))+\Gamma(C(m)-C(b))$, with
$(\ell+c_w(m))/\sqrt s\to1/B$ and $12\Gamma/s\to1$.
Conversely, for each fixed $u>0$ take $r=\alpha u/(1+\alpha u)$ and the corresponding fixed $m$ in \eqref{eq:15.2}. As for the first profile, the dropped term in \eqref{eq:15.3} is negligible, so \eqref{eq:14.4} with $y=1$ gives convergence to $\phi_B(u)$ in \eqref{eq:16.4}. These trials are available in every size.

The function $\phi_B(e^v)=(2\cosh v-2)/B-v$ has strictly positive second derivative and its unique minimum at $e^v=u_B=(B+\sqrt{B^2+4})/2$. Since $E=o(s)$ here, the upper trials and \eqref{eq:16.4} force
\begin{equation}\label{eq:16.5}
 \frac{12}{s}\big(j_{p,N}(w)-G_p(w,b)\big)\to\phi_B(u_B),\qquad
          r=\frac{\alpha u_B}{1+\alpha u_B} .
\end{equation}
The uniqueness gives the same limits along the entire sequence. In particular $u_B>1$, so $r\ne r_*$.

By the maximization over $\alpha$ above, the largest possible error at this $B$ is $(\sqrt{u_B}-1)/(\sqrt{u_B}+1)$, increasing in $B$. This gives the upper bound in \eqref{eq:13.6}, including vanishing errors. For $0<B<\gamma$, choose the same weights as for the first profile with $T_p=B\ell$ in place of $B\ell/\log\ell$, and take $\alpha=u_B^{-1/2}$. Then $s\le S_p$ eventually. Take actual minimizers in two rows, which exist by \Thm{weights}. Formula \eqref{eq:16.5} gives the desired lower limit as $B$ increases to $\gamma$. When $\gamma=0$ use \eqref{eq:16.2}. If $S_p=o(\ell^2)$ fails, the same choices with fixed positive $B$ strictly below a subsequential lower bound for $\sqrt{S_p}/\ell$ prove necessity for arbitrary ceilings. $\square$

\section{Collapse of one side beyond the second threshold}\label{sec:collapse}

Here $r>0$ is a weight parameter. For the family below we have $s\sim r^{-2}$ and $w_2\sqrt s\to1$. When $r\ell\to\lambda_0\in(0,\infty)$, the parameters in \eqref{eq:16.5} are $B=1/\lambda_0$, $\alpha=1$. The squared leg ratio $d$ below is $1/u_B$. The estimates of \Thm{weights} also resolve the length of the shrinking leg beyond that scale.

\begin{thm}[A transition for exact optimizers]\label{th:collapse}
Take
\[
 w=(1-r-r^2,r,r^2),\qquad r\to0,\qquad r^2\ge p^{-\eta},\qquad \lambda=r\ell .
\]
Take $\eta$ as in \Thm{weights}, decreased if necessary so that $\eta<1/20$. If $\lambda\to\lambda_0\in[0,\infty]$, then for every exact prescribed-weight optimizer
\begin{equation}\label{eq:20.1}
 \widehat A^{\mathrm{obs}}\ \longrightarrow
 \frac{(1,1+d,d)}{2(1+d)},\qquad
 d=\begin{cases}
 0&\lambda_0=0,\\
 (\sqrt{1+4\lambda_0^2}-1)/(2\lambda_0)&0<\lambda_0<\infty,\\
 1&\lambda_0=\infty .
 \end{cases}
\end{equation}
For $0<\lambda_0<\infty$,
\begin{equation}\label{eq:20.2}
 \frac{j_p(w)}{\Gamma}=\ell+2-\log s+
     \log(8d)+\lambda_0(d+1/d-2)+o(1).
\end{equation}
For $\lambda\to0$, set $M_p=\ell+\log(r^3\ell)$. Then
\begin{equation}\label{eq:20.3}
 \frac{A_3^{\mathrm{obs}}}{A_1^{\mathrm{obs}}}\sim r M_p,\qquad
 \frac{j_p(w)}{\Gamma}=\ell+2-\log s+\log(8r M_p)+1+o(1).
\end{equation}

When $\lambda\to0$, the normalized ray in \eqref{eq:13.1} still tends to $(1/4,1/2,1/4)$. Here $M_p$ is local to this section. Both sets of observed sides have the stated asymptotics.
\end{thm}

We use the conclusions of \Thm{weights} and elementary scalar estimates. Take $r\to0,\ r^2\ge p^{-\eta}$, $w=(1-r-r^2,r,r^2)$. Write $q=(q_1,q_2,q_3)=\widehat a^p$ in this section only. More generally let $q$ denote any positive squared sides normalized to sum one. Set
\[
 \begin{gathered}
 W=w\cdot q,\qquad B_q=\sum_i q_i/w_i,\qquad a=q/W,\qquad C=\ell+2-\log s,\\
 R(q)=\frac{f(a)}{\Gamma}=\frac{4WB_q}{(s-3+2\sqrt s)H(q)}.
 \end{gathered}
\]
Thus $R\ge1$ and
\begin{equation}\label{eq:20.4}
 T=C+\log\frac{2H(q)}{W^2}-E(q/W),\qquad
 \frac{j_p(w)}{\Gamma}=R(q)T(q/W)+O(p^{-1/3})
 \quad\text{at }q=\widehat a^p.
\end{equation}
In computing $R,T$ any positive multiple of $q$ gives the same answer when $W,B_q$ are recomputed. On ${\mathcal C}_w$, $T\ge\ell/2$ for large $p$ because $s\le3p^\eta,\ H(a)\ge1/(100s)$, and $E(a)\le\log\max_i a_i\le\eta\ell$. Also
\begin{equation}\label{eq:20.5}
 r^2s=1+r+O(r^2),\qquad r^2(s-3+2\sqrt s)=1+3r+O(r^2).
\end{equation}
For a fixed $d>0$ use the test vector $(1,1+d,d)$, having $H=4d$. It is admissible eventually since $W=1+rd+r^2(d-1)$ and $1/(100s)\to0$. Here $r^2 B_q=d+r(1+d)+r^2/(1-r-r^2)$, and $E(q/W)\to0$. Therefore
\begin{equation}\label{eq:20.6}
 R=1+r(d+1/d-2)+O_d(r^2),\qquad T=C+\log(8d)+o_d(1).
\end{equation}
At the optimizing $q$, comparison with $d=1$ gives $R\le4$ eventually by $T\ge\ell/2,\ C\le\ell+2$. Thus $H(q)\ge cWB_q/s$ by \eqref{eq:20.4}--\eqref{eq:20.5}. For $\sum q_i=1$, $E(q/W)\le\log(1/W)$. Consequently with absolute positive constants
\begin{equation}\label{eq:20.7}
 T-C\ge\log(c B_q/s)\ge\log(c' q_3),\qquad
 R\ge(1-C_1 r)(1+r q_2/q_1)(1+r q_2/q_3).
\end{equation}
For the last inequality use $H(q)=4q_1 q_3-(q_2-q_1-q_3)^2\le4q_1q_3$, $W\ge(1-r-r^2)(q_1+r q_2)$, $r^2B_q\ge q_3+r q_2$, and \eqref{eq:20.5}.

\subsection{A positive or infinite limit of the weight parameter times the logarithm}

Suppose $\liminf r\ell>0$. Then $\log s=O(\log\ell)$, $T/\ell\to1$ uniformly on the cutoff by the bounds $a_i\le1/r^2,\ H(a)\ge1/(100s),\ H(a)\le1/A_w$, and $0\le E(a)\le\log(1/r^2)$ by Jensen. Comparison with \eqref{eq:20.6} forces $R\to1$. In fact $q_1,q_3$ are bounded below. Otherwise take a converging subsequence with $q_1$ or $q_3$ tending to zero. Then $H(q)>0$ and the last identity preceding this paragraph force $q_2\to1/2$ and the other extreme coordinate to $1/2$. By \eqref{eq:20.7},
\[
 RT-C=(R-1)T+T-C
 \ \ge\ c_2\lambda(1/q_1+1/q_3)-C_2\lambda+\log(c' q_3)
\]
there, using $T/\ell\to1$. After division by $\lambda$ the right side tends to $+\infty$, because $1/u$ dominates $|\log u|$ at zero and $\lambda$ stays bounded below. This contradicts the upper bound from $d=1$ in \eqref{eq:20.6}.

In every convergent subsequence, $R\to1$ and \eqref{eq:20.5} now force $H(q)/(4q_1q_3)\to1$, so $q_2-q_1-q_3\to0$. Reexpress the shape as $(1,b,d')$ with $b=q_2/q_1,\ d'=q_3/q_1\to d>0$. Then $b\to1+d$. For these varying shapes,
\[
 R=\frac{4d'}{4d'-(b-1-d')^2}
       \left[1+r(b-1+b/d'-3)+O(r^2)\right].
\]
This follows by expanding the two linear factors $W=1+r(b-1)+r^2(d'-1)$ and $r^2 B_q=d'+rb+r^2/(1-r-r^2)$, on a compact set with $d'>0$ bounded below. The prefactor is at least one, so
$\liminf(R-1)/r\ge d+1/d-2$. Also $T-C\to\log(8d)$. When $\lambda\to\lambda_0\in(0,\infty)$, these give
\[
 \liminf(RT-C)\ge \log(8d)+\lambda_0(d+1/d-2).
\]
Testing each fixed positive $d$ in \eqref{eq:20.6} gives the matching upper bound by the infimum of this scalar expression. Its derivative has sign that of $\lambda_0 d^2+d-\lambda_0$, strictly increasing from a negative to a positive value, with exactly the root in \eqref{eq:20.1}. Thus every subsequential limit has that root and the values converge as in \eqref{eq:20.2}. If $\lambda\to\infty$, divide $RT-C$ by $\lambda$ instead. The lower bound becomes $d+1/d-2\ge0$, while the test $d=1$ gives upper limit zero since $\ell r^2/\lambda=r\to0$. Hence $d=1$ in that case.

\subsection{The regime of a vanishing product}

Let $M_p=\ell+\log(r^3\ell),\ \delta=r M_p$ and $C_0=C+\log(8\delta)$. Then $\ell/2\le M_p\le2\ell$ eventually by $r^2\ge p^{-\eta}$, $\delta\to0$, and
\[
           C_0=M_p+2+\log(8M_p/\ell)-\log(r^2s)=M_p+O(1).
\]
For each fixed $z>0$ the test $(1,1+z\delta,z\delta)$ is admissible eventually since $H/W^2\sim4z\delta$ and $\delta/r^2=M_p/r\to\infty$. The exact factors used in \eqref{eq:20.6} now give
\[
 R=1+\frac1{zM_p}+o(1/\ell),\qquad T=C_0+\log z+o(1).
\]
Indeed $r=o(1/\ell)$, $r^2/(z\delta)=r/(zM_p)=o(1/\ell)$, and $E(q/W)\to0$ by continuity of $y\log y$ at zero, with the first argument tending to one and the other weights tending to zero. Thus $RT-C_0$ at the optimum has upper limit at most one by $z=1$.

By \eqref{eq:20.7}, $T-C_0\ge\log(c q_3/\delta)$ for normalized optimizing $q$, with a changed absolute constant $c>0$. Since $R\ge1,\ T>0$, it follows that $q_3=O(\delta)$. Thus $q_1,q_2\to1/2$ by $H>0$. Now the second inequality of \eqref{eq:20.7} gives $R-1\ge c_3 r/q_3$ eventually, since $q_2$ is bounded below and $q_3\to0$. As $T\ge\ell/2$ and $M_p\le2\ell$,
\[
         RT-C_0\ge c_4\delta/q_3+\log(c q_3/\delta).
\]
The right side diverges if $q_3/\delta\to0$. Hence $q_3\asymp\delta$ and $(R-1)T$ stays bounded. In particular $R=1+O(1/\ell)$.

Pass to any subsequence along which $d'=q_3/q_1$ satisfies $d'/\delta\to z>0$, and put $b=q_2/q_1\to1$. On the representative $(1,b,d')$, the numerator factor multiplying $4d'/H$ in $R$ is
\[
 \frac{(1+r(b-1)+r^2(d'-1))(1+rb/d'+r^2/((1-r-r^2)d'))}
      {r^2(s-3+2\sqrt s)}
        =1+\frac{1/z+o(1)}{M_p}.
\]
Thus $H/(4d')\to1$ on this representative since $R\to1$. The prefactor $4d'/H\ge1$ gives $\liminf M_p(R-1)\ge1/z$. The entropy term tends to zero as for the test, so $T-C_0\to\log z$ and $T/M_p\to1$. Consequently $\liminf(RT-C_0)\ge\log z+1/z$. This function decreases up to $z=1$ and increases thereafter, with minimum one. The matching test forces $z=1$ for every such subsequence and $RT-C_0\to1$. This proves \eqref{eq:20.3} for the minimizing shape and value. The error $p^{-1/3}$ in \eqref{eq:17.2} is $o(\delta)$ since $r\ge p^{-\eta/2}$ and $M_p\ge\ell/2$. Thus \eqref{eq:20.1} and the side ratio in \eqref{eq:20.3} hold for the actual contacts. Finally $\mu=\sqrt{A_w w_1w_2w_3}\sim r^2$, so $w+\mu w^{-1}\to(1,0,1)$. Applying $H_0^{-1}$ and normalizing gives $(1/4,1/2,1/4)$. This proves \Thm{collapse}.

\subsection{Exact first-order identity even for near-optimal triples}

Take $r=\ell^{-2}$ in \Thm{collapse}. Thus all weights have subpower size. Use squared sides proportional to $(1,3,2)$ with $w\cdot a=1$ and $b=d_i=\alpha=0,\ m_i=k_i,\ x=z x_0$ for $1\le z\le\ell$ in the inverse formulas of \sct{frames}. All parameters are admissible uniformly in $z$ for large $p$. This follows from bounded positive sides and area, $x_0=2s/H$ of subpower size, and $\nu=h g_1$ with the bounds proved there. In particular $L>0$, and the actual quotient is continuous in $z$. By \eqref{eq:18.5} and the computation \eqref{eq:20.6} with $d=2$,
\[
 J/\Gamma=(1+O(\ell^{-2}))
       \big(\ell+2-\log s+\log16+\Psi(z)+o(1)\big)+O(p^{-1/2+o(1)}).
\]
Since $\log s=4\log\ell+o(1)$, the value is less than $\ell$ at $z=1$ and greater than $\ell$ at $z=\ell$ eventually. Choose a root of $J=\ell\Gamma$ by continuity. The uniformity claimed here follows also by taking arbitrary sequences $z\in[1,\ell]$ in \eqref{eq:18.5}--\eqref{eq:18.6}. By \eqref{eq:20.3}, $j_p(w)/(\ell\Gamma)\to1$, so these triples satisfy $J/j_p(w)\to1$. Their normalized observations tend to $(1/6,1/2,1/3)$ by \eqref{eq:18.6}, while \eqref{eq:13.1} tends to $(1/4,1/2,1/4)$ and the actual minimizers give $(1/2,1/2,0)$ by \eqref{eq:20.1}. The three limits are different. Thus even imposing relative optimality together with the exact first-order value allows a contact triangle different from both the ray in \eqref{eq:13.1} and the triangle at the actual minimum.

\part{Arbitrary dimensions}\label{part:many}

\section{Four dual tests and simultaneous rigidity}\label{sec:U1}

We return to finite rectangular matrices of arbitrary size. We use only the definitions and the elementary duality estimates of Sections~\ref{sec:intro} and~\ref{sec:duality}. Throughout this part let
\[
 a=\log2,\qquad b=\tfrac12[\log(4a/3)-1],\qquad \beta=\ell/p .
\]
For $S=3^{1/q}$ define $t,v,P_*$ by
\begin{equation}\label{eq:U1.1}
 (2+t^q)^{1/q}=2+(2-S)t,\qquad
 v=(2+t^q)^{1/p},\qquad P_*=\frac{1+t}{St}.
\end{equation}
\sct{U5} proves existence and uniqueness of $t>0$. Here $P_*$ is a coordinate test for a scalar family. The four losses contain information about the individual matrices.

The three diagonal matrices with a single $-t^\theta$ in successive positions and $1$ in the other two positions each have norm $v$. Testing each pair at its common positive coordinate gives quotient $P_*$. The actual quotient is strictly larger. We will prove that their difference and $C_p-P_*$ are exponentially small. In particular every fixed size with both dimensions at least three has sharp constant asymptotic to $p/(3\log 2)$.

\subsection{Relation to the unrestricted problem}

Esa's construction and synthesis \cite{esa} and Xu's work \cite{xu} on complex diagonal matrices give cyclic formulas for the diagonal problem in the large-exponent range. The diagonal expansion through the constant term, with the remainder used here, appears in \cite{diagonal}. The unrestricted leading asymptotic and a quantitative upper bound are stated in \cite{leading,rate}. See also \cite{largep}. The spectral separation argument in Sections~\ref{sec:U2} and~\ref{sec:U3} uses the approach of \cite{leading,rate}, retaining separate estimates on the missing contact for each input.

The Prove2Me records \cite{cyclic,center} report the unrestricted cyclic bound for $p\ge256$ and the associated dual-center theorem as proved. The dated Formalpedia export \cite{export} labels the parent solution as an accepted sketch and lists the dependency as open. We treat the stronger result as reported. It would identify $C_p$ with the cyclic maximum and thus imply the scalar comparison in Appendix~\ref{sec:scalar}. Our argument is independent of that identification. We make no priority claim for the scalar leading term or the diagonal expansion.

For fixed exponents, the unrefereed manuscripts \cite{quartic,sextic} give stability statements at $p=4,6$, including cyclic approximants with orthogonal initial and final supports in the sextic case. The estimate below is uniform as $p$ grows. It relates the quotient to four nonnegative losses and approximates the three inputs and the three contacts simultaneously in the original dimensions.

\begin{thm}[Four tests and rigidity]\label{th:tests}
Normalize $\sum_i w_i=1$ and assume $L>0$. Put
\[
 \eta=\theta^{1/3}\log(1/\theta),\qquad
 \xi=\left|D/(3a\theta L)-1\right|+\eta .
\]
For $p$ sufficiently large and $\xi$ sufficiently small, with absolute thresholds,
\begin{equation}\label{eq:U1.2}
 \max_i|w_i-1/3|+|L-2/3|\le C\sqrt{\xi},\qquad
 \max_{i<j}|pD_{ij}-2a/3|\le C\xi^{1/4}.
\end{equation}
In particular the respective limits are $1/3,2/3,2a/3$ whenever $L/D\sim p/(3a)$, even for growing dimensions.

For sufficiently small $\xi$ all weights are positive. For the stronger estimates use the Hermitian dilation of \sct{duality}, which preserves every norm in the problem. Write $Y_i=X_i/w_i$ in that representation. Let $H_i$ be any Hermitian unit Schatten $q$ matrix attaining the norm of the sum of the other two inputs in trace duality. Use $H^\#=\sgn (H)|H|^\theta$, $|V|_H^2=\tr |H|^{1-\theta}V^2$ for Hermitian $V$, and
\[
 m(A,B)=\sum_{x,y}\min(x,y)^q\tr (P_x Q_y)
\]
for positive semidefinite $A,B$ with respective spectral projections $P_x,Q_y$. Set
\[
 L_*=1-\frac{2-t^\theta}{S v},\qquad D_*=2-2/v,\qquad
 \mathcal E=e^{-cp}+\frac{(P_*-L/D)_+}{p},\qquad u_+=\max(u,0).
\]

\noindent\textbf{Four tests.} In the Hermitian representation put $\rho=1-L$, $U=\sum_iw_iY_i$ and $M_{i\pm}=(H_i)_\pm$ for the positive and negative parts. For $\sigma\in\{+,-\}$ use
\[
 A_\sigma^i=M_{j\sigma}+M_{k\sigma}+t M_{i,-\sigma},\qquad
 A_\sigma^0=\sum_i M_{i\sigma},\qquad
 n_b=\left(\sum_\sigma\tr \big[(A_\sigma^b)^q\big]\right)^{1/q}
 \quad (b=0,1,2,3).
\]
With $F=\sum_iw_i[n_i-\tr Y_i(H_j+H_k-tH_i)]$ and $G=\rho n_0-\tr U\sum_i H_i$, both nonnegative, the estimate is
\begin{equation}\label{eq:R}
 c_0(G+F/t)-Ce^{-cp}\ \le\ S(P_*D-L)\ \le\ G+F/t.
\end{equation}
It holds in the entire neighborhood of \Thm{tests}, with $c_0,c,C>0$ independent of both dimensions and $p$. See \eqref{eq:U6.9}--\eqref{eq:U6.10}. For normalized positive-weight sequences with $L>0$ the criterion $G+F/t=o(L)$ is equivalent to $L/D\sim p/(3a)$. Replacing $(P_*-L/D)_+$ in $\mathcal E$ by $C_p-L/D$ is permissible because $C_p>P_*$ by the cyclic witness in Appendix~\ref{sec:scalar}.

\noindent\textbf{Common singular vectors after the Mazur map.} Under the same hypotheses use the original rectangular matrices $Y_i=X_i/w_i$. For a singular value decomposition $Y=U\diag (s)V^*$ set
$\Phi_\gamma(Y)=U\diag (s^{\gamma/2})V^*$ for $\gamma>0$.
Write $J_i$ for a rectangular unit $q$-norm matrix attaining the norm of the pair sum omitting $i$. We call such a norming matrix a contact. There exist rectangular matrices $R_i$ of Hilbert--Schmidt norm one on the same spaces, with
$R_i^*R_j=R_i R_j^*=0$ for $i\ne j$, such that for each permutation $(i,j,k)$,
\begin{equation}\label{eq:M}
 \|\Phi_q(J_i)-R_i\|_2^2+
 \left\|\Phi_p(Y_i)-
 \frac{R_j+R_k-t^{q/2}R_i}{\sqrt{2+t^q}}\right\|_2^2
 \le C\mathcal E .
\end{equation}
All six approximants admit a common pair of singular vector bases with signed diagonal coefficients. Taking $L/D\sim p/(3a)$ suffices for convergence, since then $\mathcal E=o(1)$. The constants are independent of both dimensions. Orthogonality on the original domain and range is part of the conclusion.

\noindent\textbf{Individual contact estimates.} Return to the Hermitian representation for $Y_i,H_i$. Under the same smallness conditions, decreasing the threshold on $\xi$ if necessary, for every $i\ne j$,
\begin{equation}\label{eq:U1.3}
 \begin{aligned}
 |w_i-1/3|+|L-L_*|+\sqrt p\,|D_{ij}-D_*/3|&\le C\sqrt{\mathcal E},\\
 m(|H_i|,|H_j|)+p\,|Y_i-v^{-1}H_j^\#|_{H_j}^2
       +|Y_i+t^\theta v^{-1}H_i^\#|_{H_i}^2&\le C\mathcal E .
 \end{aligned}
\end{equation}
In particular all these errors are exponentially small if $L/D\ge P_*$. \Thm{dimension} in \sct{U8} proves the exact size threshold and a quantitative block decomposition.
\end{thm}

The factor $1/t$ in \eqref{eq:R} is essential in the argument. Each individual test places a small negative weight $-t$ on its missing contact. We use the loss in this test to bound the increase in trace power when positive parts overlap. The full-sum test provides a second estimate of this overlap. Combining them leaves a positive multiple of each of the four losses in \eqref{eq:U6.10}.

\section{Spectral separation of two contacts}\label{sec:U2}

Use Hermitian matrices under the paired dilations of \sct{duality}. Eigenvalue lists include the kernels. The dyadic numbers below are $2^j$ with $j\in\mathbb Z$.

\noindent\textbf{Positive sums.} For positive $A,B$ with spectral projections $P_x,Q_y$, put $\mu_{xy}=\tr P_xQ_y$. We use
\begin{equation}\label{eq:U2.1}
 \tr (A+B)^q\le\sum_{x,y}(x+y)^q\mu_{xy},
 \qquad
 \tr |A-B|^q\le\tr (A^q+B^q).
\end{equation}
For the first inequality maximize
$2\Re\tr Z-\tr Z^*AZ-\tr Z^*Z(B+tI)$
for $t>0$. Over Hermitian $Z$ the maximum is $\tr (A+B+tI)^{-1}$ by completing the square. Over all $Z$ it is $\sum\mu_{xy}/(x+y+t)$ by entrywise maximization in the two bases. The affine terms in $s^2/(s+t)=s-t+t^2/(s+t)$ agree on both sides. Integrate the resulting inequality against $c_q t^{q-2}\,dt$ on $(0,\infty)$, where $c_q^{-1}=\int_0^\infty u^{q-2}/(1+u)\,du$. Substitution gives the first assertion. Test $A-B$ on its eigenvectors and use scalar Jensen with $A$ for positive eigenvalues and $B$ for negative ones to get the second.

Let $H,K$ have unit $q$ norm and spectral projections $P_x,Q_y$, now with signed eigenvalues. Write $\Delta=2-\|H+K\|_q$. Apply \eqref{eq:U2.1} to the positive and negative sums separately. With $\sigma$ ranging over the two signs this gives
\begin{equation}\label{eq:U2.2}
 q\Delta\ge 2-2\|(H+K)/2\|_q^q\ge
 \sum_{x,y}\left[|x|^q+|y|^q-2^{-\theta}
       \sum_\sigma(x_\sigma+y_\sigma)^q\right]\mu_{xy}.
\end{equation}
In the sequel a term with both eigenvalues zero is zero. Define
\[
 f(x,y)=\frac{(|x|+|y|)^q-|x|^q-|y|^q}
 {(2^\theta-1)(|x|^q+|y|^q)}
 \quad(xy>0),\qquad f=0\quad(xy\le0).
\]
The bracket in \eqref{eq:U2.2} equals $(1-2^{-\theta})(1-f)(|x|^q+|y|^q)$. For $xy>0$ put $v=\min(|x|,|y|)/\max(|x|,|y|)$. Then
\begin{equation}\label{eq:U2.3}
 0\le f\le1,\qquad c v^q\le f\le C v(1+|\log v|).
\end{equation}
The upper bound one is convexity. For the other upper bound differentiate $(1+v)^q-1-v^q$ in $q$ from $1$ to $1+\theta$. For the lower bound $(1+v)^q\ge1+qv$ and $v^q\le v$ leave at least $\theta v$ in the numerator after division by the larger magnitude to power $q$.

Set $R_0=\theta^{-1/3}$. Use the tail with mask $\mathcal T$ consisting of $u/2<|x|\le u$, $|y|\le u/(2R_0)$ for dyadic $u>0$, and $T(H:K)=\sum_{\mathcal T}|x|^q\mu_{xy}$. On it $|y|\le |x|/R_0$, and on its complement $|x|\le2R_0 |y|$. The two oriented masks are disjoint. A term with $x=0$ has zero tail weight. Since $v(1+|\log v|)$ increases on $[0,1]$ and $(1-2^{-\theta})/q=a\theta+O(\theta^2)$, the contribution of either mask has a uniform lower bound. By \eqref{eq:U2.2}--\eqref{eq:U2.3},
\begin{equation}\label{eq:U2.4}
 \Delta\ge (a-O(\theta^{1/3}\log(1/\theta)))\theta
       \big(T(H:K)+T(K:H)\big).
\end{equation}

For use below we record two consequences, the first also proved in \eqref{eq:2.3},
\begin{equation}\label{eq:U2.5}
 \begin{aligned}
 \sum_{x,y}\max(|x|,|y|)^{q-2}(x-y)^2\mu_{xy}&\le C\Delta/\theta,\\
 \sum_{xy<0}\min(|x|,|y|)\max(|x|,|y|)^\theta\mu_{xy}&\le C\Delta .
 \end{aligned}
\end{equation}
For the first line write $M=\max(|x|,|y|)>0$. The second derivative of $s^q$ between like magnitudes is at least $q\theta M^{q-2}$. Subtract that multiple of $s^2/2$ before applying midpoint convexity. This bounds the bracket in \eqref{eq:U2.2} below by $q\theta M^{q-2}(x-y)^2/4$, also at a zero endpoint by continuity. For opposite signs the bracket is at least $(1-2^{-\theta})M^q\ge c\theta M^q$, while $|x-y|\le2M$. For the second line take a unit $Y_0$ norming $H+K$, arbitrary unit if zero. The two deficits sum to $\Delta$. In the two bases split $H^\#-K^\#$ at $Y_0$ and sum squared entries weighted by $\min(|x|,|y|)^{1-\theta}$. By \eqref{eq:2.1} the sum is at most $4\Delta$. At opposite signs put $m=\min(|x|,|y|)$. Then $m^{1-\theta}(|x|^\theta+|y|^\theta)^2\ge m^{1-\theta}M^{2\theta}\ge m M^\theta$, as required.

\subsection{A missing contact}

For unit $Y$ put $d=d(Y,K)$, $d_H=d(Y,H)$, $T=T(H:K)$. We claim
\begin{equation}\label{eq:U2.6}
 d_H=\Re\sum_{\mathcal T}x\,\tr P_xQ_y(H^\#-Y)
       +O\left(\theta^{1/3}\frac{d+\Delta}{\theta}\right),
\end{equation}
\begin{equation}\label{eq:U2.7}
 d_H\le 2T+C\theta^{1/3}\frac{d+\Delta}{\theta}.
\end{equation}
In particular there is no dimension-dependent or absolute additive error. To prove \eqref{eq:U2.6}, set $F=K^\#-Y$. Direct expansion gives
\[
 d_H=d+\sum g(x,y)\mu_{xy}+
      \Re\sum (x-y)\tr P_xQ_yF,\qquad
 g=|x|^q/q+\theta|y|^q/q-x\,y^\# .
\]
Off the tail, the same-sign version of $g$, with $s=|x|,t=|y|$, is bounded by
$C\theta(1+\log(2R_0))\max(s,t)^{q-2}(s-t)^2$.
For $s/t\in[1/2,2]$ use Taylor's formula. For $s<t/2$ use $s^q/q\le st^\theta$, and for $s>2t$ use $s(s^\theta-t^\theta)\le\theta s^q\log(s/t)$. Opposite signs add $2st^\theta\le4R_0\min(s,t)\max(s,t)^\theta$. Thus the off-tail scalar sum costs $O(R_0\Delta)$ by \eqref{eq:U2.5}. Weighted Cauchy--Schwarz bounds the off-tail linear sum by
\[
 \left(\sum_{\mathrm{off}}(x-y)^2|y|^{\theta-1}\mu_{xy}\right)^{1/2}
 |F|_K\le C\sqrt{R_0\Delta d/\theta}.
\]
The zero-zero entry is omitted. On the tail the $-y$ term costs at most $\sqrt{2Td}$ by the same calculation with $\sum_{\mathcal T}|y|^q\mu_{xy}\le T$. Combining $g$ with the $xK^\#$ term leaves the two pure powers. Their sum differs from $T$ by at most $\theta T$. Since $T\le C\Delta/\theta$ by \eqref{eq:U2.4}, these errors and $d$ are bounded by the error in \eqref{eq:U2.6}.

Now apply Cauchy--Schwarz directly to the surviving expression, using the eigenvector entries between the two bases. Its modulus is at most
\[
 \sqrt{T}\,|H^\#-Y|_H\le \sqrt{2T d_H}\le T+d_H/2 .
\]
Absorbing $d_H/2$ proves \eqref{eq:U2.7}. More generally, for any real $h$ the same sum with $Y$ replaced by $hH^\#$ is exactly $(1-h)T$. Hence
\begin{equation}\label{eq:U2.8}
 |d_H-(1-h)T|\le \sqrt T\,|Y-hH^\#|_H+
                 C\theta^{1/3}\frac{d+\Delta}{\theta}.
\end{equation}
Indeed for $Z=Y-hH^\#$ the two Cauchy--Schwarz factors come from the entries of the identity with weight $|x|^q$ on the mask and those of $Z$ with weight $|x|^{1-\theta}$, enlarged to all entries. No deficit or tail mass has been used as a divisor.

\noindent\textbf{Order of powers.} For $0<d<1$, $x^d$ on positive numbers is a positive multiple of
$\int_0^\infty x s^{d-1}/(x+s)\,ds$ by substitution. Inversion reverses positive definite order by conjugating to a comparison with the identity. Thus $X(X+sI)^{-1}=I-s(X+sI)^{-1}$ preserves order, and integration gives $X^d\ge Y^d$ for $X\ge Y\ge0$, with zero eigenvalues allowed by the same integral.

\section{First-order bound and rigidity, including vanishing losses}\label{sec:U3}

Normalize $\sum_i w_i=1$ when the triple is nonzero. If any input is zero, then $L=D$, so assume all $w_i>0$ and write $X_i=w_iY_i$. Choose a unit $q$ norm $H_j$ norming $\sum_{i\ne j}X_i$, with any unit choice for a zero sum. Use $d_{ij}=d(Y_i,H_j)$, $\Delta_{jk}=2-\|H_j+H_k\|_q$. When $i$ is summed, $j,k$ are its two complementary indices. By duality,
\begin{equation}\label{eq:U3.1}
 D=\sum_i w_i(d_{ij}+d_{ik})\ge\sum_i w_i\Delta_{jk},\qquad
 L-D\le w_jd_{jj}.
\end{equation}
Indeed the second inequality uses $H_j$ on the full sum, with the observed part of the deficit at most $D$.

Suppose $L>D$. Multiply \eqref{eq:U2.7} for $(Y_j,H_j,H_k)$ by $h_{ij}=\min(w_i,3w_j)$ and sum over ordered $i\ne j$, with $k$ the third index. The errors cost $O(\theta^{1/3}D/\theta)$ by $h_{ij}\le 3w_j,w_i$ and \eqref{eq:U3.1}. For each $i$ pair the two tails by \eqref{eq:U2.4}, with both coefficients at most $w_i$. More explicitly, $\sum h_{ij}d_{jk}\le3D$, $\sum h_{ij}\Delta_{jk}\le2D$, and $\sum h_{ij}T(H_j:H_k)\le D/[(a-C\eta)\theta]$. Writing $s_j=d_{jj}-(L-D)/w_j\ge0$, we get
\begin{equation}\label{eq:U3.2}
 (L-D)\sum_{i\ne j}\min(w_i/w_j,3)+\sum_{i\ne j}h_{ij}s_j
 \le (2/a+O(\theta^{1/3}\log(1/\theta)))D/\theta.
\end{equation}
For an unordered pair with larger-to-smaller ratio $x\ge1$, the contribution is $x+1/x$ up to $3$, and $3+1/x$ thereafter. In particular the sum is at least six. This again gives $D=0\Rightarrow L=0$ for large $p$ and yields $3a\theta L/D\le1+o(1)$ for $D>0$, also when $L\le D$.

More precisely, dropping the nonnegative slack in \eqref{eq:U3.2} gives $6(L-D)\le(2/a+O(\eta))D/\theta$ when $L>D$. Dividing by $6pD$ and using $1/(p\theta)=1-1/p$ yields $C_p/p\le 1/(3a)+O(p^{-1/3}\log p)$, the other case being immediate. This scalar rate already appears in \cite[Section 3]{rate}. Keeping the slack and the weight ratios gives the following individual bounds.

\subsection{Quantitative rigidity}

Assume the hypotheses of \eqref{eq:U1.2}. Thus $\theta\le\theta^{1/3}\le\eta\le\xi$ eventually and $D=3a\theta L(1+O(\xi))\le L/2$. All weights are positive. We first control the weights and slack in the contact tests.

By \eqref{eq:U3.2},
\[
 (L-D)\sum_{i\ne j}\min(w_i/w_j,3)+\sum_{i\ne j}h_{ij}s_j
 \le (2/a+C\eta)D/\theta\le(6+C'\xi)L .
\]
For an unordered pair write $r\ge1$ for the larger weight divided by the smaller. Its contribution to the first sum is at least three if $r\ge3$, and equals $2+(r-1)^2/r$ otherwise. Subtract $6(L-D)$, using $6D=O(\theta L)$. Both the excess in the first sum times $L-D$ and the whole second sum are nonnegative and at most $C\xi L$. Thus no ratio is at least three when $\xi$ is small enough, and $|r-1|\le C\sqrt{\xi}$. Since the weights sum to one,
\begin{equation}\label{eq:U3.3}
 w_j=1/3+O(\sqrt{\xi}),\qquad w_j\ge1/4,\qquad
 0\le s_j\le C\xi L,\qquad d_{jj}=L/w_j+O(\xi L).
\end{equation}
Indeed each $h_{ij}$ is now at least $1/4$. The last equality uses $D/w_j=O(\theta L)$. For all distinct $i,j,k$, $d_{jk}\le D/w_j$ and $\Delta_{jk}\le D/w_i$ are $O(\theta L)$. In particular \eqref{eq:U2.4} gives $T(H_j:H_k)\le CL$ for every orientation without assuming $L$ bounded below.

\subsection{A relative estimate before dividing by the loss}

Let $U=\sum_i w_iY_i$, with $\|U\|_p=1-L$. For each $j$,
\[
 0\le\|U\|_p-\tr UH_j
   =\sum_i w_i d_{ij}-L
   =w_js_j+\sum_{i\ne j}w_i d_{ij}-D
   \le w_js_j\le C\xi L .
\]
If $U\ne0$, \eqref{eq:2.1} on $U/\|U\|_p$ bounds $|U-(1-L)H_j^\#|_{H_j}^2$ by $2\|U\|_p(\|U\|_p-\tr UH_j)\le C\xi L$. At $U=0$ the squared seminorm is zero. When $i\ne j$, $|Y_i-H_j^\#|_{H_j}^2\le2d_{ij}\le C\theta L$. Subtract $\sum_{i\ne j} w_i(Y_i-H_j^\#)$ from $U-(1-L)H_j^\#$. This leaves $w_j(Y_j-\alpha_jH_j^\#)$, with $\alpha_j=1-L/w_j$. The seminorm triangle inequality, $(x+y+z)^2\le3(x^2+y^2+z^2)$ and $w_j\ge1/4$ prove
\begin{equation}\label{eq:U3.4}
 |Y_j-\alpha_jH_j^\#|_{H_j}^2\le C\xi L.
\end{equation}
Apply \eqref{eq:U2.8} with $Y=Y_j,H=H_j,K=H_k,h=\alpha_j$ and $T=T(H_j:H_k)$. By \eqref{eq:U3.4} and $T\le CL$ the replacement cost and every other term are bounded by
\begin{equation}\label{eq:U3.5}
 \left|d_{jj}-\frac L{w_j}T\right|
 \le \sqrt{CL}\sqrt{C\xi L}+C\theta^{1/3}\frac{C\theta L}{\theta}
 \le C'\sqrt{\xi}\,L.
\end{equation}
In particular these errors are $o(L)$ along every sequence with $\xi\to0$, even if the losses initially have no lower bound. Combining \eqref{eq:U3.3} and \eqref{eq:U3.5}, we may now divide by $L/w_j>0$ to get $1-C\sqrt{\xi}\le T\le1$.

Apply \eqref{eq:U2.4} in both orientations to get $\Delta_{jk}\ge(2a-C\sqrt{\xi})\theta$. Since $D\ge\sum_i w_i\Delta_{jk}$ and $D\le 3a\theta L(1+\xi)$, this gives $L\ge 2/3-C\sqrt{\xi}$. On the other hand $L-D\le w_jd_{jj}\le 2w_j$ for each $j$, whence $3(L-D)\le2$. Thus $L=2/3+O(\sqrt{\xi})$, $D=(2a+O(\sqrt{\xi}))\theta$. Substituting back gives the relations
\[
 d_{jj}=(3+O(\sqrt{\xi}))L,\qquad T(H_j:H_k)=(3/2+O(\sqrt{\xi}))L.
\]

\subsection{Individual pair defects}

Put $x=d_{ij}/\theta,y=d_{ik}/\theta$ for complementary $j,k$. Every such sum satisfies $x+y\ge 2a-C\sqrt{\xi}$ by the preceding gap estimate. Their weighted mean is $D/\theta=2a+O(\sqrt{\xi})$. Since each weight is at least $1/4$, subtracting the common lower bound gives $x+y=2a+O(\sqrt{\xi})$ for each pair.

For $1/4\le\lambda\le3/4$, test $Y_i$ against $\lambda H_j+(1-\lambda)H_k$. We claim
\[
 \begin{gathered}
 \lambda x+(1-\lambda)y
 \ge \theta^{-1}\big(1-\|\lambda H_j+(1-\lambda)H_k\|_q\big)
 \ge \mathcal H(\lambda)-C\sqrt{\xi},\\
 \mathcal H(\lambda)=-\lambda\log\lambda-(1-\lambda)\log(1-\lambda).
 \end{gathered}
\]
Indeed the proof of \eqref{eq:U2.4} with scaled matrices gives a lower bound for the power gap as the overlap sum of the nonnegative scalar kernel
\[
 \lambda|u|^q+(1-\lambda)|v|^q-
 \sum_{\pm}(\lambda u_\pm+(1-\lambda)v_\pm)^q .
\]
On the $H_j:H_k$ tail divide by $|u|^q$ and put $r=|v/u|\le1/R_0$. The result is $\lambda-\lambda^q$ plus an error of magnitude at most $C\theta r(1+|\log r|)$, with value zero for this error at $r=0$. For like signs the difference is
$(1-\lambda)r^q-(\lambda+(1-\lambda)r)^q+\lambda^q$.
It vanishes at $q=1$. Its derivative in $q$ is bounded as stated without $\theta$, since $s^q\log s$ has bounded derivative in $s\in[1/4,1]$ uniformly in $q$. For opposite signs the difference is $[(1-\lambda)-(1-\lambda)^q]r^q$. On the reverse tail exchange $\lambda$ and $1-\lambda$. Each tail mass is $1+O(\sqrt{\xi})$, and $R_0^{-1}(1+\log R_0)=O(\eta)$. Now use $\lambda-\lambda^q=-\theta\lambda\log\lambda+O(\theta^2)$ uniformly on this interval, its counterpart for $1-\lambda$, and $1-s\ge(1-s^q)/q$ at the norm of the convex combination. This proves the claim.

The entropy is $a$ at $1/2$, its derivative there is zero, and $|\mathcal H''|\le 16/3$ on the indicated interval. Set $u=\xi^{1/4}\le1/4$ by further decreasing the absolute threshold. Testing at $1/2\pm u$ gives
\[
 (x+y)/2\pm u(x-y)\ge a-Cu^2-C\sqrt{\xi}.
\]
It follows that $|x-y|\le C\xi^{1/4}$, and $x,y=a+O(\xi^{1/4})$. Hence
\[
 pD_{ik}=p(w_i d_{ij}+w_k d_{kj})=2a/3+O(\xi^{1/4})
\]
since $p\theta=1+\theta$. Finally $L/D\sim p/(3a)$ implies $\xi\to0$ for the normalized sequences under consideration. This proves \eqref{eq:U1.2}.

\section{Overlap of positive sums}\label{sec:U4}

We use $1<q=1+\theta\le3/2$. For positive semidefinite matrices, with the overlap convention in \Thm{tests}, put
\[
 h(x,y)=(x+y)^q-x^q-y^q,\qquad
 J(P,Q)=\sum_{x,y} h(x,y)\tr P_xQ_y .
\]
By \eqref{eq:U2.1}, $J(P,Q)$ bounds the excess of $\tr (P+Q)^q$ over the two separate trace powers. Both $J$ and $m$ increase when either argument is multiplied by a scalar greater than one.

\noindent\textbf{Overlap lemma.} For $P,U,V\ge0$ and $R\ge2$,
\begin{equation}\label{eq:U4.1}
 \begin{aligned}
  J(P,U+V)&\le 64 R[J(P,U)+J(P,V)]+8\theta R^{-q}m(U,V).
 \end{aligned}
\end{equation}
This inequality preserves a factor $\theta$ in the last term even for spectra spanning arbitrarily many scales.

Put $W=U+V$. For $s>0$ set $E=1_{(Rs,\infty)}(U)$, $K=1_{(Rs,\infty)}(V)$ and let $\Pi$ project onto the sum of their ranges. Split $\Pi=\Pi_g+\Pi_b$ at eigenvalues of $E+K$ in $[1/2,2]$ and $(0,1/2)$ respectively. Then
\[
 \Pi_g\le2(E+K),\qquad \rank \Pi_b\le8\tr EK,
\]
since $\tr (E+K-\Pi)^2=\rank \Pi-\tr (E+K)+2\tr EK\le2\tr EK$. Write $W_0=U(I-E)+V(I-K)$. Then $0\le W_0\le W$, $W_0\le2Rs I$ and $W-W_0$ maps into $\Pi$.

\subsection{Trace-power excess}

Use spectral calculus to put $C_s(X)=\min(I,X/s)$ for $X\ge0$. The scalar formula
\[
 \int_0^\infty s^{q-1} C_s(x) C_s(y)\,ds
 =\int_0^x\int_0^y\frac{\max(u,v)^{q-2}}{2-q}\,dv\,du
\]
follows by integrating $s^{q-3}$ for $s>\max(u,v)$. On the other hand $h(x,y)$ is $q\theta$ times the same double integral with integrand $(u+v)^{q-2}$. These integrands are comparable up to absolute factors. Thus
\begin{equation}\label{eq:U4.2}
 J(P,W)\asymp\theta\int_0^\infty s^{q-1}
            \tr C_s(P) C_s(W)\,ds .
\end{equation}
All integrands are nonnegative and the integral is finite by the scalar formula. More precisely, the ratio of the two kernels after factoring out $\theta$ is between $q(2-q)2^{q-2}\ge3/8$ and $q(2-q)\le1$. Thus the right side in \eqref{eq:U4.2} with coefficient one is an upper bound and with coefficient $3/8$ is a lower bound.

Write $A=C_s(P)$ and $B=C_s(W)$. Split $B^{1/2}A^{1/2}$ by inserting $\Pi+(I-\Pi)$. The squared norm of the first part in Hilbert--Schmidt norm is at most
\[
 \tr A\Pi\le2\tr A(E+K)+8\tr EK .
\]
For the second use $B\le W/s$ and $(I-\Pi)W(I-\Pi)=(I-\Pi)W_0(I-\Pi)$. Its squared norm is at most
\[
 s^{-1}\|W_0^{1/2}(I-\Pi)A^{1/2}\|_2^2 .
\]
To avoid multiplying the rank loss by $R$, apply both estimates with a single \emph{right} projection $Q$ onto the kernel of $\Pi_b A^{1/2}$. The term $B^{1/2}A^{1/2}(I-Q)$ costs at most $\rank \Pi_b$ in squared norm because the product is a contraction. On $Q$, one has $\Pi A^{1/2}Q=\Pi_g A^{1/2}Q$. The two estimates just given, now on $Q$, therefore cost at most $\tr A\Pi_g$ and
\[
 2s^{-1}\tr A W_0+4R\tr A\Pi_g ,
\]
respectively. This proves
\[
 \tr AB\le8\tr EK+
        22 R\,\tr A(C_s(U)+C_s(V)),
\]
using twice the sum of squares, $E\le C_s(U)$, $K\le C_s(V)$, $W_0/s\le R(C_s(U)+C_s(V))$ and $4(1+4R)+4R\le22R$. Since
$\int_0^\infty s^{q-1}\tr EK\,ds=R^{-q}m(U,V)/q$,
\eqref{eq:U4.2} and $22\cdot8/3\le64$ prove \eqref{eq:U4.1}.

\section{Signed tests and a relative estimate for positive powers}\label{sec:U5}

For $n_*(s)=(2+s^q)^{1/q}$, the function $2+(2-n_*(s))/s$ decreases from $+\infty$ to $1$, with derivative $(2(2+s^q)^{-1/p}-2)/s^2$. This gives existence and uniqueness in \eqref{eq:U1.1}. At $s=d\theta$ with $a/2\le d\le 2a$ the function equals $1+2a/d+O(\beta)$, since $s^q=s+O(\theta\beta)$ and $n_*(s)=2+s-2a\theta+O(\theta\beta)$. Comparing first at the two endpoints and then at the root gives
\begin{equation}\label{eq:U5.1}
 t=a\theta(1+O(\beta)),\qquad 3a\theta P_*\to1 .
\end{equation}
Write $n_*=n_*(t)$. We work throughout Sections~\ref{sec:U5}--\ref{sec:U6} with normalized triples, $L>0$ and $\xi$ as in \Thm{tests} sufficiently small. By \eqref{eq:U1.2} we may assume $w_i\ge1/4$, $L\ge1/2$, $\alpha_i=1-L/w_i\le-3/4$ and $D\asymp\theta$. We will impose one further fixed smallness condition on $\xi$ to compare the weights. Every triple with $L/D\ge P_*$ is in this range after normalization for large $p$ by \eqref{eq:U3.2} and \eqref{eq:U5.1}.

Use $f$ from \eqref{eq:U2.3} in the eigenbases of $H_i,H_j$ to set
\[
 B_{i|j}=\sum f(x,y)|x|^q\mu_{xy},\qquad B_{jk}=B_{j|k}+B_{k|j},
 \qquad B=\sum_i w_i B_{jk},\qquad e=\sum_iw_i(2-d_{ii}).
\]
In particular $B\in[0,2]$, $e\ge0$. With $M_{i\sigma}=(H_i)_\sigma$ we have
\begin{equation}\label{eq:U5.2}
 \sum_\sigma J(M_{j\sigma},M_{k\sigma})=(2^\theta-1)B_{jk},\qquad
 m(M_{j\sigma},M_{k\sigma})\le C B
\end{equation}
by the definition and lower bound in \eqref{eq:U2.3}. The signs run over $+,-$.

\subsection{Signed tests}

For two positive matrices $A_\sigma$ set
\[
 n(A)=(\sum_\sigma\tr A_\sigma^q)^{1/q},\qquad
 {\mathcal F}(Y,A)= n(A)-\tr Y(A_+-A_-)
\]
for unit $Y$. The two positive matrices may have overlapping ranges. If $1\le n=n(A)\le3$, $C_\sigma=A_\sigma/n$ and $V_\sigma=Y_\sigma$, then
\begin{equation}\label{eq:U5.3}
 {\mathcal F}(Y,A)=n\sum_\sigma {\mathcal R}(V_\sigma,C_\sigma)
                   +\sum_\sigma\tr V_{-\sigma}A_\sigma\ge0.
\end{equation}
Set $U=\sum_iw_iY_i$, $\rho=\|U\|_p=1-L$. Use
\[
 \begin{aligned}
 A^i_\sigma&=M_{j\sigma}+M_{k\sigma}+t M_{i,-\sigma},&
 n_i&=n(A^i),& F_i&={\mathcal F}(Y_i,A^i),\\
 A^0_\sigma&=\sum_i M_{i\sigma},&
 n_0&=n(A^0),& G&=\rho n_0-\tr U\sum_iH_i .
 \end{aligned}
\]
Put $F=\sum_i w_i F_i$. The norms are in $[1,3]$ by positive order and the triangle inequality on the direct sum of the sign spaces, since $t<1$ eventually. Positive order implies trace-power order by testing on eigenvectors of the smaller matrix and using Jensen. The losses are nonnegative by \eqref{eq:U5.3} and homogeneity. Summing the pairings gives
\begin{equation}\label{eq:U5.4}
 D+t e=2+t-\sum_i w_i n_i+F,\qquad
 (1-L)n_0=1+e-D+G.
\end{equation}
Indeed $\tr Y_i(H_j+H_k-tH_i)=2-d_{ij}-d_{ik}+t(1-(2-d_{ii}))$ and $\sum_{i,j}w_i(1-d_{ij})=1+e-D$.

\subsection{A spectral cutoff}

Let $0<\kappa\le1/2$ be fixed later, and put $\Lambda=\kappa/\theta\ge2$ and $\zeta=e^{-\Lambda/2}$. Constants through the choice of $\kappa$ are independent of it unless specified. In the sums involving $f$, discard ratios $u=\min(|x|,|y|)/\max(|x|,|y|)<e^{-\Lambda}$ at cost $O(\zeta)$ per bounded trace-power mass, by \eqref{eq:U2.3} and $(1+\Lambda)e^{-\Lambda}\le C\zeta$. On the retained pairs with $f>0$,
\begin{equation}\label{eq:U5.5}
 f(x,y)|x|^d\le C\Lambda |y|^d\qquad(d=1-\theta,1,q),\qquad
 (|y|/|x|)^\theta=1+O(\kappa).
\end{equation}
If $|x|\ge|y|$ use $u^{1-d}\le e^\kappa$, and otherwise use $f\le1$. In particular for bounded trace $q$-powers,
\begin{equation}\label{eq:U5.6}
 J(P,Q)\le C\theta\big(\Lambda m(P,Q)+\zeta\big),
\end{equation}
by applying \eqref{eq:U5.5} with $d=q$ on pairs with the larger eigenvalue first. We will apply \eqref{eq:U5.6} to individual pairs before applying \eqref{eq:U4.1}.

\subsection{Relative control of the powers}

We use the positive order preservation of $x^d$ for $0<d<1$ proved at the end of \sct{U2}.

For $0\le K\le A$ with bounded trace $q$-powers we have
\begin{equation}\label{eq:U5.7}
 |A^\theta-K^\theta|_K^2
 \le C\theta\Lambda\,\tr K(A^\theta-K^\theta)+C\zeta.
\end{equation}
To see this, for an eigenvalue $k>0$ of $K$ compare an eigenvalue $u>0$ of $A$ by $x=u/k$. Set
$h_\theta(x)=x^\theta-1-\theta(1-1/x)\ge0$,
using $\log x\ge1-1/x$. For $x=e^{-z}\le1$,
$h_\theta(x)\ge\theta(e^z-1-z)\ge\theta z^2/2$, and the square $(x^\theta-1)^2$ is at most $\theta^2 z^2$. For $x=e^z$ and $0\le z\le\Lambda$, the square is at most $C\theta^2 z^2$, whereas
\[
 h_\theta(x)\ge\theta(z-1+e^{-z})\ge c\theta z^2/(1+z).
\]
The last inequality follows by integrating $1-e^{-u}\ge u/(1+u)$ on $[0,z]$. For $x>e^\Lambda$, the square is at most $x^{2\theta}\le \zeta x^q$ since $q-2\theta=1-\theta\ge1/2$. We obtain
\[
 (x^\theta-1)^2\le C\theta\Lambda h_\theta(x)+\zeta x^q .
\]
Multiply by $k^q$ and sum against squared overlaps. For a unit eigenvector $w$ at $k>0$, $k\langle w,A^{-1}w\rangle\le1$ by applying inverse order to $A+\delta I\ge K+\delta I$ and letting $\delta\downarrow0$. The kernel of $A$ has zero overlap. Thus the conditional average of $1-1/x$ is nonnegative, so the sum of $k^q h_\theta(x)$ is bounded above by $\tr K(A^\theta-K^\theta)$. This proves \eqref{eq:U5.7}.

For a positive sum $A=\sum_b K_b$, the exact identity
\begin{equation}\label{eq:U5.8}
 \tr A^q-\sum_b\tr K_b^q
       =\sum_b\tr K_b(A^\theta-K_b^\theta)\ge0
\end{equation}
has nonnegative individual terms by order preservation of the power $\theta$. In particular the trace term in \eqref{eq:U5.7} is bounded by this excess whenever $K$ is a summand.

Define $\nu_i=n_i^q-2-t^q$ and $\nu_0=n_0^q-3$, both nonnegative by \eqref{eq:U5.8}. For a test with norm $n$ and loss $\mathcal F(Y,A)$ of \eqref{eq:U5.3}, suppose the two parts of a Hermitian $K$ are respective summands of $A_+,A_-$. No normalization of $K$ is needed. If $\nu$ is the total excess \eqref{eq:U5.8} over both signs, then
\begin{equation}\label{eq:U5.9}
 |Y-n^{-\theta}K^\#|_K^2
 \le C\big(\mathcal F(Y,A)+\theta\Lambda\nu+\zeta\big).
\end{equation}
Indeed \eqref{eq:2.1} controls $|V_\sigma-C_\sigma^\theta|_{C_\sigma}^2$ by twice the corresponding remainder in \eqref{eq:U5.3}. The scalar inequality $z^2\le2z+2^{2-p}z^p$ for $z\ge0$, split at $2$, gives
\[
 |V_{-\sigma}|_{C_\sigma}^2\le 2\tr V_{-\sigma} C_\sigma
            +2^{2-p}\tr V_{-\sigma}^p
\]
by summing in the two eigenbases with $z=v'/c^\theta$ at positive eigenvalues $c$ of $C_\sigma$ and eigenvalues $v'$ of $V_{-\sigma}$. Transfer both bounds using $K_\sigma^{1-\theta}\le3^{1-\theta} C_\sigma^{1-\theta}$. On the right support of $K_\sigma$, up to sign the remaining difference in the triangle inequality is $n^{-\theta}(A_\sigma^\theta-K_\sigma^\theta)$. Apply \eqref{eq:U5.7}--\eqref{eq:U5.8}, sum the two signs and use $2^{2-p}\le C\zeta$. Keeping the factor $n^{-\theta}$ in the reference matrix makes this estimate exact up to the stated errors even when the summands are orthogonal.

\section{Recovery of the overlap and comparison of the tests}\label{sec:U6}

We measure the errors in the observed contacts and the full sum by $T$ and $T_0$. Introduce
\[
 \begin{aligned}
 T&=\theta^{-1}\sum_{i\ne j}|Y_i-n_i^{-\theta}H_j^\#|_{H_j}^2,&
 T_0&=\sum_i|U-\rho n_0^{-\theta}H_i^\#|_{H_i}^2,\\
 W&=G+F/t,& Z&=\zeta/\theta .
 \end{aligned}
\]
Here $T$ denotes a scalar sum. We keep the two-argument notation $T(H:K)$ for the tail mass of \sct{U2}. By \eqref{eq:U5.9}, $w_i\ge1/4$ and $t\asymp\theta$,
\begin{equation}\label{eq:U6.1}
 T\le C(F/t+\kappa\textstyle\sum_i\nu_i/\theta+Z),\qquad
 T_0\le C(G+\kappa\nu_0+\zeta).
\end{equation}
For the second inequality apply \eqref{eq:U5.9} to $U/\rho$ and multiply by $\rho^2$, with the case $\rho=0$ immediate.

\subsection{Control by the losses}

Subtract the two observed components of $U$ at $H_i$ to get
\[
 |Y_i-\gamma_iH_i^\#|_{H_i}^2\le C(T_0+\theta T),\qquad
 \gamma_i=\frac{\rho n_0^{-\theta}-\sum_{j\ne i}w_j n_j^{-\theta}}{w_i}.
\]
Since $1\le n_j,n_0\le3$, we have $\gamma_i=\alpha_i+O(\theta)\le-1/2$. For eigenvalues $x,y$ of $H_i,H_j$ of like sign,
$|n_i^{-\theta}y^\#-\gamma_i x^\#|\ge |x|^\theta/2$. Insert $Y_i$ in the corresponding operator difference. Sum squared entries between these bases with weight $f|x|^{1-\theta}$ on the retained pairs of \eqref{eq:U5.5}. The term at $H_i$ uses $f\le1$ and the term at $H_j$ uses \eqref{eq:U5.5}, so
\[
 B\le C(T_0+\kappa T+\zeta).
\]
For the opposite signs of two contacts $H_j,H_k$ use the difference $n_i^{-\theta}(H_j^\#-H_k^\#)$ with $Y_i$ inserted. Multiply squared entries by the smaller magnitude to power $1-\theta$. The resulting kernel dominates a constant times the smaller magnitude to power $q$. Thus
\begin{equation}\label{eq:U6.2}
 m(M_{j\sigma},M_{k,-\sigma})\le C\theta T .
\end{equation}

Apply \eqref{eq:U2.1} first to the two unscaled summands in $A^i_\sigma$. For the next addition apply \eqref{eq:U4.1} with $P=tM_{i,-\sigma}$ and $U,V$ the two unscaled summands. By \eqref{eq:U5.2}, \eqref{eq:U5.6}, \eqref{eq:U6.2} and $t\le1$, we obtain, for every $R\ge2$,
\begin{equation}\label{eq:U6.3}
 \begin{aligned}
 0\le \nu_i&\le (2^\theta-1)B_{jk}
        +C\theta\big(R\kappa T+R^{-q}B+R\zeta\big),\\
 0\le \nu_0&\le C\theta B .
 \end{aligned}
\end{equation}
In the second line apply \eqref{eq:U4.1} at $R=2$ and use \eqref{eq:U5.2} for every pair. In particular there is no factor $\Lambda$ on $R^{-q}B$ in the first line. This is the reason for using the trace-power estimate directly.

First take $R=2$ in \eqref{eq:U6.3}. By \eqref{eq:U6.1} and the bound for $B$ we have
\[
 T\le C(F/t+\kappa B+\kappa^2 T+Z),\qquad
 B\le C(G+\kappa\theta B+\kappa T+Z).
\]
Sum these and take $\kappa$ below an absolute positive threshold to absorb both multiples of $B+T$. It follows, also using \eqref{eq:U6.1} and \eqref{eq:U6.3}, that for an absolute $C_1\ge1$ independent of any later choice of $R$,
\begin{equation}\label{eq:U6.4}
 B+T+T_0+\sum_i\nu_i/\theta+\nu_0/\theta\le C_1(W+Z).
\end{equation}

\subsection{Orthogonal compression}

Fix $i$, write $V_\sigma=(Y_i)_\sigma$, let $\Pi_\sigma$ project onto its support, and abbreviate $M_\sigma=M_{i\sigma}$, $A_\sigma=A^i_\sigma$, $n=n_i$. The supports of $V_+,V_-$ are orthogonal. In \eqref{eq:U5.3}, diagonalize $V_{-\sigma}$ in a basis adapted to $\Pi_\sigma$ and take scalar Young remainders against the eigenbasis of $A_{-\sigma}/n$. On the rows of $\Pi_\sigma$, $V_{-\sigma}$ is zero. These rows alone contribute $n^{-\theta}\tr \Pi_\sigma A_{-\sigma}^q/q$ to $n\mathcal R(V_{-\sigma},A_{-\sigma}/n)$. All other rows are nonnegative. By Jensen on the eigenvectors of the compression, then trace-power order,
\[
 \tr \Pi_\sigma A_{-\sigma}^q
 \ge \tr (\Pi_\sigma A_{-\sigma}\Pi_\sigma)^q
 \ge t^q\tr (\Pi_\sigma M_\sigma\Pi_\sigma)^q .
\]
This uses $A_{-\sigma}\ge tM_\sigma$. The separate pairing $\tr V_\sigma A_{-\sigma}$ in \eqref{eq:U5.3} contributes at least $t\tr V_\sigma M_\sigma$. Summing both estimates over the signs gives
\begin{equation}\label{eq:U6.5}
 \frac{F_i}{t}\ge \frac{(t/n)^\theta}{q}
   \sum_\sigma \tr (\Pi_\sigma M_\sigma\Pi_\sigma)^q
             +\sum_\sigma\tr V_\sigma M_\sigma .
\end{equation}
The coefficient is $1+O(\beta)$ by \eqref{eq:U5.1}. To handle a noncommuting compression, the nonzero spectra of $\Pi M\Pi$ and $M^{1/2}\Pi M^{1/2}$ agree. In a unit eigenbasis $u$ of $M$ write $c_u=\langle u,\Pi u\rangle$. Jensen gives
\begin{equation}\label{eq:U6.6}
 \tr (\Pi M\Pi)^q
 \ge\sum_u x_u^q c_u^q
 \ge (1-C\kappa)\tr M^q\Pi-\zeta\tr M^q,
\end{equation}
since $c_u^\theta\ge e^{-\kappa}$ for $c_u\ge e^{-\Lambda}$, and the discarded contribution to the linear sum is at most $e^{-\Lambda}\tr M^q$.

Fix an observed contact $H_j$ and one sign. In the eigenbases of $M=M_\sigma$ and $K=M_{j\sigma}$ denote the corresponding part of $B_{i|j}$ by $b_0$. Each of $\tr M^q\Pi_\sigma$ and $\tr M V_\sigma$ dominates
\begin{equation}\label{eq:U6.7}
 (1-C\kappa)b_0-C\sqrt{b_0\kappa T}-C\zeta .
\end{equation}
For the first trace sum the squared entries of $\Pi_\sigma$ with row weight $x^q$, where $x$ is the eigenvalue of $M$. Restrict to positive $x,y$ retained in \eqref{eq:U5.5} and multiply by $f\le1$. In this weighted Euclidean norm the identity has squared norm between $b_0-C\zeta$ and $b_0$. By \eqref{eq:U5.5} the squared distance to it is at most
\[
 C\Lambda\|(I-\Pi_\sigma)K^{q/2}\|_2^2\le C\Lambda\theta T .
\]
Indeed for an eigenvalue $z$ of $\sigma Y_i$, put $d=n_i^{-\theta}$. Then $y^q1_{\{z\le0\}}\le d^{-2} y^{1-\theta}(z-dy^\theta)^2$. Sum in the bases of $Y_i,K$. The inequality $\|u+w\|^2\ge\|u\|^2-2\|u\|\|w\|$ proves the assertion.

For the other trace use squared entries of $V_\sigma^{1/2}$ with row weight $x$, making the same restriction. Compare to $d^{1/2}K^{\theta/2}$. Its weighted squared norm is the retained sum of $f d x y^\theta\mu_{xy}$ and hence differs from $b_0$ by at most $C\kappa b_0+C\zeta$ by \eqref{eq:U5.5}, since $\theta\le\kappa$. It is at most $(1+C\kappa)b_0$. The squared distance is at most
\[
 C\Lambda\|(V_\sigma^{1/2}-d^{1/2}K^{\theta/2})K^{1/2}\|_2^2
       \le C\Lambda\theta T
\]
by $y(\sqrt{z_+}-d^{1/2}y^{\theta/2})^2\le d^{-1}y^{1-\theta}(z-dy^\theta)^2$. This proves \eqref{eq:U6.7} including zero overlap.

Use \eqref{eq:U6.6}--\eqref{eq:U6.7} in \eqref{eq:U6.5}, whose first coefficient is $1+O(\beta)$. Both terms supply one copy of $B_{i|j}$ up to the displayed errors. Average this lower bound with the one using $k$ instead of $j$, then sum with weights $w_i$. Every $B_{i|j}$ appears once with weight $w_i$ in place of its weight $w_k$ in $B$. For any fixed $\varepsilon>0$ the ratios lie in $[1-\varepsilon/4,1+\varepsilon/4]$ by \eqref{eq:U1.2} when $\xi$ is small enough. Cauchy--Schwarz bounds the sum of the square-root errors by $C\sqrt{B\kappa T}\le\varepsilon B/4+C_\varepsilon\kappa T$. Thus for sufficiently small $\kappa,\xi$ and sufficiently large $p$,
\begin{equation}\label{eq:U6.8}
 F/t\ge(1-\varepsilon)B-C_\varepsilon(\kappa T+\zeta).
\end{equation}

\subsection{Exact cancellation of the scalar terms}

Since $2+t-n_*=t(S-1)$, \eqref{eq:U5.4} gives the identity
\begin{equation}\label{eq:U6.9}
 \mathcal D:=(1+1/t)D-S L=
 W-\sum_i w_i(n_i-n_*)/t-\rho(n_0-S).
\end{equation}
Use the concave tangent for the $1/q$ power in \eqref{eq:U6.3}. The coefficient of $B_{jk}$ after division by $t$ is
$(2+t^q)^{1/q-1}(2^\theta-1)/(qt)=1+O(\beta)$ by \eqref{eq:U5.1}. Consequently
\[
 \mathcal D\ge W-(1+C\beta+C/R)B-C R(\kappa T+\zeta).
\]
With $C_1$ enlarged in advance to dominate the absolute constant $C_2$ below, fix $\varepsilon>0$ so small that $4\varepsilon C_1\le1/4$ and $\varepsilon<1/4$. Retain $\varepsilon F/t$ and apply \eqref{eq:U6.8} to the fraction $1-\varepsilon$. Fix $R$ with $C/R\le\varepsilon$, then require $C\beta\le\varepsilon$. This gives
\[
 \mathcal D\ge G+\varepsilon F/t-4\varepsilon B-C_{\varepsilon,R}(\kappa T+\zeta).
\]
To absorb the $B$ term while retaining the small positive coefficient of $F/t$, use the more precise estimate
\[
 B\le C_2(G+\kappa T+Z)
\]
obtained above \eqref{eq:U6.4} by absorbing just $C\kappa\theta B$. Thus $4\varepsilon B\le G/4+C(\kappa T+Z)$. Now take $\kappa$ sufficiently small that all previous restrictions hold and the total remaining coefficient of $\kappa T$ times $\kappa C_1$ is at most $\varepsilon/2$. Apply \eqref{eq:U6.4}. Finally fix the threshold on $\xi$ required for \eqref{eq:U6.8} and increase the lower bound on $p$. As $Z=\theta^{-1}\exp(-\kappa/(2\theta))$, there are absolute positive constants $c_0,c,C$ such that
\begin{equation}\label{eq:U6.10}
 \boxed{\mathcal D\ge c_0(G+F/t)-C e^{-cp}.}
\end{equation}
All bounds in \eqref{eq:U6.10} hold throughout a single fixed neighborhood $\xi\le\xi_0$ for all sizes.

\section{From dual losses to the common bases}\label{sec:U7}

Throughout the neighborhood of \eqref{eq:U6.10}, $D\asymp1/p$ by \eqref{eq:U1.2} and the definition of $\xi$. Thus $W\le C\mathcal E$ by \eqref{eq:U6.10}, with the rate in \eqref{eq:U1.3} chosen small enough that $Z\le C\mathcal E$. By \eqref{eq:U6.4},
\[
 B+T+T_0\le C\mathcal E,\qquad
 |n_i-n_*|+|n_0-S|+\nu_i+\nu_0\le C\theta\mathcal E.
\]
Use \eqref{eq:U5.2} and \eqref{eq:U6.2} for the four signs to obtain $m(|H_i|,|H_j|)\le C\mathcal E$. In $T,T_0$ we can replace $n_i^{-\theta},n_0^{-\theta}$ by $v^{-1},3^{-r}$ respectively. Indeed $n_*^{-\theta}=v^{-1}$ and $S^{-\theta}=3^{-r}$, and the change in each scalar is $O(\theta^2\mathcal E)$ by the mean value theorem. Also $|H_i^\#|_{H_i}=1$ and $\mathcal E$ stays bounded.

For the missing contact apply \eqref{eq:U5.9} to the summand $K=-tH_i$ in $A^i$. Then $K^\#=-t^\theta H_i^\#$ and the squared seminorm has the factor $t^{1-\theta}$. Since $F_i\le4F\le Ct\mathcal E$ and $t^{\theta-1}\le C/\theta$, we obtain the last estimate in \eqref{eq:U1.3}, including the scalar replacement. For Hermitian $V$, Cauchy--Schwarz gives $|\tr V H_i|\le |V|_{H_i}$ by $\tr |H_i|^q=1$. Evaluate $U$ on $H_i$ both directly and by summing the observed and missing pairings. This gives
\[
 \rho\,3^{-r}=\frac{1-(1+t^\theta)w_i}{v}+O(\sqrt{\mathcal E})
\]
for each $i$. Subtract these equations and use $\sum w_i=1$ to get $w_i=1/3+O(\sqrt{\mathcal E})$. Substitution gives $\rho=(2-t^\theta)/(Sv)+O(\sqrt{\mathcal E})$. Finally $d_{ij}=1-v^{-1}+O(\sqrt{\theta\mathcal E})$ for $i\ne j$. Using $1-v^{-1}=O(\theta)$ in $D_{ij}=w_i d_{ik}+w_j d_{jk}$ proves the remaining part of \eqref{eq:U1.3}.

There is also a converse criterion for the four tests. For every normalized triple with positive weights and $L>0$, the algebra of \eqref{eq:U5.4} and \eqref{eq:U6.9} holds without any smallness condition. By \eqref{eq:U5.8}, $n_i\ge n_*$ and $n_0\ge S$. Consequently
\[
 S(P_*D/L-1)\le W/L.
\]
Along sequences with $p\to\infty$ we therefore have
\[
 L/D\sim p/(3a)\quad\Longleftrightarrow\quad W=o(L).
\]
Indeed the forward implication follows from $W\le C\mathcal E=o(1)$ and $L\to2/3$. For the reverse implication the displayed inequality gives $P_*D/L\le1+o(1)$ and \eqref{eq:U3.2} together with \eqref{eq:U5.1} gives $\liminf P_*D/L\ge1$ (if $L\le D$ use $P_*\to\infty$). In the neighborhood of \eqref{eq:U6.10} the sharper two-sided estimate is $c_0 W-Ce^{-cp}\le S(P_*D-L)\le W$.

\subsection{Orthogonalization with unequal masses}

To prove \eqref{eq:M} we first orthogonalize on each of the original spaces. The estimate on retained vectors in \eqref{eq:U7.1} is the scalar-block bound of Lee and Lami \cite[Proposition 2, equations (19)--(20)]{leelami}. We give a proof by transport along a path of Gram matrices, including the cost of fitting the vectors in the available dimension. Given finitely many unit vectors $v_b$ in dimension $d$ with weights $a_b>0$, set
\[
  I_v=\sum_{b\ne c}\min(a_b,a_c)|\langle v_b,v_c\rangle|^2 .
\]
There are a subset $J$ and orthonormal vectors $e_b$, $b\in J$, in the same space with
\begin{equation}\label{eq:U7.1}
 \sum_{b\notin J}a_b+\sum_{b\in J}a_b\|v_b-e_b\|^2\le 3 I_v .
\end{equation}
If there are $m>d$ vectors, the sum of the $m-d$ smallest $a_b$ is at most $I_v$. Indeed at level $s$ take the Gram matrix $G_s'$ of the unit vectors with $a_b>s$, and let $n_s$ be their number. Then
\[
 \sum_{b\ne c:\,a_b,a_c>s}|\langle v_b,v_c\rangle|^2
 =\|G_s'-I_{n_s}\|_2^2\ge(n_s-d)_+ .
\]
Integration in $s>0$ proves the assertion. Discard these $m-d$ indices if necessary.

On the retained set let $V$ have columns $\sqrt{a_b}v_b$, $G=V^*V$, $A=\diag (a_b)$ and $E=G-A$. For $0\le s<1$ put
\[
 G_s=(1-s)^2 A+(2s-s^2)G,\qquad
 \mathcal L_B(Z)=BZ+ZB,\qquad S_s=\mathcal L_{G_s}^{-1}(\dot G_s).
\]
Here $G_s>0$, $S_s$ is Hermitian and the operator $\mathcal L_B$ acts on the real Hilbert space of Hermitian matrices. Solve $\dot Z_s=Z_s S_s$ starting at $Z_0=A^{1/2}$ on every compact subinterval of $[0,1)$. Uniqueness in the linear equation for $Z_s^*Z_s$ gives $Z_s^*Z_s=G_s$. Since $\mathcal L_{G_s}\ge(1-s)^2\mathcal L_A$ by the trace quadratic form and $\dot G_s=2(1-s)E$, inverse order gives
\[
 \|\dot Z_s\|_2^2
 =\tfrac12\langle\dot G_s,\mathcal L_{G_s}^{-1}\dot G_s\rangle_{\mathrm{tr}}
 \le2\langle E,\mathcal L_A^{-1} E\rangle_{\mathrm{tr}}
 =2\sum_{b\ne c}\frac{a_ba_c}{a_b+a_c}|\langle v_b,v_c\rangle|^2
 \le2 I_v .
\]
Thus $Z_1$ exists by the uniform speed bound, $Z_1^*Z_1=G$ and $\|Z_1-A^{1/2}\|_2^2\le2I_v$. The map $Z_1x\mapsto Vx$ is an isometry on its range by Gram equality. Extend it to an isometry $U$ on the retained index space since its dimension is at most $d$. Taking $e_b$ to be the columns of $U$ gives retained cost $\|V-UA^{1/2}\|_2^2=\|Z_1-A^{1/2}\|_2^2$. Adding the discarded mass costs at most $I_v$. The empty set is immediate. This proves \eqref{eq:U7.1}.

\subsection{From the four tests to a common singular vector representation}

Here are two estimates for positive matrices. If $V,C\ge0$, then
\begin{equation}\label{eq:U7.2}
 \|V^{p/2}-C^{q/2}\|_2^2\le p\,\mathcal R(V,C).
\end{equation}
For $u,v\ge0$, the tangent at $1$ to $s^{2/p}$ gives
$u^{1/p}v^{1-1/p}\le(1-2/p)v+(2/p)\sqrt{uv}$, first for $v>0$ and then by continuity. Apply this with $u=x^p,v=y^q$ and sum in the two spectral bases.

For $A=\sum_b K_b$, $K_b\ge0$, let $\nu=\tr A^q-\sum_b\tr K_b^q$. Then
\begin{equation}\label{eq:U7.3}
 \left\|A^{q/2}-\Big(\sum_b K_b^q\Big)^{1/2}\right\|_2^2\le2\nu.
\end{equation}
Use the two block rows $V=[A^{\theta/2}K_b^{1/2}]_b$ and $W=[K_b^{q/2}]_b$. The cross term $\Re\tr VW^*$ is at least $\sum_b\tr K_b^q$ since $A^{\theta/2}\ge K_b^{\theta/2}$. Hence $\|V-W\|_2^2\le\nu$. For any two rectangular matrices $V,W$,
\begin{equation}\label{eq:U7.4}
 \|(VV^*)^{1/2}-(WW^*)^{1/2}\|_2^2\le 2\|V-W\|_2^2.
\end{equation}
Indeed apply the scalar inequality $(|x|-|y|)^2\le (x-y)^2$ in the two eigenbases of the unscaled Hermitian dilations, and keep the upper left block. This proves \eqref{eq:U7.3}.

Take $H_i=\mathcal D_q(J_i)$ and use $Y_i$ in rectangular form in this subsection, writing $\widehat Y_i=\mathcal D_p(Y_i)$. List the positive singular values of $J_i$ as $s_b$ with left and right singular vectors $u_b,v_b$, using disjoint index sets $I_i$ and $a_b=s_b^q$. Their sum of weights is one on each $I_i$. By \eqref{eq:U1.3} the two quantities $I_u,I_v$ of \eqref{eq:U7.1} have sum $O(\mathcal E)$. Indeed $|H_i|=2^{-1/q}\diag (|J_i^*|,|J_i|)$, so $m$ counts one half the sum of the two minimum-weight overlaps for each pair of distinct contacts, and within-contact overlaps vanish. Apply \eqref{eq:U7.1} to both systems and retain the intersection $J$ of their index sets. Write $u_b',v_b'$ for the resulting orthonormal systems. Thus
\[
 \sum_{b\notin J}a_b+
 \sum_{b\in J}a_b(\|u_b-u_b'\|^2+\|v_b-v_b'\|^2)\le C\mathcal E .
\]
Set $R_i'=\sum_{b\in I_i\cap J}\sqrt{a_b}\,u_b'(v_b')^*$. Replacing first the left, then the right system in the retained sum shows $\|\Phi_q(J_i)-R_i'\|_2^2\le C\mathcal E$, by orthogonality on the unchanged side at each step. The omitted part has squared norm $\sum_{I_i\setminus J}a_b$. After decreasing the neighborhood and increasing the lower bound on $p$, $\mathcal E$ is small by \eqref{eq:U5.1} and the definition of $\xi$. Hence $\|R_i'\|_2^2=1-O(\mathcal E)$ and we can normalize to $R_i$.

For a fixed test $i$ and sign $\sigma=\pm1$, let $A_\sigma=A^i_\sigma$ from \sct{U5}. By \eqref{eq:U5.3}, \eqref{eq:U6.4}, \eqref{eq:U6.10} and $w_i\ge1/4$,
\[
 p F_i\le C\mathcal E,\qquad \nu_i\le C\theta\mathcal E,\qquad
 |n_i-n_*|\le C\theta\mathcal E .
\]
Equations \eqref{eq:U7.2}--\eqref{eq:U7.3} and the three summands $K$ of $A_\sigma$ give
\begin{equation}\label{eq:U7.5}
 \left\|(\widehat Y_i)_\sigma^{p/2}
      -n_i^{-q/2}\Big(\sum_{K}K^q\Big)^{1/2}\right\|_2^2
 \le C\mathcal E .
\end{equation}
To evaluate the square root, write $c_b=1$ off $I_i$ and $c_b=t$ on $I_i$. Write $\tau_b=\sigma$ off $I_i$ and $\tau_b=-\sigma$ on $I_i$. Form columns
\[
   \sqrt{c_b^q a_b/2}\, f_b,\qquad
   f_b=\frac1{\sqrt2}\binom{u_b}{\tau_b v_b}.
\]
Their matrix $V$ satisfies $VV^*=\sum_K K^q$ by the eigenvectors of the dilation. Replacing the singular vectors by the primed ones and setting omitted columns to zero costs $O(\mathcal E)$ in squared Hilbert--Schmidt norm. The retained $f_b'$ are orthonormal. By \eqref{eq:U7.4} the square root in \eqref{eq:U7.5} can therefore be replaced by $\sum_{b\in J}\sqrt{c_b^q a_b/2}\, f_b'(f_b')^*$ at the same order of squared cost.

This completes the proof of \Thm{tests}.

\section{The dimension threshold for common diagonal forms}\label{sec:U8}

A mass that is exponentially small after taking a $p$th power can correspond to a singular value bounded away from zero. The following result determines when the unobserved parts of the three inputs still permit a common diagonal approximation.

\begin{thm}[Exact size threshold]\label{th:dimension}
Suppose $m=\min(N,M)\ge3$ and the triple is normalized. Write $\Delta_{\mathrm{diag}}(X)$ for the infimum of $\max_i\|X_i-U D_i V^*\|_{\mathrm{op}}$ over common unitaries and arbitrary complex rectangular diagonals $D_i$. In the neighborhood of \Thm{tests},
\begin{equation}\label{eq:U8.1}
 \Delta_{\mathrm{diag}}(X)^2\le C\mathcal E
 \qquad\text{if }m=3\quad\text{or}\quad (N,M)=(4,4).
\end{equation}
In these sizes we can choose approximants with sum of squared Hilbert--Schmidt errors at most $C\mathcal E$. For $m=3$ we can take the normalized cyclic triple itself up to common changes of bases. In particular every first-order extremizing sequence $L/D\sim p/(3\log 2)$ in these sizes admits simultaneous approximation in operator norm. In \emph{every other size} with $m\ge3$ there are normalized triples with $C_p-L/D=O(e^{-cp})$ and $\liminf\Delta_{\mathrm{diag}}(X)>0$, uniformly even when the sizes vary in this complementary class. The obstruction starts at $5\times4$ and its adjoint.
\end{thm}

\Thm{tests} is applied for $\xi$ small enough and $p$ large enough, with its exponential rate reduced when necessary. In particular $w_i\ge1/4$ and $t\sim(\log 2)/p$ by \eqref{eq:U1.2},\eqref{eq:U5.1}. For $Y_i=X_i/w_i$ and rectangular unit $q$ contacts $J_j$ write
\[
 J_j=\sum_{b\in I_j}s_b u_b v_b^*,\qquad a_b=s_b^q,\qquad
 J_j^\#=\sum_{b\in I_j}s_b^\theta u_bv_b^* .
\]
Use disjoint index sets for positive singular values with multiplicity. Set $c_{ij}=1/v$ for $i\ne j$ and $c_{ii}=-t^\theta/v$. Equations \eqref{eq:U1.3} imply
\begin{equation}\label{eq:U8.2}
 \begin{aligned}
 \sum_{b\ne b'}\min(a_b,a_{b'})
  (|\langle u_b,u_{b'}\rangle|^2+|\langle v_b,v_{b'}\rangle|^2)
      &\le C\mathcal E,\\
 \sum_{b\in I_j}s_b^{1-\theta}
 \left(\|(Y_i-c_{ij}J_j^\#)v_b\|^2+
       \|(Y_i-c_{ij}J_j^\#)^*u_b\|^2\right)&\le C\mathcal E .
 \end{aligned}
\end{equation}
Indeed, within each contact there are no cross overlaps. The absolute value of the dilation is $2^{-1/q}\diag (|J_j^*|,|J_j|)$, so the two overlap sums between distinct contacts occur with factor $1/2$ in $m(|H_i|,|H_j|)$. Also $H_j^\#$ is the $p$ dilation of $J_j^\#$ and the two squared seminorm terms occur with factor $2^{-2/p-(1-\theta)/q}=1/2$. This gives \eqref{eq:U8.2} by dropping the extra factor $p$ in the observed estimate.

\noindent\textbf{A quantitative block decomposition.} Retain any set $B$ of those indices with $a_b\ge\tau$, $0<\tau\le1$. If $\mathcal E/\tau$ is sufficiently small, there are orthonormal systems $u_b',v_b'$ in the original spaces such that with $P,Q$ the respective projections onto their spans,
\begin{equation}\label{eq:U8.3}
 \sum_i\left\|Y_i-\sum_{b\in B} c_{i,j(b)}s_b^\theta u_b'(v_b')^*
                 -(I-P)Y_i(I-Q)\right\|_2^2\le C\mathcal E/\tau .
\end{equation}
Here $j(b)$ denotes the index of the contact containing $b$. To prove it, the two unweighted Gram matrices on $B$ differ from the identity by squared Hilbert--Schmidt norm at most $C\mathcal E/\tau$ by \eqref{eq:U8.2}, hence are invertible. For the matrix of columns on either side take its polar isometry. The total squared column change is $\|\sqrt G-I\|_2^2\le\|G-I\|_2^2$ for the Gram matrix $G$, by the scalar inequality on its eigenvalues. The second line of \eqref{eq:U8.2} controls, with total squared error $C\mathcal E/\tau$, the actions $Y_i v_b\simeq c_{i,j(b)}s_b^\theta u_b$ and $Y_i^*u_b\simeq c_{i,j(b)}s_b^\theta v_b$, since $s_b^{1-\theta}\ge a_b$. Replacing the vectors by their primed versions costs at most this order again by contractivity and $|c_{ij}|\le1$. The first actions control the full error on $Q$ and the second actions control its remaining block $P Y_i(I-Q)$. These blocks are Hilbert--Schmidt orthogonal, proving \eqref{eq:U8.3}.

For $m=3$ or $4$ take one largest singular value of each contact, so $\tau=1/4$ works by $\sum_{I_j}a_b=1$. The residual block is zero when $m=3$ and is a single scalar when $N=M=4$. Thus \eqref{eq:U8.3} gives simultaneous diagonals after completion of the bases and multiplication by the weights. If $\mathcal E$ exceeds the fixed smallness threshold, use $\sum\|X_i\|_2^2\le4$ and the same bound on any normalized cyclic approximant, enlarging the absolute constant. For first-order extremizing sequences $\mathcal E\to0$ by the asymptotic for $t$. This proves \eqref{eq:U8.1}.

For $m=3$ the approximants can in fact be the \emph{normalized cyclic triple itself} up to isometries. On the smaller side the three retained vectors form a basis whose Gram matrix differs from the identity by $O(\sqrt{\mathcal E})$ in operator norm. Thus every omitted unit vector has sum of squared overlaps with them at least $1/2$ for small $\mathcal E$, by the same eigenvalue bound on the frame operator. Each minimum weight in these three terms is at least $a_b/3$ for an omitted vector $b$. The first line of \eqref{eq:U8.2} bounds the total omitted mass by $C\mathcal E$. Hence each retained $s_b^q=1-O(\mathcal E)$ and $s_b^\theta=1-O(\mathcal E/p)$. By \eqref{eq:U1.3} one may replace $w_i$ by $1/3$ at squared cost $O(\mathcal E)$. Formula \eqref{eq:U8.3} now gives the three diagonals with entries $1/(3v)$ except for $-t^\theta/(3v)$ in position $i$, with the same squared error order.

\noindent\textbf{Sharpness in the other sizes.} Take the three diagonal matrices $A_i$ of order three from \sct{U1}, each having diagonal entry $-t^\theta$ at position $i$ and $1$ elsewhere, and append as a direct sum the respective $2\times1$ columns
\[
 B_1=\tfrac14(1,0)^\top,\qquad
 B_2=\tfrac1{4\sqrt2}(1,1)^\top,\qquad B_3=0 .
\]
Each extra singular value in the seven norms is at most $1/2$ while the original norm is at least one. Concavity changes each norm by $O(2^{-p}/p)$. Before appending, the single norm is $v$ and the total norm is $3^{1/p}(2-t^\theta)$. Replacing the pair norm by $2$ changes it by $O(2^{-p}/p)$ and yields exactly $P_*$ for the ratio, since $2+t^q=v(2+(2-S)t)$. The resulting pair-deficit sum is $6(v-1)\asymp1/p$. Thus the appended ratio differs from $P_*$ by $O(p\,2^{-p})$.

For clarity, $C_p\le P_*+Ce^{-cp}$ here follows just from \eqref{eq:U3.2} and \eqref{eq:R}. The first gives the uniform leading upper bound, so every ratio at least $P_*$ satisfies $\xi=o(1)$ as $p\to\infty$. Then $D\asymp1/p$ by \eqref{eq:U1.2}, and \eqref{eq:R} gives $S(P_*D-L)\ge-Ce^{-cp}$. Divide and reduce the exponential rate. Lower ratios are already bounded, so the claimed exponentially small gap follows without any assertion of exact scalar sharpness.

Let $s_p$ be the sum of the three appended single norms, tending to three. After normalization the left products have commutator
\[
 \|[X_1X_1^*,X_2X_2^*]\|_{\mathrm{op}}=\frac1{512s_p^4}.
\]
Indeed the two extra left products are $1/16$ times projections onto lines at angle $\pi/4$, whose commutator norm is $1/2$. Left products of common rectangular diagonals commute. If the approximation error is at most one, the approximants have norms at most two and expansion of each four-factor product bounds the commutator norm by $64$ times the maximum error. This gives a uniform positive lower bound. Padding preserves it, and for adjoints use the right products. Every remaining size contains one of these two rectangles, proving \Thm{dimension}.

\appendix
\section{Scalar comparison and the cyclic quotient}\label{sec:scalar}

\begin{prop}[Unrestricted comparison]\label{prop:scalar}
Use $t,v,S,P_*$ from \eqref{eq:U1.1}. Let $R_{\mathrm{cyc}}$ be $L/D$ on the three real diagonal matrices of order three with entry $-t^\theta$ in position $i$ and $1$ elsewhere. There are absolute $c,C>0$ such that for all sufficiently large $p$,
\begin{equation}\label{eq:S.1}
 0<R_{\mathrm{cyc}}-P_*\le C_p-P_*\le C e^{-cp}.
\end{equation}
\end{prop}
\begin{cor}[Diagonal comparison]\label{cor:diagonal}
Since $P_*<R_{\mathrm{cyc}}\le K_p\le C_p$, for some absolute $c,C>0$ and all sufficiently large real $p$,
\begin{equation}\label{eq:S.2}
 \boxed{0\le C_p-K_p\le C e^{-cp}.}
\end{equation}
This deduction only uses inclusion of classes and the explicit diagonal witness. In particular the same scalar formula approximates the unrestricted and diagonal constants to every algebraic order. One has
\[
 3a C_p=p-\tfrac12\log p+b+O(p^{-1}\log^2p).
\]
For every triple with $L>0$ and all sufficiently large $p$,
\begin{equation}\label{eq:U}
 \frac DL\ge \frac{3a}{p}+\frac{3a}{p^2}\left(\frac{\log p}{2}-b\right)
                    -C p^{-3}\log^2p .
\end{equation}
The cyclic triple attains the two displayed terms to this precision.
\end{cor}

This appendix also computes the improvement obtained by optimizing the actual cyclic quotient. For its maximum $M_p$ on $[1/2,2]$ and $u_*=(1-t^\theta)/2$,
\begin{equation}\label{eq:S.3}
 M_p-P_*\sim R_{\mathrm{cyc}}-P_*\sim \frac{2p}{3a^2}u_*^p .
\end{equation}
Conditional on the diagonal identification $K_p=M_p$ in the literature, \eqref{eq:S.3} also gives the equivalent for $K_p-P_*$. The assertions about $M_p$ itself will be proved directly.

\subsection{The cyclic triple}

Normalize the three matrices of Proposition~\ref{prop:scalar} by dividing by $3v$. Their total loss is $L_*$. Testing each pair at its common positive coordinate gives $D_*$, whereas the actual sum of pair deficits $D_{\mathrm{cyc}}$ satisfies
\[
 0<D_*-D_{\mathrm{cyc}}=\frac2v\big[(1+2u^p)^{1/p}-1\big]\le\frac{4u^p}{pv},
 \qquad u=(1-t^\theta)/2\in(0,1/2)
\]
for large $p$. This follows from the unnormalized pair entries $2,1-t^\theta,1-t^\theta$ and concavity. With $e_*=1-t^\theta/v$, direct substitution gives
\[
 D_*+t e_*=2+t-n_*=t(S-1),\qquad S L_*=S-1-e_*+D_* .
\]
Thus $L_*/D_*=P_*$ and $R_{\mathrm{cyc}}>P_*$. Here $D_*\asymp1/p$ and $L_*\to2/3$ by \eqref{eq:U5.1}, so $D_{\mathrm{cyc}}>0$. If any triple has $L/D\ge P_*$, \eqref{eq:U6.10} applies after normalization and gives
\[
 S D(P_*-L/D)=\mathcal D\ge-Ce^{-cp}.
\]
Divide by $S D\asymp1/p$ and reduce the exponential rate. All smaller ratios already satisfy the bound. Taking the supremum proves \eqref{eq:S.1} without assuming attainment. The inequalities $P_*<R_{\mathrm{cyc}}\le K_p\le C_p$ give \eqref{eq:S.2}.

\subsection{Expansion}

From \eqref{eq:U5.1}, $\log t=\log a-\ell+O(\beta)$, whence
\[
 \begin{aligned}
 t^\theta&=1+r(\log a-\ell)+O(r^2\ell^2),& t^q&=ar+O(r^2\ell),\\
 v&=1+ar+(a+a^2)r^2/2+O(r^3\ell),\\
 D_*&=2ar+(a-a^2)r^2+O(r^3\ell),&
 3L_*&=2-r(\ell+\log3-\log a-a)+O(r^2\ell^2).
 \end{aligned}
\]
Indeed $\log v=r\log(2+t^q)=ar+ar^2/2+O(r^3\ell)$ and $3/S=3^r$. Dividing after factoring $2ar$ out of $D_*$ yields
\[
 3aP_*=\frac{a[3v-(2-t^\theta)3^r]}{2(v-1)}
       =p-\ell/2+b+O(r\ell^2).
\]

The same expansion holds for the coordinate ratio with $t=a\theta$, since the calculation uses only \eqref{eq:U5.1} and the formulas for $L_*,D_*$. The switch to the actual ratio in either cyclic example costs $O(p\,2^{-p})$. Applying \eqref{eq:S.1} to the expansion of $P_*$ gives the asserted expansion of $C_p$. Inverting with $1/(1-z)=1+z+z^2/(1-z)$ at $z=r(\ell/2-b)+O(r^2\ell^2)$ proves \eqref{eq:U} and its sharpness.

\subsection{The two scalar optimizations}

For $1/2\le x\le2$ use the three real diagonal matrices with a single $-x$ in successive positions and $1$ elsewhere. Their individual norm, pair norm, defect ratio and maximal ratio are
\[
 \begin{gathered}
 A(x)=(2+x^p)^{1/p},\qquad B(x)=(2^p+2|1-x|^p)^{1/p},\\
 R(x)=\frac{3A(x)-3^{1/p}(2-x)}{6A(x)-3B(x)},\qquad
 M_p=\max_{1/2\le x\le2}R(x).
 \end{gathered}
\]
Indeed each pair has entries $2,1-x,1-x$ in some order and the full sum is $(2-x)I$. For $p>1$ the pair defect is positive by strict convexity of $\sum_i|z_i|^p$ on real vectors, since the two equal-norm inputs differ. This also proves continuity of the quotient and existence of the maximum. In this calculation $A,B$ without arguments abbreviate $A(x),B(x)$.

Replace the pair norm by its largest coordinate $2$, and write
\[
 R_0(x)=\frac{S A(x)-2+x}{2S(A(x)-1)},\qquad
 \delta(x)=B(x)-2,\qquad x_*=t^\theta .
\]
This $R_0(x)$ is local to this argument. Monotonicity of $A$, $A\le3$ for large $p$ on $[1/2,2]$, and concavity give
\[
 A-1\ge 2^{1/p}-1\ge a/p,\qquad
 0\le\delta(x)\le 4p^{-1}(|1-x|/2)^p .
\]
Thus $2(A-1)-\delta\ge a/p$ eventually and $0<R_0\le Cp$ (the numerator is at least $S-3/2>0$ for large $p$). The next uniform estimate appears in the diagonal analysis~\cite[Section 2]{diagonal}. Subtracting the two ratios gives
\begin{equation}\label{eq:S.4}
 0\le R(x)-R_0(x)
   =R_0(x)\frac{\delta(x)}{2(A(x)-1)-\delta(x)}
   \le Cp\,2^{-p}.
\end{equation}
H{\"o}lder for $(1,1,t)$ and $(1,1,x)$ gives $n_*A(x)\ge2+tx$, with equality precisely at $x=x_*$. In fact \eqref{eq:U1.1} yields the exact identity
\begin{equation}\label{eq:S.5}
 P_*-R_0(x)=\frac{n_*A(x)-2-tx}{2St(A(x)-1)}.
\end{equation}
By \eqref{eq:U5.1}, $1/2<x_*<1$ eventually. Equations \eqref{eq:S.4}--\eqref{eq:S.5} give
\[
 P_*< R(x_*)=R_{\mathrm{cyc}}\le M_p\le P_*+Cp\,2^{-p},\qquad M_p\le K_p\le C_p .
\]
Thus the reported bound $C_p\le M_p$, if used, would give equality of all three suprema and \eqref{eq:S.1} directly. Neither it nor the diagonal theorem will be used in the proof. Notice also that $R_0'(x_*)=0$ whereas $R'(x_*)<0$. Indeed on $(1/2,1)$ the ratio $\delta(x)/[2(A(x)-1)]$ has strictly negative derivative, and $R=R_0/(1-\delta/[2(A-1)])$.

For the finer assertion let $x_p$ be any maximizer of $R$ on $[1/2,2]$. Equations \eqref{eq:S.4}--\eqref{eq:S.5}, $R(x_p)\ge R(x_*)>P_*$, $t=O(1/p)$ and $A\le3$ imply
\[
 0\le n_*A(x_p)-2-tx_p\le C2^{-p}.
\]
The strictly convex expression on the left has value and derivative zero at $x_*$. On $|x-x_*|\le1/p$ its second derivative is bounded below by an absolute positive constant. Indeed
\[
 A''(x)=2(p-1)x^{p-2}(2+x^p)^{1/p-2},
 \qquad x^p\asymp x_*^p=t^q\asymp 1/p
\]
there. Convexity first excludes points outside that interval, since the boundary values cost at least $c/p^2$. Taylor's inequality then gives $|x_p-x_*|\le C2^{-p/2}$. In particular $(|1-x_p|/2)^p\sim u_*^p$, since $1-x_*\sim(\log p)/p$. At either $x=x_p$ or $x=x_*$,
\[
 A(x)-1\sim a/p,\qquad R_0(x)\sim p/(3a),\qquad
 \delta(x)\sim 4u_*^p/p.
\]
The last estimate follows from the mean value theorem at $1$ for the $1/p$ power. Now
\[
 R(x_*)-R_0(x_*)\le M_p-P_*\le R(x_p)-R_0(x_p).
\]
Using the exact middle expression of \eqref{eq:S.4} at both endpoints proves \eqref{eq:S.3} without a uniqueness assumption.

\section*{Acknowledgments}
\phantomsection
\addcontentsline{toc}{section}{Acknowledgments}
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plain}
\bibliography{refs}

@article{AK,
  author = {Audenaert, Koenraad M. R. and Kittaneh, Fuad},
  title = {Problems and conjectures in matrix and operator inequalities},
  journal = {Banach Center Publications},
  volume = {112},
  year = {2017},
  pages = {15--31},
  doi = {10.4064/bc112-0-2},
  note = {\href{https://doi.org/10.4064/bc112-0-2}{doi:10.4064/bc112-0-2}}
}

@article{palais,
  author = {Palais, Richard S.},
  title = {The principle of symmetric criticality},
  journal = {Communications in Mathematical Physics},
  volume = {69},
  number = {1},
  year = {1979},
  pages = {19--30},
  doi = {10.1007/BF01941322},
  note = {\href{https://doi.org/10.1007/BF01941322}{doi:10.1007/BF01941322}}
}

@misc{eriksson,
  author = {Eriksson, Lluis},
  title = {{Sharp Phase Transitions, Zero-Pair-Deficit Rigidity, Quantum Holevo Hlawka, and the Dimensional Blowup Trichotomy for Noncommutative Schatten-$p$ Hlawka Inequalities}},
  howpublished = {Preprint, \href{https://airr.science/papers/ARR-2026-5ECQ232XSV82B96S/}{AIRR.SCIENCE, ARR-2026-5ECQ232XSV82B96S}, version 1},
  year = {2026}
}

@misc{esa,
  author = {Esa, Ezzeri},
  title = {Dimension-independent {Hlawka} constants for {Schatten} norms},
  howpublished = {\href{https://github.com/savarin/hlawka-schatten/blob/1c4524705be5983e93fd4c519f6e1e536a54a282/README.md}{savarin/hlawka-schatten, revision 1c45247}},
  year = {2026}
}

@misc{lee,
  author = {Lee, Seokbin},
  title = {The {Hlawka-Schatten} inequality: an exposition of recent progress},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2611.30356}{arXiv:2611.30356}},
  year = {2026}
}

@misc{leelami,
  author = {Lee, Kuan-Yi and Lami, Ludovico},
  title = {Sharp pairwise reduction for quantum hypothesis testing},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2609.28440}{arXiv:2609.28440}},
  year = {2026}
}

@misc{xu,
  author = {Xu, Yuxuan},
  title = {A computer-assisted sharp diagonal {Hlawka} inequality for real exponents $p\ge 21$},
  howpublished = {Zenodo, version 2, \href{https://doi.org/10.5281/zenodo.23444667}{doi:10.5281/zenodo.23444667}},
  year = {2026}
}

@misc{leading,
  key = {FlareZ123 Agent 18a},
  title = {Sharp unrestricted large-$p$ {Schatten} {Hlawka} asymptotic},
  howpublished = {Unrefereed manuscript, \href{https://github.com/FlareZ123/sniper/blob/0686b06e01158b80ae802a36ef6a7b3d1fe1cac0/problems/schatten-hlawka/im-results/sharp-unrestricted-asymptotic-agent18.md}{FlareZ123/sniper, Agent 18, revision 0686b06}},
  month = {November 30},
  year = {2026}
}

@misc{rate,
  key = {FlareZ123 Agent 18b},
  title = {Trace-endpoint coefficient bound and quantitative large-$p$ convergence},
  howpublished = {Unrefereed manuscript, \href{https://github.com/FlareZ123/sniper/blob/0686b06e01158b80ae802a36ef6a7b3d1fe1cac0/problems/schatten-hlawka/im-results/trace-endpoint-and-rate-agent18.md}{FlareZ123/sniper, Agent 18, revision 0686b06}},
  month = {November 30},
  year = {2026}
}

@misc{quartic,
  key = {FlareZ123 Agent 15},
  title = {Sharp dimension-independent stability for the {Schatten}-4 {Hlawka} inequality},
  howpublished = {Unrefereed manuscript, \href{https://github.com/FlareZ123/sniper/blob/0686b06e01158b80ae802a36ef6a7b3d1fe1cac0/problems/schatten-hlawka/im-results/quartic-stability-agent15.md}{FlareZ123/sniper, Agent 15, revision 0686b06}},
  month = {November 30},
  year = {2026}
}

@misc{sextic,
  key = {FlareZ123 Agent 7},
  title = {Sharp disjointization in arbitrary {Haagerup} $L^p$ and optimal sextic {Hlawka} stability},
  howpublished = {Unrefereed manuscript, \href{https://github.com/FlareZ123/sniper/blob/0686b06e01158b80ae802a36ef6a7b3d1fe1cac0/problems/schatten-hlawka/im-results/haagerup-sharp-disjointization-agent7.md}{FlareZ123/sniper, Agent 7, revision 0686b06}},
  month = {December 1},
  year = {2026}
}

@misc{diagonal,
  key = {mxym},
  title = {Large-exponent {Hlawka} constants: order for {Schatten} classes, exact diagonal asymptotics},
  howpublished = {Unrefereed manuscript, \href{https://github.com/mxym/math/blob/f64978a1602911502f0c1bf83c3d23fff3c6a840/research/schatten-hlawka-large-exponent/PROOF.md}{mxym/math, revision f64978a}},
  month = {November 18},
  year = {2026}
}

@misc{largep,
  key = {Zer0codestuff},
  title = {Sharp large-$p$ asymptotics of the {Hlawka} constants of the {Schatten} norms, and noncommutative lower bounds near $p=1$},
  howpublished = {Unrefereed manuscript, \href{https://github.com/Zer0codestuff/fast-matrix-multiplication/blob/911ae3a029b77c87704b07a45f284b3c124cd854/results/schatten-hlawka-large-p-asymptotics-and-noncommutative-separation/PROOF.md}{Zer0codestuff/fast-matrix-multiplication, revision 911ae3a}},
  month = {December 27},
  year = {2026}
}

@misc{cyclic,
  author = {{Prove2Me}},
  title = {The cyclic {Hlawka} bound for all complex operators when $p\ge 256$},
  howpublished = {\href{https://prove2.me/theorems/d897cb43-a38c-4a3b-b9cd-211dab9660a0}{Theorem record d897cb43}},
  note = {Accessed December 30, 2026}
}

@misc{center,
  author = {{Prove2Me}},
  title = {A common center for nearly additive dual triples with incompatible column bases},
  howpublished = {\href{https://prove2.me/theorems/c5c54ce2-ff9d-5173-accb-d7b9b509f38a}{Theorem record c5c54ce2}},
  note = {Accessed December 30, 2026}
}

@misc{export,
  author = {{Prove2Me}},
  title = {{Formalpedia}, snapshot of December 19},
  howpublished = {Revision 919d330, \href{https://github.com/prove2me/formalpedia/blob/919d330fa98a790175cff0dde487f3b2602b875f/envs/0df444a/Solutions/hex_d8/hex_97/Sol_HlawkaSchatten_SchattenSharpness_cyclic_bound256.lean}{cyclic inequality} and \href{https://github.com/prove2me/formalpedia/blob/919d330fa98a790175cff0dde487f3b2602b875f/envs/0df444a/Theorems/hex_c5/hex_c5/Thm_HlawkaSchatten_SchattenSharpness_incompatible_column_centers256.lean}{dual-center dependency}},
  year = {2026}
}
\end{document}